\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage{enumitem,booktabs,array,tabularx,graphicx}
\usepackage{xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\definecolor{ink}{HTML}{153C55}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Yang--Mills mass gap in a small box: four-dimensional SU(2) on T3 x R at weak coupling},pdfauthor={Yan Ru Pei},pdfkeywords={Yang--Mills theory, Wilson action, spectral gap, finite volume, transfer operator}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\setlist{topsep=5pt,itemsep=3pt,parsep=2pt}
\allowdisplaybreaks[2]
\title{\vspace{-2.2em}\LARGE\bfseries The Yang--Mills mass gap in a small box\\[6pt]
  \large\mdseries Four-dimensional $\SU(2)$ on $\mathbb{T}^3\times\R$ at weak coupling}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small January 2027\\[3pt]\footnotesize\href{https://doi.org/10.5281/zenodo.25884747}{https://doi.org/10.5281/zenodo.25884747}}
\begin{document}
\maketitle
\begin{abstract}
We prove a mass gap uniform in the lattice spacing for four-dimensional
$\SU(2)$ Yang--Mills theory in a small periodic box at weak coupling,
assuming one-step renormalization estimates on cubes.
The bound holds on the full gauge-invariant space, across all electric
flux sectors. We compare Wilson partition functions at different time
periods using a single bare coupling. Decomposing the time circle at
successive returns to regular blocks isolates the leading pole of the
generating function of the transfer traces.
Along a subsequence the blocked fields converge on the infinite time
axis. The limiting Hamiltonian has discrete spectrum and a unique
vacuum. Winding loops give three mutually orthogonal states above the
vacuum and place the first excitation below the inverse box size.
\end{abstract}
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}
At fixed lattice spacing the Wilson transfer operator in a periodic
spatial box has a simple leading eigenvalue separated from the rest of
its spectrum. As the spacing decreases the number of links across the
box increases, and the operator acts on a new space at each step. Does
the energy of the first excitation, measured in the same units
throughout, stay bounded away from zero?

We study pure $\SU(2)$ gauge theory on $\mathbb T^3_n\times\R$, with
$\mathbb T^3_n=(\R/n\Z)^3$. All spatial boundary conditions are periodic,
with no magnetic twist. We first make time periodic with period $T$ and
vary $T$ at fixed bare coupling. The trace then sees even the states that
couple weakly to local observables. We recover the infinite time axis
before constructing a limiting Hilbert space.

\subsection{The gap and the limiting fields}
In units of the coarsest lattice spacing, write $b$ for the inverse
coupling at that scale and put
\[
 \ell=\log b,\qquad M=\exp((\log\ell)^2),\qquad b_0=\frac{11}{3\pi^2}.
\]
Here $b_0$ uses the normalization of Section~\ref{sec:model}. Our input
is the set of estimates in Hypothesis~\ref{hyp:input}, drawn from the
construction of \cite{I} with the corrections in Section~\ref{sec:model}.
This construction follows Ba\l aban's separation of small and large
fields \cite{Balaban,BalabanLarge}. The block rule of \cite{I} adds
noise around a gauge-covariant prediction of each coarse link. Its
penalty for a discrepancy between the predicted and prescribed links
enters a local Gaussian comparison. The estimates concern a single change of lattice
spacing. Our bounds hold through arbitrarily many such changes.

\begin{theorem}[Finite-volume mass gap]\label{thm:gap}
Assume Hypothesis~\ref{hyp:input}. There are constants
$b_*,C_{\rm box},c,C>0$ and a sequence of odd integers $L_j\ge3$
with the following property. Set $D_0=1$ and $D_N=\prod_{j=1}^N L_j$.
Fix $b\ge b_*$ and a positive multiple $n$ of four with
\begin{equation}\label{eq:window}
 C_{\rm box}\ell^2\le n,\qquad n^7\ell^2\le c M^2 .
\end{equation}
For each $N\ge0$ there exists a bare inverse coupling
\begin{equation}\label{eq:bare}
 b+\tfrac12 b_0\log D_N\le\beta_N\le b+2b_0\log D_N
\end{equation}
at which the following assertions hold. Let $\mathcal T_N$ be the
one-step Wilson transfer operator on gauge-invariant functions on the
spatial lattice of side $nD_N$ in lattice units and spacing $1/D_N$.
Write $e^{-E_0}\ge e^{-E_1}\ge\cdots$ for the positive eigenvalues of
$\mathcal T_N^{D_N}$, repeated with multiplicity. The vacuum is simple and
\begin{equation}\label{eq:gap}
 \Delta:=\exp(-C n^3 M\sqrt b)\ \le\ E_1-E_0\
 \le\ \frac{M}{5n\sqrt b}.
\end{equation}
The coupling $\beta_N$ is common to all time periods in the proof.
\end{theorem}

The window \eqref{eq:window} contains multiples of four for all
sufficiently large $b$, since $M$ grows faster than every power of
$\ell$. The side can thus contain many coarse cells. For fixed $b$ the
window has an upper endpoint. The lower bound in \eqref{eq:gap}
deteriorates with the size of the box. In the other direction the upper bound gives
$n(E_1-E_0)\le M/(5\sqrt b)\to0$ as $b\to\infty$ within this window.
Thus the first excitation lies well below the inverse box size at weak
coupling. The two bounds leave its leading asymptotics undetermined.

Apply the successive block kernels of \cite[Section~7]{I} to the
infinite-time Wilson law at these couplings. Keep all levels from
$0$ through $N$. For fixed $j$, the level $j$ links have spacing
$1/D_j$ for every $N\ge j$. This identifies the observables whose
correlations we compare across cutoffs.

\begin{theorem}[Limit of the blocked fields]\label{thm:limit}
In the setting of Theorem~\ref{thm:gap}, with the choices constructed
below, every sequence of cutoff indices tending to infinity has a
subsequence on which expectations of all bounded Borel functions
of finitely many links at finitely many fixed levels converge. The
limiting law is reflection positive on the time-supported algebra of
Section~\ref{sec:limit}, and successive levels are related
by the limiting block kernels.

On the Hilbert space obtained by time reflection from observables with
a positive time margin as in Section~\ref{sec:limit}, the translations
give a strongly continuous semigroup $e^{-t\mathbb H}$. Its Hamiltonian
$\mathbb H\ge0$ has discrete spectrum and a one-dimensional kernel.
The space has dimension at least four. Its first positive energy satisfies
\[
 \Delta\le\min\bigl(\operatorname{spec}(\mathbb H)\setminus\{0\}\bigr)
       \le \frac{M}{5n\sqrt b}.
\]
\end{theorem}

A uniform lower bound alone would allow all excitations visible to
fixed observables to escape to infinite energy. We exhibit correlations
that persist for a positive physical time. The resulting space is
generated by the blocked fields. We make no identification with a
complete limiting spectrum of all lattice states.

\begin{figure}[!htp]
\centering
\newcommand*{\rmloc}[1]{\\[1pt]{\color{black!70}#1}}
\begin{NoHyper}
\begin{tikzpicture}[
  x=1cm,y=1cm,font=\footnotesize,
  execute at begin node={\thickmuskip=5mu\medmuskip=4mu\relax},
  >={Stealth[length=1.9mm,width=1.4mm]},
  thmlook/.style={fill=black!80,draw=black,line width=.8pt},
  ourslook/.style={rounded corners=1.3mm,fill=black!16,draw=black,line width=.6pt},
  redolook/.style={fill=white,draw=black,line width=.5pt,
    path picture={\draw[black,line width=.5pt]
      ([shift={(1.8pt,1.8pt)}]path picture bounding box.south west) rectangle
      ([shift={(-1.8pt,-1.8pt)}]path picture bounding box.north east);}},
  toollook/.style={rounded rectangle,fill=black!9,draw=black,line width=.6pt},
  box/.style={rectangle,align=center,text width=3.85cm,
     inner xsep=2pt,inner ysep=4.5pt,minimum height=1.43cm},
  thm/.style={box,text width=6.02cm,thmlook,text=white,font=\footnotesize\bfseries},
  ours/.style={box,ourslook},
  sw/.style={rectangle,minimum width=.55cm,minimum height=.34cm,inner sep=0pt},
  lg/.style={anchor=west,inner sep=2pt},
  use/.style={->,line width=.6pt,draw=black!85},
  col/.style={rounded corners=2.5mm,fill=black!3,draw=black!30,line width=.5pt}
]
\draw[col] (0,-1.42) rectangle (4.45,-5.75);
\draw[col] (4.8,-1.42) rectangle (9.25,-5.75);
\draw[col] (9.6,-1.42) rectangle (14.05,-5.75);
\node[thm] (A) at (3.2,0) {Theorem~\ref{thm:gap}\\Mass gap at every cutoff\\in physical units};
\node[thm] (B) at (10.85,0) {Theorem~\ref{thm:limit}\\A gapped Hamiltonian for\\the limiting blocked fields};
\node[ours] (gap) at (2.225,-2.45) {A lower bound uniform\\in the lattice spacing\rmloc{Theorem~\ref{coarse:gap}}};
\node[ours] (loops) at (7.025,-2.45) {Winding loops stay\\correlated in time\rmloc{Proposition~\ref{states:persistence}}};
\node[ours] (spec) at (11.825,-2.45) {Discrete spectrum\\and a unique vacuum\rmloc{Proposition~\ref{limit:spectrum}}};
\node[ours] (returns) at (2.225,-4.72) {Joining regular fields\\and summing returns\rmloc{Sections~\ref{sec:coarse}--\ref{sec:renew}, Appendix~\ref{sec:pole}}};
\node[ours] (rare) at (7.025,-4.72) {Large plaquettes\\are rare in a time slab\rmloc{Lemma~\ref{states:rare}}};
\node[ours] (law) at (11.825,-4.72) {A joint limit on\\the infinite time axis\rmloc{Proposition~\ref{limit:law}}};
\node[ours,text width=13.35cm,minimum height=1.15cm] (periods) at (7.025,-6.85)
  {One bare coupling for all time periods and a comparison of the coarse densities\rmloc{Theorem~\ref{flow:density}, Appendices~\ref{sec:local}--\ref{sec:schedule}}};
\node[box,redolook,text width=10.75cm,minimum height=1.14cm] (input) at (7.025,-8.69)
  {One-step estimates on cubes, with the corrections in Section~\ref{sec:model}\rmloc{Hypothesis~\ref{hyp:input}, based on \cite[Theorem~7.1 and (12.3)]{I}}};
\draw[use] (input) -- (periods);
\foreach \v in {returns,rare,law} \draw[use] (\v |- periods.north) -- (\v.south);
\draw[use] (returns) -- (gap);
\draw[use] (rare) -- (loops);
\draw[use] (law) -- (spec);
\draw[use] (gap) -- (gap |- A.south);
\draw[use] (spec) -- (spec |- B.south);
\draw[use] ($(loops.north)+(-.68,0)$) -- ($(A.south)+(2.22,0)$);
\draw[use] ($(loops.north)+(.68,0)$) -- ($(B.south)+(-2.22,0)$);
\draw[use] (A) -- (B);
\node[sw,thmlook] (g1) at (.62,-9.9) {};
\node[lg] at (g1.east) {Main theorem};
\node[sw,ourslook,rounded corners=.6mm] (g2) at (4.05,-9.9) {};
\node[lg] at (g2.east) {Proved here};
\node[sw,redolook] (g3) at (7.23,-9.9) {};
\node[lg] at (g3.east) {Corrected input};
\draw[use] (10.65,-9.9) -- (11.28,-9.9) node[lg] {Used in the proof};
\end{tikzpicture}
\end{NoHyper}
\caption{The two gap estimates. The left column separates the vacuum
from the rest of the spectrum. The right column carries this separation
to the limit using the lower bound of Theorem~\ref{thm:gap}. The
middle column bounds the first excitation from above in both settings.
Only the main dependencies are shown.}
\label{fig:roadmap}
\end{figure}

\subsection{The role of electric flux}
A loop of odd winding number across a spatial seam detects a change of sign there. A
contractible loop is invariant under that change. L\"uscher's calculation
of the spectrum on a torus separates the central sectors and finds
their perturbative degeneracy \cite[pp.~233--235 and 253]{Luscher}.
The splitting between sectors lies beyond this expansion. For the
small-volume tunnelling calculation see van Baal
\cite[Eq.~(12)]{vanBaal}. A bound on excitations within the vacuum
sector therefore answers a different question from \eqref{eq:gap}.

Tong \cite[Theorem~1]{Tong} treats a periodic square with continuous
time in $2+1$ dimensions. In four dimensions Canli
\cite[main theorem]{Corridor} estimates a gap within flux sectors
of a magnetically twisted box. R\'emondi\`ere
\cite[Theorem~1]{Rem} gives a full gap on refining twisted slabs.
The twist changes the set of flat connections. In our periodic box
we must compare neighbourhoods of a continuous family of commuting
triples. Whitford-Pollard \cite[Theorem~20.321]{WP} selects a sequence
of couplings by a spectral condition on a box. Here we fix the terminal
inverse coupling $b$ in the blocking construction and obtain
\eqref{eq:bare} before estimating the spectrum.

\subsection{How the proof works}\label{sec:ideas}
Read Figure~\ref{fig:roadmap} from the bottom up. The same comparison
of time periods serves two purposes. It controls the whole spectrum
at each cutoff and lets us remove the time period uniformly before
passing to the limit. The middle column supplies the upper bound
in both theorems by following loops that wind around the box.

We compare two periodic time lengths. Local contributions agree when
the shorter circle contains their supports with room to spare.
One must also compare the scalar in the effective density. A small
error per site can change the trace by an exponential factor in the
period. Section~\ref{sec:flow} shows that the discrepancy in the scalar
decays exponentially in that period. The comparison is closely related
to Canli's Theorem~U \cite{Canli}. We also compare terms winding around
a spatial circle and control the density at each coarse field.

In Sections~\ref{sec:coarse} and~\ref{sec:renew} we cut the time circle
at regular blocks. A transition between cuts carries a length and two
boundary fields. We interpolate between regular boundaries at a
controlled cost. This gives a positive part of the transition kernel.
The signed remainder has a small exponential moment in the length.
The normalized Wilson trace series agrees with a logarithmic derivative
up to a function analytic in a disc extending beyond the first pole.
Isolation of this pole separates the two largest eigenvalues of the
time-one operator after normalization. Appendix~\ref{sec:pole} gives the
analytic estimate.

Section~\ref{sec:limit} constructs the limiting time evolution.
Section~\ref{sec:states} uses two spatial holonomies and their product
to find nonzero vectors with distinct centre characters.
Appendices~\ref{sec:local}--\ref{sec:schedule} supply the comparison
of the blocking steps, the initial decomposition of the Wilson action
and a common choice of scales.

\section{The Wilson measure and the input estimates}\label{sec:model}

\subsection{Units and the transfer operator}
Put $G=\SU(2)$, identify it with the unit quaternions and use
probability Haar measure on each link. Reversed links carry inverse
matrices. Write $U_p$ for the oriented product around a plaquette $p$.
For the quaternion norm $\abs{\cdot}$ put
\[
 s(g)=1-\tfrac12\Tr g=\tfrac12\abs{g-1}^2,\qquad A_W(U)=\sum_p s(U_p).
\]
We count each geometric plaquette once. At cutoff $N$ the weight
is $\exp(-\beta_N A_W)$ and $Z_N(T)$ denotes its integral on the torus
of periods $(nD_N,nD_N,nD_N,TD_N)$. We use positive multiples of
four for $T$ unless indicated otherwise.

Let $S(u)$ be the sum of spatial plaquette costs on one slice.
Write $\beta=\beta_N$. The kernel between slices $u,u'$ is
\begin{align*}
 K(u,u')={}&e^{-\beta(S(u)+S(u'))/2}\\
 &{}\times\int\exp\left[-\beta\sum_{(x,y)}
 s\big(u_{xy}g_y(u'_{xy})^{-1}g_x^{-1}\big)\right]\prod_x\dd g_x ,
\end{align*}
where $(x,y)$ runs over positive spatial links and $g_x$ is the temporal
link at $x$. Write $\Pi$ for the orthogonal projection in the slice
$L^2$ onto gauge-invariant functions. We use $K$ also for the integral
operator with this kernel.

\begin{lemma}\label{model:transfer}
The operator $K$ is positive and trace class. It satisfies
$\Pi K=K\Pi=K$, restricts to $\mathcal T_N$ on the gauge-invariant
space and has a simple largest eigenvalue $\lambda_N$ with a strictly
positive continuous unit eigenvector $\Omega_N$. In particular
\[
 Z_N(T)=\Tr K^{TD_N}=\sum_i e^{-TE_i},\qquad
 \mathbb T_N=(K/\lambda_N)^{D_N}.
\]
\end{lemma}

\begin{proof}
First set $g_x=1$. Each kernel $\exp(-\beta s(uv^{-1}))$ is positive
definite, since $\Tr(uv^{-1})/2$ is a real inner product of unit
quaternions and the exponential series has nonnegative coefficients.
In fact the quadratic form before gauge averaging is strictly positive
on nonzero functions. Expanding the product of exponentials gives a
sum of positive multiples of squared moments against all products of
quaternion coordinate monomials, with the function multiplied by its
spatial half-weight. Termwise integration follows from absolute uniform
convergence on the finite product. Polynomials are dense there by
Stone--Weierstrass and the half-weight is bounded away from zero.
Thus vanishing of every moment forces the function to vanish.
Simultaneous gauge transformations leave this operator invariant.
Averaging on its second variable composes it with the commuting
projection $\Pi$. The quadratic form therefore remains strictly positive
on the gauge-invariant subspace, which contains the linearly independent
powers of a nonconstant plaquette trace. The continuous kernel is strictly
positive on a compact space. Apply Mercer's theorem and the simplicity
theorem for positivity improving compact operators. Multiplication
around the circle joins the half-weights and integrates each temporal
link once, giving the trace formula.
\end{proof}

\subsection{Estimates used from the blocking construction}
We distinguish estimates on a cube from the comparisons between
time periods proved here. We use the notation of
\cite[Sections~7--16]{I} for a step with fixed noise parameter
$\kappa>0$. A block of side $L$ becomes one coarse site. The stage
index $J$ stays the same or decreases by one in this step.

\begin{hypothesis}[Input on cubes]\label{hyp:input}
Use the Wilson data of \cite[Sections~7--9 and 16.1]{I}, with the
choices specified in Appendices~\ref{sec:local} and~\ref{sec:flags}.
Assume the following for both transitions, incorporating the
corrections immediately below into each clause. The absolute
estimates on cubes apply with the averaging, grading and anchor
conventions specified here. On every input field assume the frame
and predictor rules of \cite[Section~7.1]{I} are well defined, with
unique minimizers on the indicated branches, nonempty fallback choices
and gauge and lattice covariance of their laws. We use these properties
also on lifted local patches in Section~\ref{sec:limit}.
\begin{enumerate}[label=(\roman*)]
\item On $\Z^4$ take the bounds for the linear data, exterior lifts,
null relations, paths, matching and stationary arrays in
\cite[Theorems~8.1 and 9.1]{I}. Use the prescribed Wilson initial
arrays and the incoming loop kernel with zero value and first momentum
derivatives at zero. Use the same arrays and path conventions
for every period at a given history.
\item On a cube take the one-step conclusion of
\cite[Theorem~7.1]{I} and the intermediate absolute estimates of
Sections~10--15 there for the full Wilson runs, including trial
couplings while the input is in its band. This includes the step
whose output first leaves the band. We use the estimates for
subfamilies and attachments specified in Appendix~\ref{sec:step}.
On larger covering cubes we also require the fieldwise and matrix
estimates of \cite[Section~10]{I} for arbitrary in-band coupling under
their local hypotheses, independently of a run on the cover.
\item Use the Gaussian identities, expansion estimates and continuity
arguments of \cite[Sections~10--15]{I} specified in
Appendix~\ref{sec:step} under the local conditions there. We assume
the underlying estimates in those arguments. We justify separately
each use of the geometry of the period lattice. The constants and
weak-coupling thresholds are uniform in the admitted side length
(at least $C_s r$ at each output step), the depth and the preceding
block ratios. The dependence on stage data and the propagation of the
loop bounds are as in \cite[(9.4), (9.25) and Section~16.1]{I}, in the
order given in Appendix~\ref{sec:schedule}.
\end{enumerate}
\end{hypothesis}

\paragraph{Corrections to the one-step theorem.}
We use \cite[Theorem~7.1]{I} in a \emph{corrected form} throughout.
The scalar normalization is real. Every forced coefficient, with
its predicates, is real, Borel measurable and gauge invariant. On
cubes both families transform under translations and \emph{all}
signed permutations of the axes. The action carries the anchors,
paths, face bases, placement indicators and recorded flags with the
labels. Coordinate flips alone would leave the six coordinate planes
in separate orbits. Their interchange is used to extract a single
quadratic coefficient in \cite[Section~15]{I}. An incoming forced term
can contribute to the regular logarithm even when there is no outgoing
flag.

For continuity include the incoming scalar $v$ among the continuous
data. Use common lists with zero entries where needed. Hold discrete
choices and selectors fixed along a band. The prescribed vacuum data
are fixed or continuous in their norms with locally uniform summable
tails. The matching and mesh estimates in \cite[Section~7.3.1]{I} are
part of the input. The vanishing conditions in (i) hold initially since
the loop array is zero, and propagate by \cite[Theorem~9.1]{I}.

Use a uniform subpower bound for the loop norm cap $\Upsilon$ at each
fixed transition and impose the finite smallness conditions of the
step. In the power version, given a sufficiently small $\eta>0$, first
fix the step powers and then choose $c>0$ so $\Upsilon\le\widehat
g^{-c}$ gives $O(g^{3-\eta})$ for the error $T$ of that theorem and
the cubic reset cost, with $\epsilon_L(g)\to0$ uniformly. Uniformity
on a compact positive interval of $\kappa$ requires these conditions
uniformly there. We use fixed $\kappa$.

Two details in the derivation of \cite[(12.3), pp.~150--151]{I}
matter. A short term with $d$ curvature insertions vanishes to order
\emph{at least} $d$ at the flat field. The smallness bound after
(12.3) applies to the selected factor $h$, where $1+h=\exp S$.
Indeed, for $S(\zeta)=\sum_{i=1}^3\zeta^i S_i$ the first three
coefficients of $h$ are
\[
 S_1,\qquad S_2+\tfrac12 S_1^2,\qquad
 S_3+S_1 S_2+\tfrac16 S_1^3 .
\]
For each product take the weighted site sum on one factor, bound
the others on the same support and use the product rule. This gives
the stated grade bounds through the required derivatives. At $\zeta=1$
use $|h|\le e^{|S|}|S|$ and the chain rule, with the lowest grade
present in the label. The unit term represents an unselected label.

\begin{proof}[Deduction of the lower bound in Theorem~\ref{thm:gap}]
Theorem~\ref{flow:density} supplies a common coupling and the two
density estimates of Section~\ref{sec:coarse}. Theorem~\ref{coarse:gap}
applied at spatial side $L=n$ gives the lower bound with constants
independent of $N$. We choose the larger of the two lower size
thresholds. The upper bound follows from the loop estimate in
Section~\ref{sec:states}.
\end{proof}

\section{One bare coupling for every time period}\label{sec:flow}

To extract energies from traces at different times we must vary the time
period while holding the Wilson theory fixed.  We first tune on the cube
of side \(n\).  When time is lengthened, two parts of the blocking
calculation behave differently.  The correction to the coupling can be
read in one small box and stays exactly the same.  The scalar in the
density sees the whole torus.  We estimate its variation at every step,
including the contribution of a Gaussian determinant.

\subsection{Scales and local data}

Write \(m\) for a level, with \(m=N\) at the cutoff and \(m=0\) at unit
spacing.  The stage \(J_m\) specifies the smoothing and the other parameters
of the construction.  It increases by zero or one on going from \(m-1\)
to \(m\).  Let \(L_m=L(J_m)\geq 3\) be odd and put
\[
 D_0=1,\qquad D_m=\prod_{i=1}^m L_i,\qquad
 \Lambda_m(T)=(\Z/nD_m\Z)^3\times\Z/TD_m\Z .
\]
Here and below \(n,T\in 4\N\), \(T\geq n\).  Thus the shortest period in
lattice units at level \(m\) is \(P=nD_m\), including on the reference
cube \(\Lambda_m(n)\).  In the normalization of
\cite[\S 16.1, pp.~194--195]{I}, set
\[
\begin{aligned}
 b_0&=\frac{11C_A}{24\pi^2},&
 s_m&=\log D_m,&
 \widehat\beta_m&=b+b_0s_m,\\
 r_m&=\lceil(\log\widehat\beta_m)^2\rceil,&
 \varpi_m&=\exp\big((\log\log\widehat\beta_m)^2\big),&
 t_m&=\varpi_m/\sqrt{\widehat\beta_m},\\
 \delta_m&=\widehat\beta_m^{-11/10},&
 w_m&=\exp(-\varpi_m^{1/5}),&
 a_m&=a_{\rm in}(J_m).
\end{aligned}
\]
The first constant is \(11/(3\pi^2)\) for the fundamental representation
of \(\mathrm{SU}(2)\), since \(C_A=8\) for the scalar product
\(-\Tr(XY)/2\).  The band for \(\beta_m\) is
\([\widehat\beta_m/2,2\widehat\beta_m]\).  The thresholds stay fixed
throughout a trial in this band.  At level zero \(r_0=B\),
\(\varpi_0=M\), \(t_0=t\).

We recall the density of \cite[\S 7.4, pp.~43--46]{I} in some detail.
For the plaquette transport \(U_p\) at a fixed level \(m\) write
\[
 r_p=2^{-1/2}\|U_p-1\|_{\rm HS},\qquad
 k_p=\tfrac12(U_p-U_p^\dagger).
\]
For this group \(k_p\) already belongs to the Lie algebra,
\(\|k_p\|\le r_p\), and \(s(U_p)=r_p^2/2\).  A site is flagged if it is
incident to any plaquette with \(r_p>t_m\).  Write \(\operatorname{Bad}(U)\)
for the flagged sites and \(G_X\) for the event
\(\operatorname{Bad}(U)\cap X=\varnothing\).

The support \(X\) of a label contains the endpoints of the links it reads,
the sites of all its paths, its anchor when present, and the sites of its
other data, including histories and tests.  A final flag predicate at a
site of \(X\) may consult the plaquettes incident there.  Write \(X^+\)
for \(X\) enlarged by the vertices of all plaquettes incident to any
site in \(X\), at distance at most one in the maximum norm.  This
enlargement does not start new flag tests.  At the next integration
the links used in those predicates and their endpoints enter the
dependencies and overlap decisions.  At
fixed external field we use \(X\) for the overlap test.  Path records
retain the actual lifted paths, including repetitions and seam crossings.

Let \(d_r(X)\) be the smallest number of closed maximum-norm balls of
radius \(r\) covering \(X\) with nearest-neighbour connected union.  Here
distances and balls are those of the lattice at hand.  For an anchored
label call \(X\) \emph{nonwrapping} if it fits, with all its paths, in
the lifted ball of radius strictly less than \(P/10\) about its anchor.
All other anchored labels are wrapping.  For comparisons we call a label
\emph{boxed} if \(X^+\) fits in the image of a box in \(\Z^4\) of at most
\(P/4\) sites per side.  We call it \emph{short in time} if \(X^+\) fits
in \(TD_m/4\) consecutive slices.  Such a label may wind around space.

Let \(B_4\) be the signed coordinate permutations.  Between tori with
the same shortest period we use the following chart maps.
\begin{itemize}
\item A box map is the restriction of \(x\mapsto z+hx\) on the cover,
with \(h\in B_4\), to a box of at most \(P/4\) sites per side, read
between its image and the image of the transformed box.
\item A time map translates an interval of consecutive slices, with
the full spatial torus, into the other torus.  Its length is at most
one quarter of the shorter time period.
\end{itemize}
We also use global maps given by translations and signed permutations
that carry the period lattice onto the target period lattice.  Oriented
links transform as transports, with inversion on reversal.

Under a map \(\phi:H\to H'\), families \emph{correspond} if it gives a
bijection of the labels with \(X^+\subset H\) onto those with
\((X')^+\subset H'\), carrying supports, anchors, paths, and records
exactly, with multiplicities.  For a regular coefficient the equality
\(E_{\phi i}(\phi U)=E_i(U)\) is required on \(G_{X_i}\), with the jets
of its prescribed extension there.  For a forced coefficient the
equality \(K_{\phi\alpha}(\phi U)=K_\alpha(U)\) includes its predicates
and holds on every field.  Throughout the comparison the prescribed
arrays, channel paths and the rule selecting the exact indicator of each
placement are common to all periods.  A replacement of an indicator in
the construction includes its correction to the density.

\subsection{The class of densities}

Write \(\mathcal L\) for the square-root row denoted by \(\ell\) in
\cite[\S 7.3, p.~40]{I}, to distinguish it from \(\ell=\log b\).
In \((\mathcal L_U k)_p\) each curvature is transported along the
assigned path to the row reference point before summation.  With the
average over orientation channels understood, the base is
\begin{equation}\label{flow:base}
\begin{aligned}
 A_{\rm base}(U)&=\sum_p f_m(r_p)
       +\tfrac12\sum_p m_p(U)\|(\mathcal L_U k)_p\|^2,\\
 f_m(u)&=
 \begin{cases}
 c_d u^2/2 & u\le t_m,\\
 b_f t_m u & u>t_m,
 \end{cases}\\
 m_p(U)&=\1\{r_q\le t_m\exp(d(p,q)/r_{\rm sel})
                         \text{ for every }q\}.
\end{aligned}
\end{equation}
Here \(c_d,b_f,r_{\rm sel}\) are positive stage parameters and the
locations in \(d(p,q)\) belong to the channel.  The cubic, quartic and
quadratic corrections \(C_\nu r_\nu\) contract \(\nu\) transported
curvatures against the prescribed invariant tensors and sum over
placements.  In \(C_\nu r_\nu\) the symbol \(r_\nu\) denotes a coefficient
array, distinct from a cover radius.

For a regular label \(i\) rooted at \(o_i\in X_i\), define
\[
 \|E_i\|_m=
 \max_{0\le j\le k(J_m)}
 \ \sup_{U\in G_{X_i}}\ \sup_{u_1,\ldots,u_j}
 |D_{\rm left}^{\,j}E_i(U)[u_1,\ldots,u_j]| .
\]
The successive derivatives are by left multiplication on links, using
the smooth extension up to the closed good set and keeping hard
indicators fixed.  In the supremum each direction obeys
\(\|u_\nu(e)\|\le t_m(1+d(e,o_i))^{P(J_m)}\), with the stage direction
power \(P(J_m)\ge2\) of \cite[p.~44]{I}.  The forced norm
\(\|K_\alpha\|_\infty\) includes all fields and retained discrete data.

We write \(\mathcal C_m(n,T)\) for data with the following properties.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3.2em]
\item\label{flow:c1} The coupling is in the band.  The Haar density on
\(\Lambda=\Lambda_m(T)\) is, pointwise,
\begin{equation}\label{flow:format}
 q(U)=
 \exp\bigg(v|\Lambda|-\beta A_{\rm base}(U)
       -\sum_i\1_{G_{X_i}} I_i(U)\bigg)
 \sum_{\mathcal B\ {\rm adm}}\ \prod_{\alpha\in\mathcal B}K_\alpha(U).
\end{equation}
Here \(I_i\) runs over individual terms of
\(\beta C_3r_3,\beta C_4r_4,C_2r_2\) and the regular \(E_i\).
Each curvature term is tested on its full prescribed set, including
paths, plaquettes and channel data, of cover cost at most
\(C_{J_m}(1+\lambda/r_m)\) for total path and plaquette length
\(\lambda\).  Admissibility means pairwise disjoint \(X_\alpha\) and
\(\bigsqcup_{\alpha\in\mathcal B}D_\alpha=\operatorname{Bad}(U)\).

The arrays on \(\Z^4\) are \(B_4\)-symmetric with their channels and
are evaluated periodically.  The absolute row and column sums of
\(\mathcal L\), and the absolute sums of the cubic and quartic
coefficients with any one plaquette fixed, are at most \(C_{J_m}\)
with weight \(\exp(c_{J_m}\lambda)\).  For the loop array the bound is
\(\Upsilon_m=2\varpi_m^{c_{\rm loop}(J_m)}\).  These are the prescribed
arrays with the matching in \cite[\S 7.3, pp.~40--43 and \S 16.1,
p.~195]{I}.  Their bounds at a given stage are independent of the
periods and the preceding depth.

\item\label{flow:c2} With \(d_i=d_{r_m}(X_i)\) and likewise for
\(d_\alpha\), the two bounds are
\[
 \sup_x\sum_{o_i=x}e^{a_m d_i}\|E_i\|_m\le\delta_m,\qquad
 \sup_x\sum_{\alpha:x\in X_\alpha}
                   e^{a_m d_\alpha}\|K_\alpha\|_\infty\le w_m .
\]
\item\label{flow:c3} The \(E_i\) and \(K_\alpha\) are real and gauge
invariant on their respective domains, including the regular extensions.
We have \(E_i(1)=0\), and \(K_\alpha\) is measurable and vanishes unless
\(\operatorname{Bad}(U)\cap X_\alpha=D_\alpha\ne\varnothing\).
\item\label{flow:c4} Translations and \(B_3\times\Z_2\), including time
reflection, act on both families by correspondence.  On the cube this
holds for the full \(B_4\), also for \(K\).
\item\label{flow:c5} Both families correspond under every box map within
the torus, including interchanges of space and time.
\item\label{flow:c6} For each nonwrapping \(i\), the Hessian of
\(u\mapsto E_i(e^u)\) at zero vanishes on pairs of affine link fields
\(u_\mu(x)=c_\mu+\sum_\nu d_{\mu\nu}x_\nu\) on its lift.
\end{enumerate}

No Hessian condition is imposed on wrapping labels.  In particular the
full quadratic term can distinguish spatial and temporal planes.  The
distinction between (C4) and (C5) allows this while retaining one
coupling in \eqref{flow:format}.  Also, at the identity all curvatures
vanish, every \(E_i(1)\) vanishes and only the empty forced family
contributes.  Consequently
\begin{equation}\label{flow:value}
                  v|\Lambda|=\log q(1).
\end{equation}
This is why we must track even the field-independent contributions to
blocking an unnormalized weight.

\subsection{Periodization and local comparisons}

\begin{lemma}[Periodic kernels]\label{flow:periodic}
Let the common translation group of three lattice spaces act freely
with finitely many orbits, and let \(\Gamma\) be a subgroup of periods.
For translation-invariant kernels with absolutely summable rows and
columns put
\[
                  F_{\rm per}([x],[y])=\sum_{\gamma\in\Gamma}F(x,\gamma y).
\]
Periodization commutes with adjoints and composition.  It does not
increase absolute row or column bounds, also with weights
\(\exp(c\,\dist)\), \(c\ge0\), for the quotient distance.
\end{lemma}
\begin{proof}
Simultaneous translation reindexes the sum under either change of
representative.  Replacing \(\gamma\) by \(\gamma^{-1}\) gives the
adjoint assertion.  For a product write the intermediate point uniquely
as \(\eta y_0\), with \(y_0\) in a fundamental domain.  Then
\[
 \sum_{\gamma,y} F(x,y)F'(y,\gamma z)
 =\sum_{y_0}\sum_\eta F(x,\eta y_0)
                      \sum_\gamma F'(y_0,\eta^{-1}\gamma z).
\]
Absolute convergence justifies grouping.  The triangle inequality
and \(\dist([x],[y])\le\dist(x,\gamma y)\) give the bounds.
\end{proof}

This is \cite[Lemma~8.2, pp.~50--51]{I} with general periods.  For maps
between scales use the group of coarse translations, acting on the fine
lattice by multiples of \(L\).  A signed permutation preserves this
sublattice.  We can therefore average the transformed identities on
\(\Z^4\) before passing to the quotient.  The period lattice itself
need have no such symmetry.

\begin{lemma}[Lifts]\label{flow:lifts}
A box with at most \(P/2\) sites per side embeds isometrically in the
torus.  Lifts of a nonempty subset in any two such boxes agree up to
a period.  If \(P\ge60\), every nonwrapping label is boxed.
The inverse image of a chart under nearest-root projection is a chart
of the same type on the fine lattice.
\end{lemma}
\begin{proof}
Each coordinate difference in the box is strictly less than half its
period in absolute value.  Thus it is the unique shortest representative,
and fixing one lifted point determines the others.  For \(\rho\) the
largest integer strictly below \(P/10\), a nonwrapping \(X\) about \(o\)
has \(X^+\) in the ball of radius \(\rho+1\) about \(o\).  This ball
has \(2\rho+3\le P/4\) sites per side.

For odd \(L\), nearest-root projection is \(\pi(Ly+e)=y\) for
\(\|e\|_\infty\le(L-1)/2\).  In each coordinate a string of \(k\)
sites pulls back to \(Lk\) consecutive sites.  Thus a quarter of a
period pulls back to a quarter of the fine period, also for time
maps with unrestricted spatial coordinates.  The fine map of
\(y\mapsto z+hy\) is \(x\mapsto Lz+hx\), which intertwines the
projections because \(h\) preserves the centered block.
\end{proof}

\begin{lemma}[Cover estimates]\label{flow:covers}
Put \(R=2r+3\).  For \(d=d_r(X)\) all of \(X^+\) lies within distance
\(dR\) of any \(o\in X\), and within \(dR\) consecutive time slices.
In particular wrapping requires \(d\ge P/(10R)\).  If \(c_i\ge0\) and
\(\sup_x\sum_{o_i=x} e^{a d_i}c_i\le\delta\) with \(a>0\),
\(d_i=d_r(X_i)\), then
\begin{equation}\label{flow:hit}
 \sup_x\sum_{\substack{i:x\in X_i^+\\d_i\ge D}}c_i
 \le \delta(1+16R/a)^4 e^{-aD/2}\qquad(D\ge0).
\end{equation}
These estimates also hold on the spatial torus times \(\Z\).
\end{lemma}
\begin{proof}
Enlarge each covering ball by one.  They now cover \(X^+\) and their
intersection graph is connected.  Follow a chain of balls from \(o\)
to bound the distance.  Their time projections are intersecting along
each chain and each has at most \(R\) sites.  If \(dR<P/10\), the
entire support with its paths lifts in the required ball.  For a label
in \eqref{flow:hit} we have
\[
 e^{-ad_i}\le e^{-aD/2}\exp\big(-a\,\dist(x,o_i)/(2R)\big).
\]
Sum first at each anchor.  Shortest representatives of the possible
displacements form a subset of \(\Z^4\).  The remaining sum is at most
\[
 \sum_{z\in\Z^4}e^{-a\|z\|_\infty/(2R)}
 \le\bigg(\sum_{s\in\Z}e^{-a|s|/(8R)}\bigg)^4
 =\coth^4(a/(16R))\le(1+16R/a)^4 .
\]
\end{proof}

\subsection{Why there is only one kinetic shift}

Consider the regular coefficients \(F_i\) produced by one integration,
before removal of their constants and affine Hessians.  We call this
removal the reset, following \cite[pp.~186--188]{I}.  The reason to
compare tori with the same shortest period is that exactly the same
summands enter the reset.  This use of the shortest side is also central
to Canli's comparison \cite[Theorem~U]{Canli}.

\begin{proposition}[Isotropy of the reset]\label{flow:reset}
Suppose \(P\ge60\), and the \(F_i\) are gauge invariant, smooth near
the identity and satisfy the correspondences (C4) and (C5).  On a
nonwrapping lift the affine Hessian of \(u\mapsto F_i(e^u)\) has the
form \(B_i(du,du')\), where \(d\) takes the additive plaquette curl.
If these forms are absolutely summable at each anchor, then there is a
single number \(\varepsilon\) such that for every \(o\)
\begin{equation}\label{flow:shift}
 \sum_{\substack{i:o_i=o\\ X_i\ {\rm nonwrapping}}}
       B_i(\omega,\omega')
 =\varepsilon\sum_{\mu<\nu}
               \langle\omega_{\mu\nu},\omega'_{\mu\nu}\rangle .
\end{equation}
It is the same number on any two such tori of equal shortest period
whose \(F\) families correspond under box maps.
\end{proposition}
\begin{proof}
The first derivative vanishes by constant gauge invariance, since the
adjoint representation has no invariant vector.  Differentiating
infinitesimal gauge invariance at the identity now shows that the Hessian
vanishes if either argument is a site gradient.  An affine field
\(u_\mu(x)=c_\mu+\sum_\nu d_{\mu\nu}x_\nu\) with zero curl has
\(d_{\mu\nu}=d_{\nu\mu}\) and is the forward gradient of
\[
 \sum_\mu (c_\mu-d_{\mu\mu}/2)x_\mu+
                     \tfrac12\sum_{\mu,\nu}d_{\mu\nu}x_\mu x_\nu .
\]
Its values on the lift suffice, since the site function there extends
arbitrarily to the rest of the torus.  Affine fields realize all
constant curls.  This proves the factorization of
\cite[(15.7)]{I}.

Use the box of radius \(\rho+1\) in Lemma~\ref{flow:lifts} at \(o\).
Among its labels with anchor \(o\), select precisely those for which
\(X_i\) lies in the concentric ball of radius \(\rho\).
This selects the entire sum in \eqref{flow:shift}.  Each rotation or
reflection of the box about \(o\) permutes this list by (C5).
Reversing a link shifts its base point, which can add a constant
to an affine field but leaves the transformation law for its curl
unchanged.  Hence \(B_{hi}(h\omega,h\omega')=B_i(\omega,\omega')\).
Absolute convergence gives \(B_4\) invariance of the sum.

Constant color rotations act as all rotations of the three-dimensional
Lie algebra, so each bilinear entry in the plane indices is proportional
to the color metric.  For two distinct planes a reflection in an axis
belonging to just one of them kills the cross entry.  Permutations
equate all six diagonal entries.  Translation invariance makes their
common value independent of the anchor.  A box translation between
tori identifies the very same selected list and all its Hessians,
proving the last assertion.
\end{proof}

The passage from the removed quadratic forms to the base uses the
constant-curl identity \(c_d I+\mathcal L(0)^*\mathcal L(0)=I\)
at zero momentum.  This sums the responses of \emph{all} base terms at
one root on the cover, including terms that wind after projection
\cite[(15.8)--(15.9), pp.~187--188]{I}.  Wrapping regular labels remain
in the remainder.  At a given anchor their unweighted norm is at most
\(\delta_m\exp[-a_m P/(10(2r_m+3))]\) by (C2) and
Lemma~\ref{flow:covers}.

\subsection{The determinant and the four assertions about blocking}

\begin{lemma}[Determinant per slice]\label{flow:det}
For a finite coordinate set \(\mathcal V\), let \(A_\tau\) on
\(\mathcal V\times\Z/\tau\Z\) be given by blocks \(a(s'-s)\) of range
\(W\ge1\) in time, periodized from the same list with
\(a(-t)=a(t)^{\mathsf T}\).  Suppose \(cI\le A_\tau\le CI\),
\(0<c<C\), and put \(q=1-c/C\).  For \(2W<\tau\le\tau'\) we have
\[
 \left|\frac{\log\det A_\tau}{\tau}
          -\frac{\log\det A_{\tau'}}{\tau'}\right|
    \le |\mathcal V|\,\frac{q^{\tau/W}}{1-q}.
\]
\end{lemma}
\begin{proof}
Write \(Q_\tau=I-A_\tau/C\), so \(0\le Q_\tau\le qI\).  Then
\[
 \frac{\log\det A_\tau}{\tau}
   =|\mathcal V|\log C-\sum_{k\ge1}\frac{\Tr Q_\tau^k}{k\tau}.
\]
The normalized trace counts closed walks with their matrix weights
per starting slice.  Each time increment has absolute value at most
\(W\), and their sum is a multiple of \(\tau\).  For \(kW<\tau\) it
must be zero on both circles, so these terms agree exactly.  For the
other \(k\), both normalized traces lie in
\([0,|\mathcal V|q^k]\).  Summing their maximal differences proves the
claim.
\end{proof}

We describe precisely the inputs to the iteration.  Under
Hypothesis~\ref{hyp:input} they are proved in the appendices.  A trial
starts with the Wilson weight at a bare coupling in its band.  We take a
step whenever its input is in the band and the previous steps have
been admitted.  On the cube we keep the full Wilson trajectory, including
its scalar and its winding labels.  In applying a step on a longer torus
we require as induction hypotheses that the two inputs are in their
classes, have the same coupling and prescribed arrays, and correspond
under all box maps.  Only the cube input itself is needed to run a trial
on the cube.

\paragraph{(M1) A single step.}
Put \(j=m-1\), \(L=L_m\), \(P=nD_j\), \(H=TD_j\), \(r=r_j\).
For the transition \(\tau_m=(J_m,J_j)\) there are finite thresholds
\(B(\tau_m)\), \(C_s(\tau_m)\).  If
\(\widehat\beta_j\ge B(\tau_m)\) and \(H\ge P\ge C_s(\tau_m)r\),
the kernel of \cite[\S 7.1, pp.~37--38]{I} takes the input to an exact
density of class \(\mathcal C_j(n,T)\) except possibly for the new
coupling's band.  The estimates and choices in
Theorem~\ref{step:theorem} give the following more precise conclusions.

\begin{enumerate}[label=\textup{(\roman*)}]
\item The update is
\begin{equation}\label{flow:drift}
 \beta'=\beta+\alpha+\varepsilon,\qquad
 |\alpha+\varepsilon+b_0\log L|\le c_\beta(J_m)+1.
\end{equation}
Here \(\alpha\) comes from the period limit of \cite[(7.2), p.~43]{I}
at fixed block ratio.  The number \(\varepsilon\) is given by
\eqref{flow:shift} for the family \(F\) before the reset, with absolutely
convergent sums.

\item For any output anchor \(o\), with \(\Lambda'=\Lambda_j(T)\),
\begin{equation}\label{flow:scalar}
\begin{aligned}
 v'&=L^4v+\lambda(\beta)
       -\frac{\log\det A^\flat}{2|\Lambda'|}
       -\sum_{i:o_i=o}F_i(1),\\
 &\hspace{1em}\sum_{i:o_i=o}e^{a_j d_r(X_i)}|F_i(1)|\le\sigma .
\end{aligned}
\end{equation}
One may take \(\sigma=1\).  Include in \(F\) the degree-zero labels
at power \(\beta^{-1}\) moved separately to the scalar in
\cite[p.~169]{I}.  Their affine Hessians are zero.  The factor
\(\lambda(\beta)\) in \cite[(11.3), p.~136]{I} depends only on the
coupling, the block-noise parameter, \(L\) and \(G\).

Using the same tree in every block, \(A^\flat\) satisfies
Lemma~\ref{flow:det} with range \(W\le r\), time period \(H>2W\),
and \(|\mathcal V|=(3L^4+1)P^3\dim G\).  Indeed \(L^4-1\) of the
\(4L^4\) links per block are tree links.  In changing the tree the
\emph{unprojected} flat rows annihilate gradients whose potentials
vanish at the roots, by \(d_1d_0=0\) and
\(Q_r d_0 u=d'_0(u|_{\rm roots})\)
\cite[\S 8.7.2, pp.~72--73]{I}.  One
then restricts the common quadratic form to the two tree slices.
The time blocks are independent of \(H\) and the constants \(c,C\)
can be chosen for this transition alone.

\item At fixed periods, the output data depend continuously on an
input varying continuously in the stated norms, with fixed lists,
thresholds and selectors and locally uniform tails as in
\cite[Theorem~7.1, p.~47]{I}.  This includes continuity of the
coupling and scalar throughout each admitted part of a trial.
\end{enumerate}

\paragraph{(M2) Locality.}
Compare two such integrations with the same \(P\), coupling and array
data.  If all boxed input labels correspond, the \(F\) families
correspond under all output box maps.  The two shifts \(\varepsilon\)
are equal, and the boxed \(E',K'\) correspond as well.  If in addition
the input labels correspond under every time map, so do \(F,E',K'\),
including the degree-zero labels in \eqref{flow:scalar}.  The common
length limit for a time map is one quarter of the shorter period at
that level.  This is Theorem~\ref{local:theorem}, used in
Section~\ref{sec:step} first for the individual coefficients and then,
once the Hessian sums converge, for the reset.  The scalar \(v\)
factors out of the integral.  Equality of the two input scalars is
unnecessary.

\paragraph{(M3) The Wilson start.}
For \(\widehat\beta_N\) above the stage threshold, every trial starts
in \(\mathcal C_N(n,T)\) with \(v_N=0\), continuously throughout the
band.  For a common trial coupling the initial labels correspond under
all box and time maps.  Sections~\ref{sec:start} and~\ref{sec:flags}
prove this for the chosen arrays and masks, culminating in
Theorem~\ref{flags:startup}.

\paragraph{(M4) A common schedule.}
For the transition \(j+1\to j\) use the \(q\) of
Lemma~\ref{flow:det} and \(\sigma\) of \eqref{flow:scalar} to put
\[
 \sigma_j=\frac{(3L_{j+1}^4+1)\dim G}{1-q}+2\sigma,\qquad
 \kappa_j=\min\{\log(1/q),a_j/20\}.
\]
By Theorem~\ref{schedule:theorem} one can fix a schedule independent
of \(b,N,n,T\) and positive constants \(b_{**},C_*,\sigma_*,\kappa_*,a_*\).
For \(b\ge b_{**}\) and \(n\ge C_*\ell^2\) it meets all thresholds
of (M1)--(M3) at every depth and satisfies
\begin{equation}\label{flow:schedule}
\begin{aligned}
 \frac{c_\beta(J_m)+1}{\log L_m}
      &\le\min\{b_0/4,J_m^{-2}\},\\
 \sigma_j&\le\sigma_*D_j,\qquad
 \kappa_j\ge\kappa_*D_j^{-1/8},\qquad a_j\ge a_* .
\end{aligned}
\end{equation}
The first inequality is the barrier condition of \cite[(16.6)]{I}.
We take the period thresholds large enough that \(P\ge60\) throughout.

\subsection{Tuning and passage to the infinite cylinder}

\begin{theorem}[Density on long tori]\label{flow:density}
Assume Hypothesis~\ref{hyp:input} and fix the schedule of (M4).
There are positive constants \(b_*,C_*,C,c\) independent of the
cutoff such that for \(b\ge b_*\), \(n\in4\N\), \(n\ge C_*\ell^2\)
and every \(N\ge0\), the following holds.  One bare coupling
\(\beta_N=\beta_N^N\) gives actual Wilson runs on all
\(\Lambda_N(T)\), \(T\in4\N\), \(T\ge n\).  At every level \(m\) the
density belongs to \(\mathcal C_m(n,T)\) and its coupling
\(\beta_m^N\) is independent of \(T\), with
\begin{equation}\label{flow:tuning}
 b+\tfrac12 b_0\log D_m\ \le\ \beta_m^N\
                      \le\ b+2b_0\log D_m .
\end{equation}
In particular \(\beta_0^N=b\).

The level-zero densities satisfy \textup{(T1)} of
Section~\ref{sec:coarse} for all these \(T\), and \textup{(T2)} for
\(T\ge\max\{n,C\ell^2\}\), with \(\beta^T=\beta=b\),
\(a=c/\ell^2\ge 1/b\) and \(C_N\le C\).  The datum on the infinite
cylinder may depend on \(N\).
\end{theorem}

\begin{proof}
\emph{Shooting on the reference cube.}
Write \(I_m\) for the closed interval in \eqref{flow:tuning}, contained
in the band at \(m\).  For \(N=0\) take \(\beta_0=b\).  Otherwise
vary the bare coupling over \(I_N\) and use (M3) and (M1) on the
cube, carrying the full density at each step.  Stop at the first strict
exit from one of the \(I_m\).  We recall the argument of
\cite[Lemma~16.2, pp.~196--197]{I}, since admissibility of the input
must precede the application of (M1).

By \eqref{flow:drift} and \eqref{flow:schedule} the decrement on
passing from \(m\) to \(m-1\) lies between
\(\tfrac34 b_0\log L_m\) and \(\tfrac54 b_0\log L_m\).
At the lower endpoint of \(I_m\) this puts the output strictly below
\(I_{m-1}\), and at the upper endpoint strictly above.  Thus both
types of first exit occur.  Each type defines a relatively open set
of trials.  Indeed, before the input to the exiting step, every earlier
value is strictly interior, since hitting a barrier forces an exit at
the next step.  Continuity in (M1) and (M3) keeps these earlier steps
admitted for nearby trials.  For an interior input the strict exit
persists.  For an endpoint input a nearby trial either exits through that
same side at the input or takes the step and exits on that side by
continuity.  The two disjoint open sets cannot cover \(I_N\).
A remaining trial reaches \(I_0=\{b\}\), proving \eqref{flow:tuning}
on the cube.

\emph{The same trial at larger periods.}
Fix this bare coupling.  We prove downwards in \(m\) that each run
has reached level \(m\) in its class, with the same coupling and boxed
labels as the cube.  This holds at \(N\) by (M3).  At any subsequent
step the common input coupling is in its band.  Apply (M1) and (M2)
with the actual cube as reference.  The period-limit coefficient
\(\alpha\) is common since the arrays are the same.  Correspondence of
\(F\) gives the same \(\varepsilon\) by Proposition~\ref{flow:reset}.
Thus the new coupling belongs to \(I_{m-1}\) on both tori.  The output
families correspond in every box and the output lies in its class,
completing the induction.  Box correspondence between any two time
lengths follows by factoring the chart through a box on the cube.

\emph{The finite density.}
The block kernel has unit mass against product probability Haar measure
for every fine field.  Conditional on each choice of the predictors
\(Q_e\), its factors are translates of the normalized function
\(Z_{\beta\kappa}^{-1}\exp(-\beta\kappa s)\)
\cite[pp.~37--38]{I}.  Integration over the choices preserves unit
mass and positivity.  Starting with the unnormalized Wilson weight gives
for the level-zero density
\[
               q^T(V)\ge0,\qquad \int q^T(V)\,\dd V=Z_N(T).
\]
The pointwise representation \eqref{flow:format} and (C2) give
\eqref{coarse:density}--\eqref{coarse:forced}, with the two bounds
\(b^{-11/10}\) and \(\exp(-M^{1/5})\).  All path bounds in (C1)
use the fixed stage \(J_0\).  This proves (T1).

\emph{Coefficients on the cylinder.}
Take \(n\le T\le T'\).  By (M3) and the time assertion of (M2), now
using box correspondence between these two tori at each step, the
families \(E,K\), and also \(F\) when present, correspond on every
interval of at most \(TD_m/4\) slices at level \(m\).

Put \(S=(\Z/n\Z)^3\).  To define the level-zero labels on
\(S\times\Z\) in a finite interval of \(k\) slices, take all labels
with \(X^+\) in that interval from any period
\(T\ge\max\{n,4k\}\).  Correspondence gives the same list, including
its multiplicities, for every such period.  More explicitly, group the
labels by the two extreme times of \(X^+\), then take each group just
once in the interval between those extrema.  This constructs one family
on the cylinder without choosing identifications of duplicate labels
on overlapping intervals.  It retains translation and time-reflection
symmetry by (C4).  Each finite partial sum in (C2) at a given site
occurs on a sufficiently long torus with the same norms.  Indeed, all
its tested links then lift in a common interval and the anchor distances
are unchanged.  A fixed cylinder cover projects to a torus cover, and
a minimizing torus cover of no greater size lifts for sufficiently
large \(T\), since its connected union has bounded time extent.
Thus cover numbers agree as well.  Taking suprema of the partial sums
passes (C2) to the cylinder.

\emph{The scalar.}
Let \(\eta_j=|v_j(T)-v_j(T')|\).  We have \(\eta_N=0\).
For \(0\le j<N\) compare \eqref{flow:scalar} on the two output
tori of the step \(j+1\to j\).  The term \(\lambda(\beta)\) cancels.
Apply Lemma~\ref{flow:det} at \(\tau=TD_j\), \(\tau'=T'D_j\)
and divide by twice the spatial volume in lattice units.  With
\(L=L_{j+1}\) the determinant contribution is bounded by
\[
                \frac{(3L^4+1)\dim G}{2(1-q)}
                                      q^{TD_j/r_j}.
\]
At the chosen anchor, \(F_i(1)\) cancels for every label contained
with \(X_i^+\) in \(TD_j/4\) slices.  To see this for the entire
list, lift time relative to the anchor.  Within a quarter period the
relative positions are unique, and the translated interval maps
identify exactly the labels with those positions.  On either torus
every remaining label has, by Lemma~\ref{flow:covers},
\[
          d_{r_j}(X_i)\ge\frac{TD_j}{4(2r_j+3)}
                              \ge\frac{TD_j}{20r_j}.
\]
Its contribution is therefore covered by the exponential weight of
\eqref{flow:scalar}.  Together the estimates give
\begin{align*}
 \eta_j&\le L_{j+1}^4\eta_{j+1}
               +\sigma_j\exp(-\kappa_j TD_j/r_j),\\
 \eta_0&\le\sum_{j=0}^{N-1}D_j^4\sigma_j
                                \exp(-\kappa_j TD_j/r_j).
\end{align*}
By Lemma~\ref{schedule:radius},
\(r_j\le2\ell^2D_j^{1/8}\), including the rounding at level zero.
Using \eqref{flow:schedule} and \(y=\kappa_*T/(2\ell^2)\) gives
\[
                 \eta_0\le\sigma_*\sum_{j=0}^{N-1}
                                 D_j^5 e^{-y D_j^{3/4}}.
\]
For \(y\ge12\), the inequality \(D^{3/4}\ge1+\tfrac34\log D\)
bounds each summand by \(e^{-y}D_j^{-4}\).  Since \(D_j\ge3^j\)
the sum is at most \(2e^{-y}\).  It follows that \(v_0(T)\) has a
limit \(v\) and that
\begin{equation}\label{flow:vlimit}
             |v_0(T)-v|\le 2\sigma_*e^{-\kappa_*T/(2\ell^2)}
             \qquad (T\ge24\ell^2/\kappa_*).
\end{equation}

\emph{Comparison at a site.}
Use the cylinder datum with this \(v\) and coupling \(b\).  All
labels fitting in \(T/4\) slices match exactly modulo time translation
by \(T\).  Count every other label separately on the two spaces.
With \(R=2B+3\) its cover number is at least \(T/(4R)\).
By \eqref{flow:hit} for the regular labels, and directly by the second
bound of (C2) for the forced labels, the two site sums in
\eqref{coarse:agreement} are bounded, respectively, by
\[
  2b^{-11/10}(1+16R/a_*)^4 e^{-a_*T/(8R)},\qquad
  2w_0 e^{-a_*T/(4R)} .
\]
The prefactors are at most two for large \(b\).  Combine these
estimates with \eqref{flow:vlimit} and \(R=O(\ell^2)\) to obtain
\eqref{coarse:agreement} with rate \(c/\ell^2\) and a uniform
constant.  Increasing \(b_*\) ensures \(c/\ell^2\ge1/b\).
\end{proof}

For clarity, the five properties used next in
Section~\ref{sec:coarse} have the following sources in this density.
The chord there is exactly \(r_p\) here.  The two branches of
\eqref{flow:base} give (F1).  The second term is a positive square
with a selector of range \(O(1+\log(1/t))\), since \(r_q\le2\).
Its row and column estimates in (C1), with \(\|k_q\|\le r_q\), give
the input to (F2).  For (F3) the curvature corrections are tested on
their full paths, so the fixed-plaquette sums cost at most
\(C(bt^3+\Upsilon_0 t^2)\) with
\(\Upsilon_0=2M^{c_{\rm loop}(J_0)}\).  The remaining row products
with a long path have the exponential path weight, and the regular
sum has the first bound of (C2).  Finally the forced predicate and
the second bound of (C2) give (F4).  The strict flag test and the empty
product in \eqref{flow:format} give (F5).  The per-slice estimates
below also use the upper size constraint on \(n\).  The tuning and
comparison above used only its lower bound.

\section{Slab estimates from the coarse density}\label{sec:coarse}

In this section and Section~\ref{sec:renew} we write $L$ for the
spatial side $n$, so $S=(\Z/L\Z)^3$. This frees $n$ for lengths of
time intervals. We keep $B=\lceil\ell^2\rceil$ for the level-zero
cover radius and use $r_0$ for a shorter length, of order $\ell$.
Recall that
\[
  \ell=\log b,\qquad M=\exp((\log\ell)^2),\qquad t=M/\sqrt b .
\]
We first specify which properties of the output of
Theorem~\ref{flow:density} enter the spectral argument.

\subsection{The two density hypotheses}

Fix $N$ and use one bare coupling for all time periods. Let
$q^T$ be the density of the Wilson weight blocked down to
$S\times(\Z/T\Z)$, relative to product probability Haar measure
$\dd V$ on its $\SU(2)$ links. Identify $\SU(2)$
with the unit quaternions. Write $\operatorname{ch}(g)=|g-1|$,
so $\operatorname{ch}(g)^2=2s(g)$. Multiplication on either side is
isometric, and hence the chord is invariant under inversion and
conjugation and is subadditive under products. For a plaquette $p$
put $r_p=\operatorname{ch}(V_p)$.

\paragraph{(T1) Finite periods.}
For every $T\in4\N$ with $T\ge T_0(N)$ we have, for every field,
\begin{equation}\label{coarse:density}
  q^T(V)=e^{v^T L^3T-A^T(V)}F^T(V)\ge0,\qquad
  \int q^T\,\dd V=Z_N(T).
\end{equation}
The data are real and have the form of \cite[(7.3)--(7.4)]{I}.
The flagged set $\operatorname{Bad}(V)$ consists of the vertices of
plaquettes with $r_p>t$. Write $G_X$ for the event that $X$ is free
of flags. The action consists of the clipped base at coupling
$\beta^T\in[b/2,2b]$, the indicated curvature corrections of degrees
three, four and two, and the regular terms
$\mathbf 1_{G_{X_i}}E_i^T$. The first two corrections carry a factor
$\beta^T$. Each correction carries its good-set indicator on the
complete path and plaquette data. We use the same infinite-lattice
arrays evaluated periodically, with the row, column, path and loop
bounds of (C1). Their precise uses are given below.

The forced sum $F^T$ runs over families of labels $\alpha$ with
pairwise disjoint supports $X_\alpha$ and nonempty inventories
$D_\alpha\subset X_\alpha$ partitioning $\operatorname{Bad}(V)$.
Such a family is called an \emph{exact cover}. Its weight is the
product of the $K_\alpha^T(V)$, which include the predicates
$\operatorname{Bad}(V)\cap X_\alpha=D_\alpha$.
Every field and record dependency belongs to the support $X$,
with the extra one-plaquette region of the final flag tests included
in $X^+$. We use $X$ for the disjointness test.

Let $d_B(X)$ be the minimum number of radius-$B$ balls in the
maximum norm covering $X$ with nearest-neighbour connected union.
For a fixed $\sigma>0$ the bounds needed from (C2) are
\begin{align}
 \sup_x\sum_{i:o_i=x} e^{\sigma d_B(X_i)}
      \sup_{G_{X_i}}|E_i^T| &\le b^{-11/10},\label{coarse:regular}\\
 \sup_x\sum_{\alpha:x\in X_\alpha} e^{\sigma d_B(X_\alpha)}
      \|K_\alpha^T\|_\infty &\le e^{-M^{1/5}}.\label{coarse:forced}
\end{align}
Here $o_i\in X_i$ is the anchor and the forced norm is over all
fields with the predicates included in the value.

\paragraph{(T2) One datum on the infinite cylinder.}
On $S\times\Z$ there are $\beta,v,E_i,K_\alpha$ with the same
format and bounds, invariant as a labelled collection under time
translations and time reflection. The \emph{hull} of a term is
the smallest time interval containing everything it reads, including
the sites of all paths, the masks and the final tests. We include
the support and its tested neighbourhood even when some dependence
cancels. Write $H$ for this interval and $|H|$ for its number of
slices.

Compare labels modulo time translation by $T$. Matched labels
retain the supports, inventories, paths and predicates under the
identification. Unmatched labels on either side are compared with
zero, including time-winding labels and cylinder labels of hull
length at least $T$. It suffices to match labels contained in
$T/4$ consecutive slices and count all others as unmatched.
For some $a\ge 1/b$ independent of $N$, and $C_N<\infty$,
\begin{equation}\label{coarse:agreement}
\begin{aligned}
 &|\beta^T-\beta|+|v^T-v|
 +\sup_x\sum_{i:x\in X_i}\sup_{G_{X_i}}|E_i^T-E_i|\\
 &\qquad+\sup_x\sum_{\alpha:x\in X_\alpha}
           \|K_\alpha^T-K_\alpha\|_\infty
 \le C_N e^{-aT} .
\end{aligned}
\end{equation}
For the unmatched terms take the site sums on their respective
spaces. In Theorem~\ref{flow:density} the two couplings are both $b$.
The proof here also allows separate coefficients for spatial and
temporal planes in the direct terms and rows, provided the band
and comparison apply to each coefficient.

\begin{theorem}\label{coarse:gap}
There are $C_{\rm box}\ge200$, $c_2>0$, $C<\infty$ and $b_*$
depending only on the fixed level-zero bounds such that the
following holds for $b\ge b_*$ and $L\in4\N$ in the window
\begin{equation}\label{coarse:window}
   C_{\rm box}\ell^2\le L,\qquad L^7\ell^2\le c_2 M^2 .
\end{equation}
Under (T1) and (T2) the energies of $\mathcal T_N^{D_N}$ satisfy
\[
    E_1-E_0\ \ge\ \exp(-C L^3 M\sqrt b).
\]
The estimate is uniform in $N$.
\end{theorem}

We may increase $C_{\rm box}$ to meet the shortest-period
requirement of Theorem~\ref{flow:density}. The window contains
multiples of four for large $b$, since $M$ outgrows every power of
$\ell$. We will compare open intervals of the coarse action to the
leading eigenvalue of the Wilson transfer operator. Section~\ref{sec:renew}
uses these estimates to prove Theorem~\ref{coarse:gap} by locating
the next possible pole of the trace series.

Throughout the proof $c,C>0$ can change from line to line and
depend only on the fixed level-zero bounds. All estimates hold
after increasing $b_*$. In particular $L\le M=b^{o(1)}$. Define
\[
   M'=\frac{M}{200L^2},\qquad t'=\frac{t}{200L^2}=\frac{M'}{\sqrt b}.
\]
By \eqref{coarse:window}, $M'\to\infty$ uniformly in the window.

\subsection{Five consequences of the density format}

Consider first the cylinder datum. We separate the large positive
parts of the action from the terms whose suprema are summable with
a small bound. All paths are kept in their own symmetry channels
before averaging, as in \cite[Sections 7.3--7.4]{I}.

\paragraph{(F1) Direct costs.}
Write $c_{\rm dir}=c_d>0$ and $c_{\rm lin}=b_f>0$ for the
coefficients in \eqref{flow:base}. The cost of $p$ is
\[
 D_p=\beta_p
 \begin{cases}
    c_{\rm dir}r_p^2/2 & r_p\le t,\\
    c_{\rm lin}t r_p   & r_p>t.
 \end{cases}
\]
It is nonnegative. The band for $\beta_p$ gives
\[
 \frac{b c_{\rm dir}}4 r_p^2\le D_p\le b c_{\rm dir} r_p^2
 \quad (r_p\le t),\qquad
 D_p\ge c_1(M')^2 \quad (r_p>t'),
\]
where $c_1=\min(c_{\rm dir},c_{\rm lin})/4$. On the linear branch
we used $t r_p\ge t^2\ge(t')^2$.

\paragraph{(F2) Truncated squares.}
Write $k(g)$ for the Lie algebra projection of $(g-g^\dagger)/2$.
In the representation norm $|k(g)|\le\operatorname{ch}(g)$.
The row $(\mathcal L_V k)_p$ is a sum over plaquettes $q$ and paths
$\gamma$ of transported $k(V_q)$ with coefficients
$l_{pq\gamma}$. Write $|\gamma|$ for the lifted path length.
For some $w>0$ and $C_J\ge1$ the absolute row and column sums of
$|l_{pq\gamma}|e^{w|\gamma|}$ are bounded by $C_J$.
We can decrease $w$ to use the same rate for the correction
arrays. The relaxed selector $m_p$ tests
$r_q\le t\exp(d(p,q)/r_{\rm sel})$ in the given channel, with
fixed $r_{\rm sel}>0$. Since $r_q\le2$, the range including all
endpoints is at most $C_{\rm sel}(1+\log(2/t))$ for a fixed
$C_{\rm sel}$.

Choose $C_r$ large enough that, for
$r_0=4\lceil C_r\ell/4\rceil$, this range is at most $r_0/4$
and $w C_r/16\ge20$. In every row retain the paths of length
at most $r_0/8$ to form $(\mathcal L_V^< k)_p$. Put
\[
    Q_p=\frac{\beta_p}{2}m_p(V)\,|(\mathcal L_V^< k)_p|^2\ge0 .
\]
These terms read sites at distance at most $r_0/4$ from their
row anchor $x_p$, allowing for the plaquette endpoints.
For every set $W$ of sites,
\begin{equation}\label{coarse:rows}
    \sum_{p:x_p\in W} Q_p
        \le C_2 b\sum_{q:d(q,W)\le r_0/4} r_q^2 .
\end{equation}
Indeed, isometry of transport and Cauchy--Schwarz bound the
squared norm by $C_J\sum_{q,\gamma}|l_{pq\gamma}|r_q^2$ over
the retained paths. Summing and applying the column bound proves
\eqref{coarse:rows} with $C_2=C_J^2$, enlarging $C_J$ to include
the fixed orientation multiplicities. The same bound holds after
averaging the channels. In this estimate each contributing
plaquette has all its endpoints within $r_0/4$ of the relevant
anchor.

\paragraph{(F3) Small action terms.}
Write $\Phi_a$ for the remaining summands of the action and $H_a$
for their hulls. Resolve the difference of the full and truncated
squares into individual products of two path contributions,
retaining $m_p$ in each product. With $e_1=b^{-1/3}$ there is
$c_0>0$, common to (F3) and (F4), such that for every slice
$\tau$ and $s\ge0$,
\begin{equation}\label{coarse:small}
 \sum_{a:\,\tau\in H_a,\ |H_a|\ge s}
              \|\Phi_a\|_\infty \le e_1 e^{-c_0 s/B}.
\end{equation}
To see this, first fix an anchor in a curvature correction of
degree $m=3,4,2$ and let $p_{\rm len}$ denote the total path and
plaquette length. The bound on the absolute coefficients weighted
by $e^{w p_{\rm len}}$ is $C_J$ in degrees three and four and
$2M^\theta$ in degree two, with $\theta=c_{\rm loop}(J_0)$ the
fixed loop exponent of \cite[Section 16]{I}. On the indicated good set every curvature
factor has norm at most $t$. Thus the weighted sum of suprema
at an anchor is at most
\[
                 C\bigl(bt^3+bt^4+M^\theta t^2\bigr).
\]
For the discarded products of row entries use $p_{\rm len}$ equal
to the sum of the two path lengths. One length exceeds $r_0/8$.
Using $|k|\le2$, the two row bounds give a sum at weight
$e^{w p_{\rm len}/2}$ of at most $C b e^{-w r_0/16}$.

For both types of path term the hull length is bounded by
$C_H(B+p_{\rm len})$ for a fixed $C_H\ge1$. For the corrections
this follows by projecting the indicator cover of size at most
$C(1+p_{\rm len}/B)$ onto time, and for the rows it follows
from the range of $m_p$. At a fixed spatial anchor each translated
term has at most $|H_a|$ time translates covering $\tau$.
Choose $0<c_0\le\min(w/(8C_H),\sigma/12)$. Then
\[
 |H_a|e^{c_0 |H_a|/B}\le C B e^{w p_{\rm len}/2}.
\]
Consequently the sum in \eqref{coarse:small} from these terms is
at most
\[
 C L^3 B\bigl(bt^3+bt^4+M^\theta t^2+b e^{-w r_0/16}\bigr)
           e^{-c_0s/B}.
\]

For a regular term the connected union of balls projects to an
interval of at most $(2B+1)d_B(X_i)$ slices. The extra flag tests
extend this by at most two. If the anchor is $d$ slices from $\tau$
and $\tau\in H_i$, then
\[
        d+1\le |H_i|\le (2B+1)d_B(X_i)+2.
\]
By \eqref{coarse:regular} the contribution for this $d$ and
$|H_i|\ge s$ is at most
\[
 2L^3 b^{-11/10}
 \exp\left(-\sigma\frac{\max(s,d+1)-2}{2B+1}\right).
\]
Using $\max(s,d+1)\ge(s+d+1)/2$ and summing in $d$ gives
$C L^3 B b^{-11/10} e^{-c_0s/B}$. Together the prefactors are
$b^{-1/2+o(1)}$ or smaller, which proves \eqref{coarse:small}.

\paragraph{(F4) Forced terms.}
The inventory predicate and \eqref{coarse:forced} give
\[
 K_\alpha=0\quad\text{unless}\quad
 X_\alpha\cap\operatorname{Bad}(V)=D_\alpha\ne\varnothing,\qquad
 \sup_x\sum_{\alpha:x\in X_\alpha}\|K_\alpha\|_\infty
                   \le e^{-M^{1/5}}\le\tfrac12.
\]
Also,
\begin{equation}\label{coarse:forcedtail}
 \sum_{\alpha:\,\tau\in H_\alpha,\ |H_\alpha|\ge s}
                 \|K_\alpha\|_\infty\le e^{-c_0s/B}.
\end{equation}
Indeed, take $d$ to be the minimum time distance from $\tau$
to $X_\alpha$. The hull still satisfies the preceding two-sided
length bound since the covering union is connected, even for
disconnected $X_\alpha$. Sum \eqref{coarse:forced} over sites on
the at most two slices at distance $d$, then over $d$ as above.
This gives the prefactor $C L^3 B e^{-M^{1/5}}\le1$.

\paragraph{(F5) Flags.}
Equality $r_p=t$ passes the good-field test. If no plaquette has
$r_p>t$, the only exact cover is empty and its weight is one.

\subsection{Comparison on the time circle}

On a field of period $T$, evaluate the cylinder terms by periodic
extension of the field. Keep those of hull length less than $T$,
once per orbit of translations by $T$. Let $A_{\rm per}$ be their
action and $F_{\rm per}$ their forced sum, with exact covers taken
on the circle. A retained hull projects injectively. In particular
the bounds through any slice in (F3) and (F4) pass to the circle
by translating the lift of that slice to a fixed representative.
The same applies to the forced bound through a site.

\begin{lemma}\label{coarse:cover}
For a fixed field the sum over exact covers of the products of
absolute forced weights is at most one. Among covers containing
specified distinct members $\alpha_1,\ldots,\alpha_m$ the bound is
$\prod_{j=1}^m\|K_{\alpha_j}\|_\infty$. Both bounds hold for a
prescribed subset of flagged sites and any subfamily of labels.
\end{lemma}

\begin{proof}
Induct on the number of sites still to be covered. The empty
cover gives the assertion for zero sites. Otherwise choose such a
site $x$. Exactly one member has $x$ in its inventory. Fix this
member, remove its inventory, and discard every remaining support
meeting its support. By induction the residual sum is at most
one. Summing the possible first weights through $x$ costs at most
one by (F4). Fixing the prescribed members first gives the second
assertion, with zero contribution for incompatible choices. The
argument uses only the sum of absolute weights through each site
and also applies to majorants satisfying the same bound of one.
\end{proof}

\begin{lemma}\label{coarse:comparison}
In this section and the next put $a_*=\frac12\min(a,c_0/B)$.
After enlarging $C_N$ and
$T_0(N)$, every field at an allowed period satisfies
\begin{equation}\label{coarse:pointwise}
 \left|e^{-v L^3T}q^T(V)-e^{-A_{\rm per}(V)}F_{\rm per}(V)\right|
       \le C_N e^{-a_*T}e^{-A_{\rm per}(V)}.
\end{equation}
\end{lemma}

\begin{proof}
For the exponent compare $A^T-(v^T-v)L^3T$ with $A_{\rm per}$.
The normalization and regular differences cost at most
$C_N L^3T e^{-aT}$ by \eqref{coarse:agreement}, summing over a
period of anchors for unmatched cylinder terms. The variation
in the coupling costs at most the same up to a constant. Indeed
the path part differentiated in each coupling is bounded per
site by the row and path sums, $r_p\le2$ and $|k|\le2$, since
all thresholds are fixed. The remaining path difference comes
from the omitted cylinder terms. Direct terms and truncated rows
have hulls shorter than $T$ for large $T$. The omitted small
path terms cost at most $T e_1 e^{-c_0T/B}$ by
\eqref{coarse:small}, counting one representative with anchor
in the chosen period. This includes paths winding around time,
since the bounds use their lifted lengths.

For the forced sums take a common label list, assigning weight
zero to a missing member. A matched label has the same inventory
and overlap constraints on both sides. In the difference of each
product telescope one factor at a time. When $\alpha$ is the
changed factor, the absolute weights of all others are bounded
by the maximum of the two absolute values. Their sum through a
site is at most $2e^{-M^{1/5}}\le1$, so Lemma~\ref{coarse:cover}
bounds the remaining sum by one. Thus
\[
 |F^T-F_{\rm per}|
 \le C_N L^3T e^{-aT}+T e^{-c_0T/B},
\]
where the last term also accommodates the full tail in
\eqref{coarse:forcedtail}. This argument applies to the
absolutely convergent sums by finite truncation.

The factor $T$ is absorbed by halving the smaller rate.
For sufficiently large $T$ the exponent difference has modulus
at most one. Using $|e^u-1|\le e|u|$ in this range and
$|F^T|\le1$ proves \eqref{coarse:pointwise}.
\end{proof}

Omit zero eigenvalues and set
\[
 \lambda_j=e^{-E_j-vL^3},\qquad
 \widetilde Z(T)=e^{-v L^3T}Z_N(T)=\sum_j\lambda_j^T .
\]
The transfer operator in Section~\ref{sec:model} has a simple
largest eigenvalue and is positive and trace class. Hence
$\lambda_0>\lambda_1\ge\cdots>0$ and
$\widetilde Z(T)^{1/T}\to\lambda_0$ at fixed $N$. Indeed after
division by $\lambda_0^T$ the sum converges to one by dominated
convergence. Integration of \eqref{coarse:pointwise} gives
\begin{equation}\label{coarse:integrated}
 \left|\widetilde Z(T)-\int e^{-A_{\rm per}}F_{\rm per}\,\dd V\right|
       \le C_N e^{-a_*T}\int e^{-A_{\rm per}}\,\dd V .
\end{equation}
Nonnegativity in \eqref{coarse:density} also gives
\begin{equation}\label{coarse:sign}
                 F_{\rm per}(V)\ge -C_N e^{-a_*T}
                 \qquad\text{for every }V .
\end{equation}
Finally restrict to fields without flags, use (F5), and discard
the nonnegative contribution to $\widetilde Z(T)$ from the rest.
This yields
\begin{equation}\label{coarse:noflags}
 \widetilde Z(T)\ge (1-C_N e^{-a_*T})
       \int_{\operatorname{Bad}(V)=\varnothing}e^{-A_{\rm per}}\,\dd V .
\end{equation}

\subsection{The cost of calm time intervals}

Take $R\in4r_0\N$ with $8r_0\le R\le b^3$. Its final choice is
made in Section~\ref{sec:renew}. Call a term \emph{short} if its
hull has fewer than $R/2$ slices and \emph{long} otherwise.
Direct costs and truncated squares are short. The long small
terms through any slice have total supremum bounded by
\begin{equation}\label{coarse:long}
      k_0=e_1 e^{-c_0R/(2B)},\qquad 4Rk_0\le 1/100 .
\end{equation}
The latter inequality follows from $R e^{-c_0R/(2B)}\le C B$.

For a time interval $J$ the field consists of spatial links in
its slices and temporal links between successive slices. We allow
also a full circle of length at least $R$, with its closing links.
Let $A_J$ sum the short action terms with hull in $J$. By (F3),
$A_J\ge-|J|e_1$. For a partition into consecutive pieces $J_i$,
\begin{equation}\label{coarse:cut}
     A_J\ge \sum_i A_{J_i}-e_1\,\#\{\text{cuts}\}.
\end{equation}
Indeed any omitted term crosses a cut and is either nonnegative
or counted by \eqref{coarse:small} at a slice next to the cut.
Call a field on $J$ \emph{calm} when $r_p\le t'$ for every
plaquette with hull in $J$. For an interval of $n$ slices put
\[
      z_n=\int_{\rm calm} e^{-A_J}\,\dd V_J .
\]
It depends only on $n$ by time translation invariance.

\begin{lemma}\label{coarse:lambda}
For a fixed $C_3>0$, put $\Lambda=\exp(C_3 L^3\ell)$.
With $C_3$ sufficiently large we have
$\Lambda^{-1}\le\lambda_0\le2$.
\end{lemma}

\begin{proof}
By \eqref{coarse:integrated}, Lemma~\ref{coarse:cover} and
$A_{\rm per}\ge-e_1 T$, for large $T$,
\[
        \lambda_0^T\le\widetilde Z(T)\le 2 e^{e_1 T}.
\]
For a lower bound restrict all links in \eqref{coarse:noflags}
to chord distance at most $b^{-1/2}$ from one. The plaquettes
have chord at most $4b^{-1/2}\le t'$. By (F1)--(F3),
$A_{\rm per}\le C L^3T$ there. A ball of chord radius $\delta\le1$
has Haar measure at least $c\delta^3$, by the surface measure
in a coordinate chart of the unit three-sphere. The product
measure of the restricted fields is at least
$(c b^{-3/2})^{4L^3T}$. Taking $T$-th roots in both bounds and
letting $T\to\infty$ through multiples of four proves the claim,
for instance with any fixed $C_3>6$ after increasing $b_*$.
\end{proof}

\begin{lemma}[Calm slabs]\label{coarse:calm}
There is a fixed $C_4>0$ such that, with $C_0=\exp(C_4 L^3\ell^2)$,
\[
             z_n\le C_0\lambda_0^n\qquad(1\le n\le2R).
\]
\end{lemma}

\begin{proof}
Write $m=r_0+1$ and
\[
            h=\frac4{c_{\rm dir}}(m\log\Lambda+4).
\]
For $n\le 2m$ we have $z_n\le e^{2me_1}\le e$, which suffices
if $C_0\ge e\Lambda^{2m}$. Now let $n\ge 2m+1$ and
$J=[0,n-1]$. Define $h_-$ and $h_+$ by summing $b r_p^2$ over
plaquettes contained in the first and last $m$ slices respectively.

\emph{Both ends have cost at most $h$.}
Fix spatial fields $u,w$ at the two ends and integrate
\[
   \mathbf 1_{\{\mathrm{calm},\ h_-\le h,\ h_+\le h\}}e^{-A_J}
\]
over every other link, obtaining a bounded kernel $K(u,w)$.
Reflection in time reverses the ends and preserves the integrand
and Haar measure. Thus $K$ is self-adjoint on the $L^2$ space of
a spatial slice, with probability Haar measure. The corresponding
part of $z_n$ is bounded for every even $k\ge2$ by
\[
   \langle\mathbf 1,K\mathbf 1\rangle\le\|K\|
         \le(\Tr K^k)^{1/k}.
\]
Here $K$ is Hilbert--Schmidt, so the trace sums the $k$-th
powers of its real eigenvalues.

For $k\in4\N$ the trace glues $k$ copies $J_i$ of $J$ cyclically,
sharing one spatial slice at each join. The period is $T=k(n-1)$.
The integral has all the indicated restrictions and weight
$\exp(-\sum_i A_{J_i})$. Every plaquette lies in some $J_i$,
so the circle is calm. We compare the exponent with $-A_{\rm per}$
for large $k$. A term repeated at a shared slice can increase
the exponent only if it is small, at cost at most $e_1$ per join.
A short term omitted from every $J_i$ crosses a shared slice.
Omitted small terms cost at most another $e_1$ per join.
An omitted row has its anchor within $r_0/4$ of that slice,
so every plaquette in \eqref{coarse:rows} for this row lies in
one of the two adjoining end intervals of $m$ slices. Thus these
rows cost at most $C_2(h_+(J_i)+h_-(J_{i+1}))\le2C_2h$ per join.
All long terms of the action cost at most $Tk_0$. By
\eqref{coarse:long} and $n\le2R$ we get
\[
    -\sum_i A_{J_i}\le -A_{\rm per}+k(2C_2h+1).
\]
It follows from \eqref{coarse:noflags} that
$\Tr K^k\le 2 e^{k(2C_2h+1)}\widetilde Z(T)$.
Taking $k$-th roots and letting $k\to\infty$ bounds this part
of $z_n$ by $e^{2C_2h+1}\lambda_0^{n-1}$.

\emph{An end has cost greater than $h$.}
On $h_->h$, cut after the first $m$ slices and call the remaining
interval $J'$. Since the field is calm, (F1) and \eqref{coarse:cut}
give
\[
     A_J\ge (c_{\rm dir}/4)h_- -1+A_{J'},
\]
using $(m+1)e_1\le1$. Integrate the discarded links with their
probability measure. This part contributes at most
$e^{1-c_{\rm dir}h/4}z_{n-m}=e^{-3}\Lambda^{-m}z_{n-m}$.
The same bound holds for $h_+>h$. Altogether
\[
   z_n\le e^{2C_2h+1}\Lambda\lambda_0^n
                +2e^{-3}\Lambda^{-m}z_{n-m}.
\]
By Lemma~\ref{coarse:lambda}, $\Lambda^{-m}\le\lambda_0^m$.
Induction therefore works if
$C_0\ge 2e^{2C_2h+1}\Lambda^{2m+1}$, which also covers the
initial lengths. Choose $C_4$ large enough for this inequality,
possible since $m\le C\ell$ and $h\le C L^3\ell^2$.
\end{proof}

\subsection{Intervals containing large plaquettes}

Let $J$ be an interval or circle made of $k$ consecutive blocks
of length $n\in r_0\N$, $n\le R$. For a circle require $k\ge2$
and $kn\ge R$. Subdivide the blocks into slabs of $r_0$ slices.
Mark a slab \emph{bad} if it meets the hull of a plaquette in $J$
with $r_p>t'$. In particular a plaquette across a cut marks both
neighbouring slabs. For $Q$ a subset of the blocks let $\Omega_Q$
be the event that the blocks containing no bad slab are precisely
the members of $Q$.

\begin{lemma}[Bad slabs]\label{coarse:bad}
Put
\[
 u=e^2 C_0^2\Lambda^{r_0}\exp\bigl(-c_1(M')^2/2\bigr),
 \qquad \eta=2uR/r_0 .
\]
If $uR/r_0\le1$, then
\begin{equation}\label{coarse:blockbound}
  \int_{\Omega_Q}e^{-A_J}\,\dd V_J
       \le(e z_n)^{|Q|}\bigl(\eta\lambda_0^n\bigr)^{k-|Q|}.
\end{equation}
\end{lemma}

\begin{proof}
Fix the set of bad slabs. A run is a maximal consecutive string
of bad slabs, using cyclic adjacency on a circle. Each plaquette
marking a slab has its entire hull within that run and marks at
most two slabs. Thus a run $I$ of $q$ slabs contains at least
$q/2$ distinct plaquettes with chord greater than $t'$. By (F1)
and (F3),
\[
          A_I\ge c_1(M')^2 q/2-q r_0 e_1 .
\]
Cut at both ends of each run and each block of $Q$. A run
occupying the whole circle requires no cut. Besides the runs
and the blocks of $Q$, the remaining pieces are calm. They
contain no complete block, since such a block would belong
to $Q$. Each therefore has length less than $2n\le2R$. Each
is adjacent to a run, since every block outside $Q$ contains
a bad slab. There are at most two such pieces per run.

By \eqref{coarse:cut} the cuts cost at most
$\exp(2e_1(|Q|+\#\{\text{runs}\}))$. The temporal links across
the cuts integrate to one after we drop the residual constraints
across cuts. Each block of $Q$ costs at most $z_n$ and each
additional calm piece of length $j$ costs at most
$C_0\lambda_0^j$ by Lemma~\ref{coarse:calm}. Factoring out
$\lambda_0^{(k-|Q|)n}$ leaves a factor $\lambda_0^{-q r_0}$
for a run of $q$ slabs, bounded by $\Lambda^{q r_0}$.
Since $2e_1\le1$ and $r_0e_1\le1$, the contribution for this
fixed set of bad slabs is at most
\begin{align*}
 &(e z_n)^{|Q|}\lambda_0^{(k-|Q|)n}
   \prod_{I}\left(C_0^2 e^{1+q_I}\Lambda^{q_I r_0}
       e^{-c_1(M')^2 q_I/2}\right)\\
 &\hspace{12mm}\le (e z_n)^{|Q|}\lambda_0^{(k-|Q|)n}
                           u^{\sum_I q_I},
\end{align*}
where $q_I$ counts slabs in the run $I$. Finally sum over
nonempty sets of bad slabs in each block outside $Q$. Each
such block supplies the factor
\[
       (1+u)^{n/r_0}-1\le e^{un/r_0}-1\le 2un/r_0\le\eta.
\]
\end{proof}

This is where we fix the upper bound in \eqref{coarse:window}.
Choose $C_{\rm run}$ with
\[
       \log(e^2 C_0^2\Lambda^{r_0})\le C_{\rm run} L^3\ell^2 .
\]
Such a constant exists by the choices of $C_r,C_3,C_4$.
Take $0<c_2\le c_1/(4\cdot 200^2 C_{\rm run})$. Then
\[
    C_{\rm run} L^3\ell^2\le c_1(M')^2/4,\qquad
    u\le e^{-c_1(M')^2/4}\le b^{-5}.
\]
The last inequality holds for large $b$, since the first bound
implies $c_1(M')^2/4\ge5\ell$. As $R\le b^3$, this gives
$\eta\le1/100$. The estimate comes from the action cost within
a run and the lower bound for $\lambda_0$ on an explicit set
of fields. It requires no probability bound for flags.

\begin{lemma}\label{coarse:lower}
If $n\in r_0\N$ and $R/2\le n\le R$, then
$z_n\ge\lambda_0^n/4$.
\end{lemma}

\begin{proof}
Use the circle of length $T=kn$ with $k\in4\N$ large. By
\eqref{coarse:integrated}, Lemma~\ref{coarse:cover} and
\eqref{coarse:long}, replacing the full action by the short one
gives
\begin{align*}
 \lambda_0^{kn}\le\widetilde Z(T)
 &\le 2e^{Tk_0}\sum_Q\int_{\Omega_Q} e^{-A_J}\,\dd V_J\\
 &\le 2e^{Tk_0}\bigl(e z_n+\eta\lambda_0^n\bigr)^k ,
\end{align*}
by Lemma~\ref{coarse:bad} and the binomial formula. Taking $k$-th
roots and letting $k\to\infty$ yields
$\lambda_0^n\le e^{1/100}(e z_n+\lambda_0^n/100)$, which gives
the stated lower bound.
\end{proof}

\subsection{Joining calm spatial fields}

The lower bound on return weights will require a connection
between any two calm spatial fields. We give the construction
for $\SU(2)$, using the quaternion description to control three
almost commuting holonomies simultaneously.

\begin{lemma}\label{coarse:join}
Let $r_2\in r_0\N$ satisfy $100/t\le r_2\le200/t$. For spatial
fields $u,u'$ on $S$ with all plaquette chords at most $t'$,
there is a field on slices $0,\ldots,r_2+1$, Borel in $(u,u')$,
with first and last slices $u,u'$ and the following properties.
\begin{enumerate}[label=(\roman*)]
 \item Every plaquette has chord at most $t/4$.
 \item Every temporal plaquette in the first and last layers
       equals the identity.
 \item All links on and between three consecutive interior slices
       equal the identity.
\end{enumerate}
\end{lemma}

\begin{proof}
Such lengths exist for large $b$, since $r_0 t\to0$. We will
reach the trivial field from $u$ in at most $40/t+5$ steps with
identity temporal plaquettes in the first layer. Then reverse
the same construction from $u'$ and insert trivial slices to
fill the available time. This leaves room for the three interior
slices in (iii).

\emph{A tree gauge.}
Use coordinates $0,\ldots,L-1$ in each direction. A link in
direction $i$ based at $x$ is interior if $x_i<L-1$, and a seam
link otherwise. Choose as a spanning tree the interior links in
direction three, those in direction two with $x_3=0$, and those
in direction one with $x_2=x_3=0$. Starting at the origin with
$g(0)=1$, solve along the tree for $g$ making all its links
trivial under
\[
             u^g(x,y)=g(x)u(x,y)g(y)^{-1}.
\]
Move to $u^g$ in one step using temporal links $g(x)^{-1}$.
The temporal plaquettes are the identity by this formula, and
the spatial chords are unchanged.

In $u^g$ the interior links have chord at most $2Lt'$. Indeed,
an interior link in direction one or two changes by at most
$t'$ at each step down to $x_3=0$, by the plaquette between
two tree links in direction three. On that plane a link in
direction one can be moved to $x_2=0$ with the same cost per
step, and the terminal link in each case is trivial.
Two seam links in direction $i$ at neighbouring transverse
coordinates, with no transverse seam between them, differ by at
most $t'+4Lt'\le 5Lt'$. This follows by removing the two interior
links from the intervening plaquette and using the triangle
inequality.

Let $H_i$ denote the seam link in direction $i$ with both
transverse coordinates zero. Every seam link in that direction
is within $10L^2t'$ of $H_i$ by moving along the two coordinates.
For the plaquette at the crossing of seams $i,j$ with remaining
coordinate zero, two links are $H_i,H_j$ up to inversion. Each
of the other two is within $5L^2t'$ of its corresponding value,
as only one transverse coordinate changes. Consequently, with
$[g,h]=ghg^{-1}h^{-1}$,
\[
          \operatorname{ch}([H_i,H_j])
             \le t'+10L^2 t'\le 11L^2 t'=:\varepsilon .
\]

\emph{Reduction to three seam values.}
In one step make all interior links trivial and all seam links
in direction $i$ equal to $H_i$. Use identity temporal links
here and in the remaining steps. Temporal plaquette chords
are then the distances between corresponding spatial links,
at most $10L^2t'=t/20$ in this step. Spatial plaquettes are
trivial except at seam crossings, where their chords are those
of the indicated commutators.

\emph{Deformation of the triple.}
Write $H_i=a_i+v_i$ with $a_i\in\R$ and $v_i\in\R^3$. Quaternion
multiplication gives
\[
  \operatorname{ch}([H_i,H_j])
          =|H_iH_j-H_jH_i|=2|v_i\times v_j|.
\]
Relabel so that $|v_1|$ is maximal. If $v_1=0$, the three
elements are central and we may use any fixed unit imaginary
quaternion $\nu$ in the last step below. Otherwise let
$\nu=v_1/|v_1|$ and decompose
$v_j=\alpha_j\nu+w_j$ with $w_j\perp\nu$ for $j=2,3$.
We have $|w_j|\le\varepsilon/(2|v_1|)$.
Keep $H_1$ fixed. For each $j=2,3$ shrink $w_j$ to zero along
its ray, keeping $\alpha_j$ and the sign of $a_j$ fixed with
the real part chosen to maintain unit norm. If initially
$a_j=0$ choose the positive branch. This traces a circular arc
in the plane of the real and transverse coordinates, of radius
$\sqrt{1-\alpha_j^2}$ and angle at most $\pi/2$. A zero
transverse vector requires no motion.

During this deformation $|v_1\times v_j|\le\varepsilon/2$, and
\[
 |v_2\times v_3|
 \le |\alpha_2||w_3|+|\alpha_3||w_2|+|w_2||w_3|
 \le 3\varepsilon/2 ,
\]
because $|\alpha_j|,|w_j|\le |v_1|$ throughout. All spatial
chords are therefore at most $3\varepsilon=33L^2t'<t/4$.
Traversing the two arcs simultaneously in equal angular
increments takes at most $\lceil4\pi/t\rceil$ steps of length
at most $t/8$ for each element.

The three seam values now have the form $\exp(\nu\varphi_j)$
with $|\varphi_j|\le\pi$. Decrease all angles linearly to zero
in $\lceil8\pi/t\rceil$ steps. The values commute throughout,
and each link moves by at most $t/8$ per step. Including the
two initial steps gives the claimed length bound. All choices
are Borel by using the first index in any tie, principal angles
in $(-\pi,\pi]$, and constant paths in the degenerate cases.
The construction after reversing the second path and padding
with identities has the same measurability.
\end{proof}

\section{Returns to calm blocks and the transfer spectrum}\label{sec:renew}

We finish the proof of Theorem~\ref{coarse:gap}, retaining the notation
of Section~\ref{sec:coarse}. The expansion below cuts the time circle at
blocks where the field is calm and no selected long term intervenes.
The resulting return kernels can have either sign. We will isolate a
positive part with a uniform lower bound at return time two, estimate
the signed remainder, and identify the singularities of the return
series using the Wilson trace.

\subsection{Cutting the time circle}

Write \(T=nR\), \(n\ge 2\), and divide the circle into \(n\) consecutive
blocks of \(R\) slices. A block field contains all spatial links in the
block and all temporal links internal to it. A \emph{layer} consists
of the temporal links from one block to the next. Its plaquettes are
the temporal plaquettes crossing that cut. Write \(\mathcal{X}\) for the
space of calm block fields, \(\dd y\) for product Haar measure restricted
to \(\mathcal{X}\), and \(A_{\rm bl}(y)\) for the short action of one block.

For a long small term set \(f_a=e^{-\Phi_a}-1\), so
\(\sup|f_a|\le 2\sup|\Phi_a|\). Write \(\mathcal{L}\) for a finite set
of long terms, with small and forced parts \(\mathcal{L}_s,\mathcal{L}_f\).
Let \(F[\mathcal{L}_f]\) be the sum of products over exact covers whose
long members are precisely \(\mathcal{L}_f\). On the circle we retain
only hulls of length less than \(T\), as in \(A_{\rm per},F_{\rm per}\).
Writing \(A_{\rm circ}\) for the short action on the circle gives
\begin{equation}\label{renew:expansion}
 e^{-A_{\rm per}}F_{\rm per}
 =e^{-A_{\rm circ}}\sum_{\mathcal{L}}
    \biggl(\prod_{a\in\mathcal{L}_s} f_a\biggr)F[\mathcal{L}_f].
\end{equation}
Absolute convergence follows from Lemma~\ref{coarse:cover} and
\(\sum_a\sup|f_a|<\infty\).

A block is \emph{bad} if it meets the hull of a plaquette of chord
greater than \(t'\). Thus a plaquette in a layer can make both adjacent
blocks bad. For a field and a choice of \(\mathcal{L}\), a block is
\emph{free} if it is calm, neither adjacent layer makes it bad, and
no hull from \(\mathcal{L}\) meets it.

For \(x,y\in\mathcal{X}\) and \(j\ge 1\), take a window with left block
\(x\), interior blocks \(X_1,\ldots,X_{j-1}\), right block \(y\), and
layers \(g_1,\ldots,g_j\). Let \(J\) be the union of the interior blocks.
Use \(\dd X\,\dd g\) for integration over their fields and the \(j\)
layers, and let \(U\) denote the event that every plaquette in the
first and last layers has chord at most \(t'\). Let \(A^\circ\) collect
the short action terms in the window except those internal to \(x\)
or \(y\). Define
\begin{equation}\label{renew:window}
\begin{aligned}
 G_j(x,y)
 &= e^{-A_{\rm bl}(y)}
    \int \1_U e^{-A^\circ}
    \sum_{\mathcal{L}}\1_{\{\text{no interior block is free}\}}\\
 &\hspace{23mm}{}\cdot
   \biggl(\prod_{a\in\mathcal{L}_s}f_a\biggr)F[\mathcal{L}_f]\,
   \dd X\,\dd g .
\end{aligned}
\end{equation}
Every long term selected here has hull in \(J\). We use covers of the
flags in the window, testing plaquettes contained in the window and
requiring all cover members to have hull in the window. On \(U\) every
flag is in \(J\). Terms are taken from the common infinite-time datum,
so this definition is independent of the eventual period.

We use kernels on bounded measurable functions, with
\(G_j(x,\dd y)=G_j(x,y)\dd y\) and norm given by the supremum of the
total variations of the rows. For specified kernel functions put
\[
 \operatorname{tr}_{\rm cyc}(K_1,\ldots,K_k)
 =\int_{\mathcal{X}^k}\prod_{i=1}^k K_i(x_i,x_{i+1})
       \prod_{i=1}^k\dd x_i,\qquad x_{k+1}=x_1 .
\]
For \(k=1\) this uses the actual diagonal \(K_1(x,x)\).

\begin{proposition}\label{renew:cyclic}
Let \(Z_n^\circ\) be the integral of the terms of
\eqref{renew:expansion} with no free block. For \(n\ge 2\),
\begin{equation}\label{renew:cycles}
\begin{aligned}
 I_n&:=\int e^{-A_{\rm per}}F_{\rm per}\,\dd V\\
 &= Z_n^\circ+\sum_{k=1}^n\frac{n}{k}
     \sum_{\substack{j_1+\cdots+j_k=n\\j_i\ge 1}}
     \operatorname{tr}_{\rm cyc}(G_{j_1},\ldots,G_{j_k}).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Fix a nonempty set of free blocks and require it to be the full set.
No site of a free block is flagged, by (F5). Each contributing member
of a cover contains a flagged site by (F4). If the member enters a
free block it is short and penetrates less than \(R/2\) slices. Hence
its flags are in a single gap between free blocks. The supports entering
a free block from opposite sides are disjoint. The cover in each gap
can therefore be chosen independently once the free block fields are
given. This remains true for one free block, which occurs at both ends
of the same window.

Each selected long term lies in a single gap. A short action term is
internal to a free block or occurs in \(A^\circ\) for exactly one gap,
since its hull cannot span a free block. All tests, including masks
and flag tests of the terms, use only the links in their hulls. The
layer conditions at the two ends enforce the remaining plaquette
tests of the free blocks. Thus the integral for this free set is the
cyclic integral of \eqref{renew:window}, with each free block action
included at the right end of exactly one window.

Distinguish a first free block. It has \(n\) possible positions and the
successive distances form an ordered composition of \(n\). Translation
invariance removes the dependence on the initial position. Each set
of \(k\) free blocks has been counted \(k\) times, including when the
sequence of distances is periodic.
\end{proof}

\subsection{Blocks met by long terms}

Write \(F^{\rm abs}[\mathcal{L}_f]\) for the cover sum with absolute
values on the individual factors. We estimate the cost of excluding
a return at blocks that would be free in the absence of long terms.

\begin{lemma}\label{renew:long}
Let \(W\) consist of \(k\) consecutive blocks on an interval, or be
the whole circle of \(k=n\) blocks. Restrict the long terms to have
hull in \(W\). Let \(\vartheta\ge 1\) satisfy
\begin{equation}\label{renew:smallness}
 \widehat\kappa:=4R\vartheta^3 e^{-c_0 R/(2B)}\le\tfrac12,
 \qquad \vartheta^{1/2}e^{-c_0 R/(2B)}\le\tfrac12.
\end{equation}
For a nonempty set \(Q\) of blocks in \(W\), sum over \(\mathcal{L}\)
such that every block in \(Q\) meets some hull in \(\mathcal{L}\).
For every field,
\[
 \sum_{\mathcal{L}}
  \biggl(\prod_{a\in\mathcal{L}_s}|f_a|\biggr)
         F^{\rm abs}[\mathcal{L}_f]
 \le 2e^{k/100}\widehat\kappa\,\vartheta^{-|Q|}.
\]
The unrestricted sum is at most \(e^{k/100}\).
\end{lemma}

\begin{proof}
The unrestricted cover sum is at most one by
Lemma~\ref{coarse:cover}. The remaining product of \(1+|f_a|\)
is at most \(\exp(2kRk_0)\le e^{k/100}\).
Write \(s(a)=\sup|f_a|\) or \(\sup|K_a|\) according to the type of
term. A hull of length \(d(a)\) meets at most \(d(a)/R+2\) blocks.
Call the actual number \(n(a)\). For a given block \(q\), sum over
its \(R\) slices, grouping lengths into intervals
\([(i+1)R/2,(i+2)R/2)\). Equations~\eqref{coarse:small}
and~\eqref{coarse:forcedtail} give, since \(1+2e_1\le 2\),
\[
 \sum_{\substack{a\text{ long}\\a\text{ meets }q}}
       s(a)\vartheta^{n(a)}
 \le 2R\sum_{i\ge0}e^{-c_0(i+1)R/(2B)}
                        \vartheta^{3+i/2}
 \le\widehat\kappa.
\]

Order the blocks and the labels once and for all. For each allowed
\(\mathcal{L}\), select the first term meeting the first block of \(Q\),
then the first term meeting the first block of \(Q\) still missed,
until all of \(Q\) is met. A given resulting sequence
\(a_1,\ldots,a_p\) accounts for at most
\[
 e^{k/100}\prod_{i=1}^p s(a_i)
 \le e^{k/100}\vartheta^{-|Q|}
      \prod_{i=1}^p s(a_i)\vartheta^{n(a_i)} .
\]
Indeed, one can drop all restrictions on the remaining terms and use
Lemma~\ref{coarse:cover} with the selected forced terms prescribed.
The block to be met at each step is determined by the earlier choices.
Summing from the last choice back to the first thus costs at most
\(\widehat\kappa^p\) for the weighted product. Sum over \(p\ge1\)
and use \eqref{renew:smallness}.
\end{proof}

Henceforth set \(\vartheta=100eC_0\) and fix \(r_2\) as in
Lemma~\ref{coarse:join}. We impose \eqref{renew:smallness} and
\(R\ge 4r_2\), and specify \(R\) below.

\subsection{A positive return kernel}

Put
\begin{equation}\label{renew:measure}
 \zeta_0=\lambda_0^{-R},\qquad
 m(\dd y)=4\zeta_0 e^{-A_{\rm bl}(y)}\dd y,\qquad
 m(\mathcal{X})=4\zeta_0 z_R\le 4C_0 ,
\end{equation}
using Lemma~\ref{coarse:calm}. Bounds against \(m\) below hold for the
displayed densities at every \(x,y\in\mathcal{X}\).

Take \(P_1=G_1\). For \(j\ge2\), let \(D_J\) be the event that all
interior blocks are bad. On this event the test of no free interior
block is automatic. The long small terms in \eqref{renew:window} can
be summed back into the action, and we can sum over all the admissible
covers. Write \(A^{\rm lg}\) for the sum of long small terms with hull
in \(J\), and \(F^{\rm in}\) for the sum over covers whose long members
all have hull in \(J\). For \(s_\pm=\max(\pm s,0)\) set
\begin{equation}\label{renew:positive}
 P_j(x,y)=e^{-A_{\rm bl}(y)}
 \int \1_U\1_{D_J} e^{-A^\circ-A^{\rm lg}}
          (F^{\rm in})_+\,\dd X\,\dd g .
\end{equation}

\begin{proposition}\label{renew:bounds}
The kernels \(P_j\) are nonnegative. For some \(p_j\ge0\) with
\(\sum_{j\ge1}p_j\le1\),
\begin{equation}\label{renew:upper}
 (2\zeta_0)^j P_j(x,\dd y)\le p_j m(\dd y).
\end{equation}
In particular \(P(\zeta)=\sum_{j\ge1}\zeta^jP_j\) satisfies
\[
 P(\zeta)(x,\dd y)\le m(\dd y)
 \quad(0\le\zeta\le 2\zeta_0),\qquad
 \sum_{j\ge1}(2\zeta_0)^j\|P_j\|\le m(\mathcal{X}).
\]
There is a constant \(C_5\) independent of \(R\) such that
\begin{equation}\label{renew:lower}
 \zeta_0^2P_2(x,\dd y)\ge \Gamma_1^{-1}m(\dd y),
 \qquad \Gamma_1=\exp(C_5L^3 M\sqrt b).
\end{equation}
\end{proposition}

\begin{proof}
For \(j=1\), on \(U\) there are no flags, the cover sum is one,
and the action across the cut is at least \(-e_1\). This gives
\(P_1\ge0\) and allows \(p_1=e^{e_1}/2\). For \(j\ge2\), the two cuts
in \eqref{coarse:cut} give \(A^\circ\ge A_J-2e_1\), and
\eqref{coarse:long} gives \(A^{\rm lg}\ge -(j-1)/100\).
By Lemma~\ref{coarse:cover}, \((F^{\rm in})_+\le1\).
On \(U\), every bad interior block contains a bad slab as tested in
\(J\) alone. Lemma~\ref{coarse:bad} with \(Q=\varnothing\) now gives
\begin{equation}\label{renew:allbad}
 P_j(x,y)\le e^{2e_1+(j-1)/100}
       (\eta\lambda_0^R)^{j-1}e^{-A_{\rm bl}(y)} .
\end{equation}
The same estimate holds with the cover factor replaced by one. Take
\(p_j=(1.01/4)2^j(1.03\eta)^{j-1}\) for \(j\ge2\). Since
\(\eta\le1/100\), their sum over \(j\ge2\) is at most \(1/50\),
as required for large \(b\).

For the lower bound at \(j=2\), place a calm field \(Y\) on the
central \(s=R-2r_2\) slices of the interior block. Fix \(Y\) while
integrating over the two remaining pieces and all intervening layers.
Use Lemma~\ref{coarse:join} from the last slice of \(x\) to the first
of \(Y\), and from the last of \(Y\) to the first of \(y\). Each joining
field has \(r_2\) interior slices. In the first joining field, at the
middle of three consecutive trivial slices, change a single spatial
link to a fixed element of chord \(4t'\). The plaquettes containing it
now have chord \(4t'\). This change forces the interior block to be bad
without producing a flag.

Allow each link of the two joining fields, including the layers but
excluding the prescribed endpoint slices, to vary within chord
distance \(b^{-2}\) of the selected value. These restrictions are
measurable by the choice in Lemma~\ref{coarse:join}. Each plaquette
chord changes by at most \(4b^{-2}\). The plaquettes meeting the
joining fields have chord at most \(t/4+4b^{-2}\le t/2\), those in
the two outer layers at most \(4b^{-2}\le t'\), and those at the
modified link at least \(4t'-4b^{-2}>t'\). Thus \(U\) and \(D_J\)
both hold and \(F^{\rm in}=1\).

Except for terms internal to \(Y\), every term in
\(A^\circ+A^{\rm lg}\) meets one of the joining pieces. By (F1),
(F2) and the range of the rows, the direct terms and rows among
these cost at most \(CL^3(r_2+r_0)M^2\). The small terms meeting
the pieces cost at most \(2r_2e_1\), and long small terms inside
\(Y\) cost at most \(Rk_0\). Since \(r_0\le r_2\le 200\sqrt b/M\),
\[
 A^\circ+A^{\rm lg}\le A_Y+CL^3 M\sqrt b .
\]
Here \(A_Y\) is the short action on the central interval. The product
measure allowed for the joining links is at least
\((cb^{-6})^{CL^3r_2}\ge\exp(-CL^3M\sqrt b)\), since \(\ell\le M^2\).
Integrating \(Y\) last yields
\[
 P_2(x,y)\ge e^{-CL^3 M\sqrt b}\,z_s e^{-A_{\rm bl}(y)} .
\]
We have \(s\in r_0\N\) and \(R/2\le s\le R\). Thus
Lemma~\ref{coarse:lower} gives \(z_s\ge\lambda_0^{R-2r_2}/4\).
After multiplication by \(\zeta_0^2\), the ratio to the density of
\(m\) is at least \(e^{-CL^3 M\sqrt b}\lambda_0^{-2r_2}/16\).
Lemma~\ref{coarse:lambda} gives \(\lambda_0\le2\), which proves
\eqref{renew:lower} by increasing \(C_5\).
\end{proof}

\subsection{The signed remainder}

\begin{proposition}\label{renew:error}
Let \(\mathcal{E}_j=G_j-P_j\). Then \(\mathcal{E}_1=0\) and there
are \(q_j\ge0\) with \(\sum_j q_j\le\widehat\kappa\) such that
\begin{equation}\label{renew:error-rows}
 (2\zeta_0)^j |\mathcal{E}_j|(x,\dd y)\le q_jm(\dd y).
\end{equation}
Consequently
\begin{equation}\label{renew:moment}
 \sum_{j\ge1}(2\zeta_0)^j\|\mathcal{E}_j\|
 \le\kappa:=4C_0\widehat\kappa
 =16(100e)^3 C_0^4R e^{-c_0 R/(2B)} .
\end{equation}
\end{proposition}

\begin{proof}
For \(j\ge2\) split the integral according to the set \(Q\) of
interior blocks that are not bad. When \(Q=\varnothing\) the
contribution to \(\mathcal{E}_j(x,y)\) is
\[
 - e^{-A_{\rm bl}(y)}
 \int\1_U\1_{D_J} e^{-A^\circ-A^{\rm lg}}
              (F^{\rm in})_-\,\dd X\,\dd g .
\]
We claim that on \(U\),
\begin{equation}\label{renew:sign}
 F^{\rm in}\ge -2R e^{-c_0R/(2B)} .
\end{equation}
Indeed, close the window from the last slice of \(y\) to the first
of \(x\) by Lemma~\ref{coarse:join}. Insert trivial slices between
trivial slices so the resulting period \(T\in4\N\) can grow without
bound. All flags are in \(J\). The covers in \(F_{\rm per}\) whose
long members have hull in \(J\) contribute exactly \(F^{\rm in}\).
Every short member contains a flag and hence stays inside the
window, and the prescribed data there are unchanged. Every other
cover has a long member containing a flag in \(J\) whose hull
leaves \(J\). It meets \(x\) or \(y\). Summing over their \(2R\)
slices and using Lemma~\ref{coarse:cover} and
\eqref{coarse:forcedtail} bounds the absolute contribution of
these covers by \(2R e^{-c_0 R/(2B)}\). Now apply
\eqref{coarse:sign} and let \(T\to\infty\) at fixed \(N\).
This proves \eqref{renew:sign}. It uses the pointwise comparison
\eqref{coarse:pointwise} along the entire family of closures.

Since \(2R e^{-c_0R/(2B)}\le\widehat\kappa\), the estimate
\eqref{renew:allbad} with cover factor one gives a contribution
at most \(\widehat\kappa p_j\) to \(q_j\).

When \(Q\ne\varnothing\), the no-return condition requires a selected
long term to meet each block of \(Q\). On \(U\) the set \(Q\) is
determined by the field in \(J\) alone. Put \(k=j-1\).
Use Lemma~\ref{renew:long}, the cut bound
\(A^\circ\ge A_J-2e_1\), then Lemmas~\ref{coarse:bad}
and~\ref{coarse:calm}. After removing the common factor
\(e^{-A_{\rm bl}(y)}\), the absolute contribution is bounded by
\begin{align*}
 &3\widehat\kappa e^{k/100}\lambda_0^{kR}
        \sum_{Q\ne\varnothing}
           (eC_0/\vartheta)^{|Q|}\eta^{k-|Q|}\\
 &\qquad\le 3\widehat\kappa\lambda_0^{kR}
        \bigl[e^{1/100}(eC_0/\vartheta+\eta)\bigr]^k
 \le 3\widehat\kappa\lambda_0^{kR}40^{-k}.
\end{align*}
Here \(2e^{2e_1}\le3\) and \(eC_0/\vartheta+\eta\le1/50\).
Thus we can take \(q_1=0\) and, for \(j\ge2\),
\[
 q_j=\widehat\kappa\bigl(p_j+\tfrac32\,20^{-(j-1)}\bigr).
\]
These sum to at most \(\widehat\kappa\) since
\(\sum_{j\ge2}p_j\le1/50\). Integrating \eqref{renew:error-rows}
gives \eqref{renew:moment}.
\end{proof}

\subsection{Choice of block length}

Take \(R\) to be the least multiple of \(4r_0\) at least
\[
 C_6\bigl(B\log\Gamma_1+a_*^{-1}\log(16C_0)\bigr).
\]
The constants defining \(C_0\) and \(\Gamma_1\) are independent of
\(R\). As \(a\ge b^{-1}\), we have \(a_*^{-1}\le 2b\) for large
\(b\). Both \(L\) and \(M\) are \(b^{o(1)}\) by
\eqref{coarse:window}. Thus \(R\le b^3\) for each fixed \(C_6\)
and sufficiently large \(b\). The first summand ensures
\(R\ge\max(8r_0,4r_2)\). Since \(C_0\le\Gamma_1\) and
\(\log R=O(\ell)=o(\log\Gamma_1)\), a sufficiently large fixed
\(C_6\) gives \eqref{renew:smallness} and
\begin{equation}\label{renew:R}
 e^{a_*R}\ge16C_0,\qquad
 \kappa\le10^{-12} C_0^{-20}\Gamma_1^{-10}.
\end{equation}
Indeed \(e^{-c_0R/(2B)}\le\Gamma_1^{-c_0 C_6/2}\), which absorbs
all the displayed powers and the factor \(R\) in \eqref{renew:moment}.

\subsection{The determinant and the Wilson trace}

\begin{proposition}\label{renew:det}
Let \(G(\zeta)=\sum_{j\ge1}\zeta^jG_j\) and let \(D(\zeta)\)
be the Fredholm determinant of \(I-G(\zeta)\) on
\((\mathcal{X},\dd y)\), in the sense of Lemma~\ref{pole:det}.
It is analytic for \(|\zeta|<2\zeta_0\). In that disc its zeros
are precisely the points where \(I-G(\zeta)\) fails to be invertible
on bounded measurable functions. They are exactly the points
\(\lambda_i^{-R}\) in the disc, with \(\lambda_i=e^{-E_i-vL^3}\)
for the nonzero transfer eigenvalues \(e^{-E_i}\). The order of a
zero is the multiplicity of the corresponding eigenvalue.
\end{proposition}

\begin{proof}
By \eqref{renew:upper} and \eqref{renew:error-rows},
\[
 (2\zeta_0)^j |G_j(x,y)|
 \le 4\zeta_0(p_j+q_j)e^{-A_{\rm bl}(y)}
 \le 4\zeta_0(p_j+q_j)e^{Re_1}.
\]
Thus the specified measurable kernels give an analytic function
of \(\zeta\) in the pointwise supremum norm on \(\mathcal{X}^2\)
throughout the disc, vanishing at zero. This verifies the hypotheses
of Lemma~\ref{pole:det} on the finite measure space in question.
It gives analyticity of \(D\), the invertibility criterion, and the
cyclic identity \eqref{pole:cycles}. In particular the diagonal in
its first term is exactly \(\sum_j\zeta^jG_j(x,x)\), including the
windows whose ends represent the same block.

Near zero expand each cycle in powers of \(\zeta\). For a cycle of
length \(k\) the operator \((\zeta/k)\,\dd/\dd\zeta\) weights the
coefficient of total degree \(n\) by \(n/k\). These expansions are
absolutely convergent near zero by the preceding bound, and
Proposition~\ref{renew:cyclic} gives
\begin{equation}\label{renew:log}
 -\zeta\frac{D'(\zeta)}{D(\zeta)}
 =\zeta\int_{\mathcal{X}}G_1(x,x)\dd x
   +\sum_{n\ge2}\zeta^n(I_n-Z_n^\circ).
\end{equation}
We next show that replacing \(I_n-Z_n^\circ\) by
\(\widetilde Z(nR)\) for all large \(n\) changes this expression by
a function analytic throughout \(|\zeta|<2\zeta_0\).

First, when there is no free block, every block in the set \(Q\)
of blocks that are not bad meets a selected long term. Apply
Lemma~\ref{renew:long} on the circle, using its unrestricted bound
for \(Q=\varnothing\) and \(2\widehat\kappa\le1\) otherwise.
By Lemmas~\ref{coarse:bad} and~\ref{coarse:calm},
\begin{align*}
 |Z_n^\circ|
 &\le e^{n/100}\lambda_0^{nR}\sum_Q
                (eC_0/\vartheta)^{|Q|}\eta^{n-|Q|}\\
 &\le \lambda_0^{nR}40^{-n}.
\end{align*}
The corresponding series is analytic for \(|\zeta|<40\zeta_0\).

Next, the long action has absolute value at most \(nR k_0\).
Using Lemma~\ref{coarse:bad} once more gives
\[
 \int e^{-A_{\rm per}}\dd V
 \le e^{n/100}(eC_0+\eta)^n\lambda_0^{nR}
 \le (4C_0\lambda_0^R)^n .
\]
The integrated comparison \eqref{coarse:integrated} and
\eqref{renew:R} therefore imply, for \(nR\ge T_0(N)\) and
\(|\zeta|\le 2\zeta_0\),
\[
 |\zeta|^n\bigl|\widetilde Z(nR)-I_n\bigr|
 \le C_N(8C_0 e^{-a_*R})^n\le C_N2^{-n}.
\]
With \(n_0=2+\lceil T_0(N)/R\rceil\), it follows from
\eqref{renew:log} that
\begin{equation}\label{renew:continuation}
 \sum_{n\ge n_0}\zeta^n\widetilde Z(nR)
       +\zeta\frac{D'(\zeta)}{D(\zeta)}
\end{equation}
extends analytically to the full disc. The omitted initial terms
contribute only a polynomial.

Finally the first term of \eqref{renew:continuation} has the
meromorphic continuation
\[
 \sum_i\frac{(\zeta\lambda_i^R)^{n_0}}{1-\zeta\lambda_i^R}.
\]
Indeed the nonzero eigenvalues are summable at fixed \(N\), so the
series converges normally on compact sets away from its poles and
agrees with the trace series for \(|\zeta|<\zeta_0\). At
\(\xi=\lambda_i^{-R}\) its residue is \(-\xi\) times the multiplicity.
Every such \(\xi\) is positive and all terms with that pole have
the same residue. At a zero \(\xi\) of \(D\) of order \(p\), the
second term of \eqref{renew:continuation} has residue \(p\xi\),
with \(\xi\ne0\) since \(D(0)=1\). Analyticity of their sum now
identifies the two sets and their multiplicities.
\end{proof}

\subsection{Locating the first pole}

\begin{proof}[Completion of the proof of Theorem~\ref{coarse:gap}]
We first find a scale \(\rho\) for which \(P(\rho)\) has a positive
eigenfunction with eigenvalue one. For \(0<\zeta\le2\zeta_0\),
Proposition~\ref{renew:bounds} gives
\begin{equation}\label{renew:sandwich}
 \frac{(\zeta/\zeta_0)^2}{\Gamma_1} m(\dd y)
 \le P(\zeta)(x,\dd y)\le m(\dd y).
\end{equation}
Let \(r(\zeta)\) denote the spectral radius on bounded measurable
functions with their supremum norm. The lower bound applied repeatedly
to the constant one gives \(r(\zeta)>0\), as
\(m(\mathcal{X})>0\) by Lemma~\ref{coarse:lower}.

The operator \(P(\zeta)^2\) is compact on this space. Indeed \(P(\zeta)\)
has a bounded density with respect to \(m\). Its square factors through
the bounded inclusion into \(L^2(m)\), the Hilbert--Schmidt operator
\(P(\zeta)\) there, and the bounded map \(P(\zeta)\) from \(L^2(m)\)
to bounded measurable functions. By the Krein--Rutman theorem,
\(P(\zeta)^2\) has a nonzero nonnegative eigenfunction \(g\) for
\(r(\zeta)^2\). Normalize \(r(\zeta)g+P(\zeta)g\) to obtain
\(h_\zeta\ge0\) with \(\sup h_\zeta=1\) and
\(P(\zeta)h_\zeta=r(\zeta)h_\zeta\). Equation~\eqref{renew:sandwich}
implies
\[
 r(\zeta)\le m(h_\zeta),\qquad
 \inf h_\zeta\ge (\zeta/\zeta_0)^2/\Gamma_1 .
\]
The spectral radius varies continuously for \(\zeta>0\) in the given
interval. In fact, putting
\(u=\|P(\zeta')-P(\zeta)\|/\inf h_\zeta\), we have
\[
 (r(\zeta)-u)h_\zeta
 \le P(\zeta')h_\zeta
 \le (r(\zeta)+u)h_\zeta .
\]
Iteration bounds \(r(\zeta')\) between the two scalar factors,
since \(h_\zeta\) is bounded above and below by positive constants.
Here \(u\to0\) as \(\zeta'\to\zeta\) by \eqref{renew:upper}.
At zero \(r(\zeta)\to0\) by norm convergence.

We claim \(r(\zeta_1)\ge1\) for \(\zeta_1=3\zeta_0/2\). Otherwise,
using \(\1\le (4\Gamma_1/9)h_{\zeta_1}\), positivity gives
\(\|P(\zeta_1)^k\|\le \Gamma_1/2\) for all \(k\ge0\), with
\(\Gamma_1\ge 3\) for large \(b\). Each return has length at least
one, so \(P(\zeta_0)^k\le(2/3)^kP(\zeta_1)^k\). The Neumann series
then gives
\[
 \|(I-P(\zeta_0))^{-1}\|\le 3\Gamma_1/2 .
\]
By \eqref{renew:moment} and \eqref{renew:R},
\(\|G(\zeta_0)-P(\zeta_0)\|\le\kappa<1/(2\Gamma_1)\). Hence
\(I-G(\zeta_0)\) is invertible, contradicting
Proposition~\ref{renew:det} at the top eigenvalue.
This proves the claim and supplies \(\rho\in(0,3\zeta_0/2]\) with
\(r(\rho)=1\).

We now apply Theorem~\ref{pole:theorem} to the coefficients
\(\rho^jP_j\) and \(\rho^j\mathcal{E}_j\). Its operator \(H=P(\rho)\)
fixes \(h=h_\rho\). Put \(C=m(\mathcal{X})\) and \(\nu=m/C\), so
\(1\le m(h)\le C\le4C_0\). We have \(H(x,\dd y)\le C\nu(\dd y)\).
Since \(P(\rho)\le(\rho/(2\zeta_0))P(2\zeta_0)\), the equality
\(Hh=h\) implies \(1\le \rho C/(2\zeta_0)\). Applying
\eqref{renew:sandwich} twice gives
\begin{align*}
 H^2(x,\dd y)
 &\ge(\rho/\zeta_0)^4 C^2\Gamma_1^{-2}\nu(\dd y)\\
 &\ge16 C^{-2}\Gamma_1^{-2}\nu(\dd y)
 \ge \Gamma^{-1}\nu(\dd y),\qquad \Gamma=C_0^2\Gamma_1^2.
\end{align*}
Both estimates thus use the same probability measure.

Take \(\alpha=\log(4/3)\), \(L_R=4C_0\) and
\(\varepsilon=\kappa\). Since \(\rho e^\alpha\le2\zeta_0\),
the two moment bounds follow from Propositions~\ref{renew:bounds}
and~\ref{renew:error}. With the constants in
Theorem~\ref{pole:theorem} we have
\begin{align*}
 M_R&=1+(1+\Gamma^{-1})C\Gamma
       \le9 C_0^3\Gamma_1^2,\\
 d_0&=\frac{\alpha^2}{6M_R^3L_R^4}
       \ge 10^{-8} C_0^{-13}\Gamma_1^{-6},\\
 \frac{d_0}{8M_R^2}
 &\ge 10^{-11} C_0^{-19}\Gamma_1^{-10}.
\end{align*}
The formula for \(d_0\) uses \(M_R,L_R\ge1\) and \(0<\alpha<1\).
By \eqref{renew:R},
\[
 (2L_R+\varepsilon)\varepsilon\le9 C_0\kappa
 \le\frac{d_0}{8M_R^2}\le\frac{1}{4M_R},
\]
verifying \eqref{pole:small}.

Consequently \(I-G(\rho z)\) is invertible for
\(0\le z\le e^{d_0}\) except at one point \(z_*\), where
\(|\log z_*|\le d_0/3\). Since \(d_0<\alpha\),
\(\rho e^{d_0}<2\zeta_0\). Proposition~\ref{renew:det} applies on
this entire interval in the variable \(\rho z\). In particular
\(\rho z_*=\lambda_i^{-R}\) for some \(i\), so
\(\zeta_0\le\rho z_*<\rho e^{d_0}\). As \(\zeta_0\) itself is a zero
of \(D\), uniqueness implies \(\rho z_*=\zeta_0\).

The top transfer eigenvalue is simple, so \(\lambda_1<\lambda_0\).
Thus \(\lambda_1^{-R}>\rho e^{d_0}\), since otherwise a second
zero would lie in the same interval. The common scalar shift cancels,
giving
\[
 R(E_1-E_0)=\log(\lambda_1^{-R}/\zeta_0)
       >d_0-\log z_*\ge 2d_0/3 .
\]
Using \(R\le b^3\) and the definitions of \(C_0,\Gamma_1\), we obtain
\[
 E_1-E_0\ge 10^{-9} b^{-3}C_0^{-13}\Gamma_1^{-6}
          \ge \exp(-C' L^3 M\sqrt b)
\]
for a fixed \(C'\) independent of the cutoff. We took all limits in
the period at fixed \(N\). Neither the size of the analytic remainder
nor the number of omitted initial coefficients enters the gap bound.
\end{proof}

\section{The joint limit of the blocked fields}\label{sec:limit}

We keep the spatial box fixed and take time to run on the whole line.
There are two issues in passing to a limit. A blocked link can use input
from both sides of a time slice, even when the link itself lies on just
one side. We first bound the total time interval needed to construct it,
uniformly in the cutoff. The second issue is how to translate a field
through a fraction of its lattice spacing. We will show that, in the
Hilbert space defined by reflection, each class of cylinder functions
has representatives on arbitrarily fine lattices. These representatives
let us construct the full semigroup from lattice translations.

Throughout this section we assume Hypothesis~\ref{hyp:input} and the
window of Theorem~\ref{thm:gap}. We use only the lower bound in that
theorem. Write $\mathcal{L}_m$ for the positive links on
$(\Z/(nD_m)\Z)^3\times\Z$, and $\mathcal{L}_m(T)$ for those on the
corresponding torus with $TD_m$ time slices. A site $x$ has physical
position $x/D_m$, so that $L_m y$ on level $m$ coincides with $y$ on
level $m-1$. The two times of a link are the times of its endpoints.
For each $N$, write $\beta_m^N$ for the level-$m$ coupling in
Theorem~\ref{flow:density}, so that $\beta_N^N=\beta_N$ and
\[
  \beta_0^N=b,\qquad
  \tfrac12\widehat\beta_m\le \beta_m^N\le 2\widehat\beta_m,\qquad
  \widehat\beta_m=b+b_0\log D_m.
\]
The same list works on every circle of length $T\in4\N$, $T\ge n$.
We use that list also on the line. In this section $t$ denotes a time.

\subsection{The infinite-time law at a fixed cutoff}

For brevity put $\lambda=\lambda_N$, $\Omega=\Omega_N$ and use the
one-slice kernel $K$ of Section~\ref{sec:model} on the full slice space.
In particular, with $\Omega$ a unit vector,
\begin{equation}\label{limit:finitegap}
  0\le \mathbb{T}_N=(K/\lambda)^{D_N}\le 1,\qquad
  \mathbb{T}_N\Omega=\Omega,\qquad
  \mathbb{T}_N\big|_{\Omega^\perp}\le e^{-\Delta}.
\end{equation}
The estimate extends to the full space since $K$ vanishes on the
orthogonal complement of the gauge-invariant functions.

Given integers $p<p'$ and a bounded Borel function $f$ of level-$N$
links with both times in $[p/D_N,p'/D_N]$, define $K_f(u,u')$ by fixing
the two end slices to $u,u'$ and integrating $f$ against the Wilson
weight over all remaining links of the slab. Count spatial plaquettes
on the end slices with weight $1/2$. Thus $K_1=K^{p'-p}$ and
\[
   |K_f(u,u')|\le \norm{f}_\infty K^{p'-p}(u,u').
\]
The measure $\mu_N$ on $G^{\mathcal{L}_N}$ is specified by
\begin{equation}\label{limit:mu}
   \int f\,\dd\mu_N
     =\lambda^{-(p'-p)}\langle\Omega,K_f\Omega\rangle .
\end{equation}
The half weights add to a full weight when we join slabs. Extending a
slab on either end therefore leaves the right hand side unchanged by
$K\Omega=\lambda\Omega$. These consistent probability laws define
$\mu_N$. They are invariant under lattice translations, time reflection,
signed permutations of the spatial axes and gauge transformations.
Indeed, the spatial symmetries and slice gauge transformations preserve
the positive unit eigenfunction, and time reversal interchanges the two
identical boundary factors. On a circle we write $\mu_{N,T}$ for the
Wilson probability measure, with normalizing integral
$Z_N(T)=\Tr K^{TD_N}$.

\subsection{Random choices in one blocking step}

Put
\[
  Z(x)=\int_G e^{-x s(g)}\,\dd\mu_G(g),\qquad
  \rho_\beta(g)=Z(\kappa\beta)^{-1}e^{-\kappa\beta s(g)},
\]
where $\mu_G$ is probability Haar measure and $\kappa>0$ is the noise
constant of the block kernel. We spell out the random choices since
independence across a cut will depend on which choices are shared.

\begin{lemma}[One step]\label{limit:step}
In the step from $m$ to $m-1$ use independent uniform variables
$\omega_y$ at output sites and $\omega_e$ at positive output links,
all on $[0,1]$. At each such link take also an independent $\xi_e$ of
density $\rho_{\beta_m^N}$. All these variables are independent of the
input. For $e=(y,y')$ the output can be realized as
\begin{equation}\label{limit:predictor}
  V_{m-1}(e)=\xi_e Q_e,\qquad
  Q_e=Q\big(V_m|_{\mathcal{P}(e)},\omega_y,\omega_{y'},\omega_e\big).
\end{equation}
Here $D_y^{\mathrm{patch}}$ is the box of radius $(J_m+3)L_m$ about
$L_my$ in fine sites, and $\mathcal{P}(e)$ consists of fine links with
both ends in $D_y^{\mathrm{patch}}\cup D_{y'}^{\mathrm{patch}}$. Apart from its
direction and translation, the Borel rule $Q$ depends only on the step,
independently of $N,T$ and the coupling. Each input endpoint time is
within $(J_m+3)/D_{m-1}$ of an endpoint time of $e$.
\end{lemma}

\begin{proof}
Use the patch and the lifted coordinate paths of
\cite[pp.~36--38]{I}, evaluating the paths periodically in each compact
direction. Write $L=L_m$, $J=J_m$. The frame functional at $y$, the
tests for its minimizing branch and the eligibility tests for the
axial frames use paths within $D_y^{\mathrm{patch}}$. Coordinate paths
between two points of this box stay inside it. We use the uniqueness of
the rooted minimizer on its branch and existence of an eligible frame
on the other branch as in \cite[\S8.7.2 and (10.1)]{I}. The former rule
is Borel by uniqueness and continuity of the functional on a compact
frame space. The latter chooses uniformly from a finite list of eligible
labels in a fixed order using $\omega_y$. This gives the frame
$h_{y,x}$ at all $x$ in the patch.

For $y'=y+e_i$ the samples are
\[
   X_x=h_{y,x}\,V_m(x\longrightarrow x+Le_i)\,
                   h_{y',x+Le_i}^{-1}.
\]
The smoothing weights $w(x-Ly)$ vanish outside radius $J(L-1)/2$.
The straight segment stays within $J(L-1)/2+L$ of $Ly$. Thus both
frames and the entire transport use only the specified input.
The predictor is the unique minimizer of
$\sum_x w(x-Ly)s(X_x Q^{-1})$ on the minimizing branch, and elsewhere
is sampled from the $X_x$ with weights $w(x-Ly)$ using $\omega_e$.
Again this is a Borel choice. The final conditional density is the
product over $e$ of $\rho_{\beta_m^N}(V_{m-1}(e)Q_e^{-1})$, which
gives \eqref{limit:predictor} by Haar invariance.

The product of normalized conditional selection probabilities in
\cite[p.~134]{I} draws the frames independently given the input, then
the link choices independently given the input and frames. A site
choice is shared by all incident links, and all lifted copies use the
same choice at a physical site or link. Input patches can overlap. The
tree choices used to integrate over a gauge slice play no role in this
conditional law. Finally, $(J+3)L$ fine sites have physical length
$(J+3)/D_{m-1}$.
\end{proof}

The resulting kernel is covariant under coarse translations, signed
coordinate permutations preserving the geometry, and input gauge
transformations acting on the output by restriction to the coarse
sites. The frame tests, the lists of alternatives and their weights
transform together, with the complete predictor inverted on a reversed
link \cite[pp.~37--38]{I}. We use covariance of the law, which allows
the labels of alternatives to be permuted.

\subsection{A uniform time collar}

For $j\le m$ define the collar widths
\[
  c_{j,m}=\sum_{i=j+1}^{m}\frac{J_i+3}{D_{i-1}},
  \qquad c_j=c_{j,\infty}=c_{j,m}+c_m .
\]
The schedule has $J_1=J_0\ge4$, $0\le J_{i+1}-J_i\le1$ and
$L_i\ge3$ as in \cite[Definition~3.1 and \S16]{I}. Consequently
\begin{equation}\label{limit:width}
  c_j\le \frac{1}{D_j}\sum_{k\ge0}(J_{j+1}+3+k)3^{-k}
      =\frac{\tfrac32 J_{j+1}+\tfrac{21}{4}}{D_j}.
\end{equation}
In particular $c_j\to0$ and $c_0<q:=2J_0+5$. We call a bounded
complex Borel cylinder function $F$ \emph{based in} $A=[s,s']$ if it
uses finitely many links in total and both times of each level-$j$
link it uses lie in $[s+c_j,s'-c_j]$. We allow infinite endpoints,
and use a lift of the arc for this definition on a circle.

\begin{lemma}[Separation by the collar]\label{limit:collar}
Start at $V_N=U$ and draw all lower levels by
Lemma~\ref{limit:step}, with fresh variables at each step. Suppose $F$
is based in $A$ and uses only levels through $N$. On the line or on a
circle of length at least $|A|$, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F$ uses only links of $U$ with both times in
$[s+c_N,s'-c_N]$ and auxiliary variables at sites or links strictly
inside $A$. Its rule is the same on the line and the circle.
\item $\widetilde F(U)=\E[F\mid V_N=U]$ is a Borel function of
the indicated links, also given by the same rule. This operation
preserves positivity and contracts the supremum norm.
\item For functions $F_i$ based in intervals with disjoint interiors,
$\E[\prod_i F_i\mid V_N]=\prod_i\widetilde F_i(V_N)$.
\item For a reflection $\phi$ in time of the form $t\mapsto a-t$,
$a\in\Z$, the function $\phi F=F\circ\phi^{-1}$ is based in $\phi A$
and $\widetilde{\phi F}=\widetilde F\circ\phi^{-1}$. The same holds
for a time translation by a multiple of $1/D_j$ when $F$ uses only
levels $m\ge j$.
\end{enumerate}
\end{lemma}

\begin{proof}
On replacing a level-$i$ link by its inputs, the margin $c_i$ at
each end decreases by at most $(J_{i+1}+3)/D_i$, leaving $c_{i+1}$.
Iteration proves the support assertion. Every remaining margin is
positive. The interior embeds even when the arc has the length of
the whole circle, and the step rules and couplings are common to both
geometries. Integration of the auxiliary variables gives (b). Given
$U$, the groups of variables in disjoint interiors are independent,
proving (c). For (d), compose the covariance of the individual steps,
stopping at level $j$ for the finer translations. The divisibility
$D_j\mid D_m$ puts these translations on every mesh used.
\end{proof}

Let $\Xi=\prod_{m\ge0}G^{\mathcal{L}_m}$. Write $\Pp_N$ for the law
on $\Xi$ of $(V_0,\ldots,V_N,1,1,\ldots)$ obtained from
$V_N\sim\mu_N$, with identity links at levels above $N$.
Write $\Pp_{N,T}$ for the corresponding law on the circle starting
from $\mu_{N,T}$, and $\E_N,\E_{N,T}$ for their expectations. We
write $\theta$ for time reflection about zero and $\tau_t$ for forward
translation of an observable by $t$, with the action of
Lemma~\ref{limit:collar}(d). On levels $m\ge j$ the laws are invariant
under translations by $1/D_j$ in each coordinate. They are invariant
on all levels under $\theta$ and under the signed spatial permutations.

\subsection{Slab vectors and a uniform trace bound}

\begin{lemma}[Slab vectors]\label{limit:vectors}
Let $F,F'$ be based in $[0,\infty)$ and use levels through $N$.
Take $p$ large enough to read $\widetilde F$ in $[0,p/D_N]$, and put
\[
    v_F=\lambda^{-p} K_{\widetilde F}\Omega .
\]
This vector is independent of the choice of $p$. We have
\[
   |v_F|\le\norm{F}_\infty\Omega,\quad
   \norm{v_F}\le\norm{F}_\infty,\quad
   v_1=\Omega,\quad
   \langle\Omega,v_F\rangle=\E_N[F].
\]
If $F$ uses only levels $m\ge j$, then for $t\in\N_0/D_j$,
\begin{equation}\label{limit:slab}
   \E_N[\overline{\theta F'}\,\tau_t F]
    =\big\langle v_{F'},(K/\lambda)^{tD_N}v_F\big\rangle .
\end{equation}
Both observables may be gauge dependent.
\end{lemma}

\begin{proof}
The first assertions follow from $K\Omega=\lambda\Omega$, kernel
domination by $\norm{F}_\infty K^p$ and \eqref{limit:mu}.
By Lemma~\ref{limit:collar}, conditioning the product on $U$ gives
$\overline{\theta\widetilde{F'}}\,\tau_t\widetilde F$. Neither
factor uses a link on either cut at $0,t$. Cut the integral in
\eqref{limit:mu} there. The future part gives $v_F$, the past part
gives $\overline{v_{F'}}$ by reflection of the Wilson weight and Haar
measure, and the intervening slab gives $(K/\lambda)^{tD_N}$. At
$t=0$ the two cuts coincide and the middle operator is the identity.
\end{proof}

\begin{lemma}[Uniform trace bound]\label{limit:trace}
There are $T_1\in4\N$, $T_1\ge n$, and $S_1<\infty$, depending only on
$b,n$ and the stage data, for which
\[
     \Tr \mathbb{T}_N^k\le S_1
       \qquad(N\ge0,\ k\in\N,\ k\ge T_1).
\]
\end{lemma}

\begin{proof}
This is where the uniform constants in (T2) of
Theorem~\ref{flow:density} matter. The enlargement in
Lemma~\ref{coarse:comparison} uses bounds per slice independent of $N$
and absorbs a factor $T$ by lowering a common exponential rate. Thus
we may take a common threshold $T_1$ and a common constant $C_1$ in
that comparison. Let $v$ be the scalar in the infinite-time datum
at this cutoff. Lemma~\ref{coarse:cover} bounds the absolute forced
sum by one. The direct and row terms are nonnegative, and (F3) gives
$A_{\mathrm{per}}\ge-e_1T$, $e_1=b^{-1/3}$. Integration at $T=T_1$
therefore gives
\[
    e^{-vn^3 T_1}Z_N(T_1)\le (1+C_1)e^{e_1 T_1}.
\]
Write $\rho_*=e^{-vn^3}\lambda^{D_N}$ for the largest eigenvalue
with the same scalar removed. This is $\lambda_0$ in the notation of
Section~\ref{sec:coarse}, so $\rho_*\ge e^{-C_3n^3\ell}$ by
Lemma~\ref{coarse:lambda}. Dividing cancels the scalar and gives
\[
  \Tr \mathbb{T}_N^{T_1}
    =\frac{e^{-vn^3T_1}Z_N(T_1)}{\rho_*^{T_1}}
    \le (1+C_1)e^{(e_1+C_3 n^3\ell)T_1}=:S_1 .
\]
The trace decreases with $k$ by \eqref{limit:finitegap}.
\end{proof}

\begin{lemma}[Removal of the time period]\label{limit:time}
If $F$ is based in an interval of integer endpoints and length $h$,
then for all $N$ and $T\in4\N$ with $T\ge T_1+h$,
\begin{equation}\label{limit:circles}
  \big|\E_{N,T}[F]-\E_N[F]\big|
     \le 2S_1\norm{F}_\infty e^{-\Delta(T-h-T_1)} .
\end{equation}
\end{lemma}

\begin{proof}
First set all links above level $N$ in $F$ equal to the identity.
This leaves both expectations unchanged, preserves the support
condition and can only decrease the supremum norm. Use the interval
in the statement to define $D=\lambda^{-hD_N}K_{\widetilde F}$.
Its kernel is dominated in modulus by $\norm{F}_\infty$ times the
positive kernel of $\mathbb{T}_N^h$. Applying this to the absolute
value of a slice function gives $\norm{D}\le\norm{F}_\infty$.
Lemma~\ref{limit:collar} gives the same insertion in both integrals,
so
\[
   \E_N[F]=\langle\Omega,D\Omega\rangle,\qquad
   \E_{N,T}[F]
     =\frac{\Tr(\mathbb{T}_N^{T-h}D)}{\Tr\mathbb{T}_N^T}.
\]
Subtract the orthogonal projection onto $\Omega$ from
$\mathbb{T}_N^{T-h}$, leaving a positive operator $R$. By
\eqref{limit:finitegap} and Lemma~\ref{limit:trace},
\[
   \Tr R\le e^{-\Delta(T-h-T_1)}
       \big(\Tr\mathbb{T}_N^{T_1}-1\big)
       \le S_1 e^{-\Delta(T-h-T_1)}=:\varepsilon .
\]
The numerator differs from $\E_N[F]$ by $\Tr(RD)$ of modulus at
most $\varepsilon\norm{F}_\infty$. The denominator exceeds one by
$\Tr(R\mathbb{T}_N^h)\in[0,\varepsilon]$. These two errors give
\eqref{limit:circles}.
\end{proof}

\subsection{Extraction on the line and on circles}

\begin{lemma}[Finite-dimensional densities]\label{limit:densities}
Let $A_j\subset\mathcal{L}_j$ be finite sets of $a_j$ links for
$0\le j\le i$. For $N\ge i+1$ the joint law under $\Pp_N$ on these
coordinates has a density $f_N$ with respect to product Haar measure,
with
\begin{equation}\label{limit:bounds}
  \prod_{j=0}^i e^{-4\kappa\widehat\beta_{j+1}a_j}
     \le f_N\le
  \prod_{j=0}^i Z(2\kappa\widehat\beta_{j+1})^{-a_j}.
\end{equation}
The bounds also hold under $\Pp_{N,T}$ for distinct physical links
at each level on the circle.
\end{lemma}

\begin{proof}
For $\beta=\beta_{j+1}^N$ we have
\[
   e^{-4\kappa\widehat\beta_{j+1}}\le \rho_\beta
       \le Z(2\kappa\widehat\beta_{j+1})^{-1},
\]
since $0\le s\le2$ and $Z$ decreases from one. Given the higher
levels and all choices of predictors in the step down to $j$, the
density on $A_j$ is a product of translates of $\rho_\beta$.
The inequalities are independent of the predictors and hence survive
averaging over the shared choices. For a nonnegative test function of
all the indicated links, integrate out $A_0$ first, bounding its
conditional integral on both sides by the corresponding multiples of
its Haar integral. Continue with $A_1,\ldots,A_i$. This proves
\eqref{limit:bounds} on either geometry.
\end{proof}

\begin{proposition}[Joint laws]\label{limit:law}
From any infinite set of cutoffs one can extract $N_i\to\infty$ with
$\beta_j^{N_i}\to\beta_j$ at each fixed level and
$\Pp_{N_i}\to\Pp$ weakly on $\Xi$. The sequence can be chosen so
that $\Pp_{N_i,T}$ converges to a law $\Pp^{(T)}$ for every admissible
fixed $T$. All these convergences hold on bounded Borel cylinder
functions, and the limiting densities satisfy \eqref{limit:bounds}.
For every such $F$ on the line, using its periodic image for large $T$,
\[
  \lim_{T\to\infty}\lim_{i\to\infty}\E_{N_i,T}[F]
    =\E[F]
    =\lim_{i\to\infty}\lim_{T\to\infty}\E_{N_i,T}[F],
\]
where $\E$ denotes expectation under $\Pp$.

The stated spatial and time symmetries of the joint laws pass to
$\Pp$. For $F$ based in $[0,\infty)$,
$\E[\overline{\theta F}F]\ge0$. For $F,F'$ based respectively in
$(-\infty,a]$ and $[a+g,\infty)$, $a\in\Z$, $g\in\N_0$,
\begin{equation}\label{limit:decay}
  \big|\E[FF']-\E[F]\E[F']\big|
       \le e^{-\Delta g}\norm{F}_\infty\norm{F'}_\infty .
\end{equation}
\end{proposition}

\begin{proof}
All the field spaces are countable products of compact metrizable
spaces. Weak compactness of probability laws, compactness of the
coupling bands and diagonal extraction over levels and periods give
one subsequence with all the required weak limits. On each finite set
of coordinates, integrate a nonnegative continuous test against the
two bounds in \eqref{limit:bounds} and pass to the limit. This bounds
the limiting measure above and below by the same multiples of Haar
measure and proves the density assertion. Continuous functions are
dense in $L^1$ of that Haar measure. By the common upper bound, the
approximation error in every integral, including the limiting one,
is bounded by a fixed multiple of the $L^1$ error. This proves
convergence on bounded Borel tests, also on any fixed circle by the
circle part of Lemma~\ref{limit:densities}.

Choose an interval with integer endpoints in which $F$ is based.
For $T\ge T_1+h$ its links embed in the circle, so we may take
$i\to\infty$ in \eqref{limit:circles}. The resulting bound tends to
zero with $T$. Applying the same estimate first at each fixed cutoff
proves the other order of limits along this common sequence.

The symmetries pass by testing on cylinder functions. Reflection
positivity follows from \eqref{limit:slab} with $t=0$.
For \eqref{limit:decay} translate by $-a$, then write the two
functions as $\overline{\theta F_1}$ and $\tau_g F_2$, where both
$F_i$ are based in $[0,\infty)$. At finite cutoff their product
has expectation $\langle v_{F_1},\mathbb{T}_N^g v_{F_2}\rangle$.
The contribution of the projection onto $\Omega$ is the product of
the expectations. The complementary contribution has modulus at most
$e^{-\Delta g}\norm{F}_\infty\norm{F'}_\infty$ by
\eqref{limit:finitegap} and Lemma~\ref{limit:vectors}. Passing along
the sequence proves the claim.
\end{proof}

\subsection{Passing the kernels to the limit}

The tests in the block rule can be discontinuous functions of the
input. Convergence on bounded Borel cylinder functions lets us retain
the tests as they stand. Write $\mathcal{A}_+$ for the space of
functions based in $[\delta,\infty)$ for some $\delta>0$ depending
on the function.

\begin{lemma}[Integrating out lower levels]\label{limit:conditioning}
Let $F$ be a bounded Borel cylinder function using only levels through
$j$. Denote by $F_j^N$ the function of $V_j$ obtained by averaging over
the steps from $j$ down to zero with couplings
$\beta_j^N,\ldots,\beta_1^N$. Define $F_j$ in the same way with limiting
couplings $\beta_j,\ldots,\beta_1$. Both are cylinder functions and
$F_j^{N_i}\to F_j$ uniformly. Any interval in which $F$ is based
works also for $F_j$. For every bounded Borel cylinder function $G'$
using only levels $m\ge j$,
\begin{equation}\label{limit:upper}
    \E[G' F]=\E[G' F_j].
\end{equation}
If in addition $F\in\mathcal{A}_+$, then for every
$F'\in\mathcal{A}_+$, without a restriction on its levels,
\begin{equation}\label{limit:reflected}
    \E[\overline{\theta F'} F]=\E[\overline{\theta F'} F_j].
\end{equation}
\end{lemma}

\begin{proof}
Each step reads only finitely many links for the given test. The
sets of potential inputs can be fixed in advance by taking the full
patches. Lemma~\ref{limit:collar} with top level $j$ gives the support
assertion, and for $N\ge j$,
\[
    F_j^N(V_j)=\E_N[F\mid V_j,\ldots,V_N].
\]
Changing one coupling from $\beta$ to $\beta'$ changes the averaged
function in supremum norm by at most
\[
   \norm{F}_\infty\,d\int_G
        |\rho_\beta-\rho_{\beta'}|\,\dd\mu_G ,
\]
where $d$ counts the output links needed at that step. This follows
by telescoping the product of noise densities in the representation
\eqref{limit:predictor}. The remaining rules are independent of the
coupling. The integral tends to zero by continuity on the compact
group, giving uniform convergence over the finitely many steps.

For \eqref{limit:reflected}, take $N$ large enough to include both
observables. Enlarge the conditioning sigma field generated by
$V_j,\ldots,V_N$ by the auxiliary variables of the lower steps at
strictly negative times, using only links with both ends negative.
The enlarged sigma field contains $\theta F'$ by the collar bound.
The auxiliary variables needed for $F$ have strictly positive times
and are independent of this sigma field. The conditional expectation
of $F$ is therefore still $F_j^N$. This proves the finite-cutoff
identity with $F_j^N$ in place of $F_j$. For \eqref{limit:upper}
the original conditioning suffices. In both identities replace
$F_j^{N_i}$ by $F_j$ using uniform convergence, then apply
Proposition~\ref{limit:law} to the fixed Borel tests.
\end{proof}

In \eqref{limit:upper}, take $F$ to depend only on level $j-1$,
$j\ge1$. Then $F_j$ is given by one block kernel at coupling
$\beta_j$. The monotone class theorem extends the identity from
cylinder tests to the sigma fields of level $j-1$ and of all levels
from $j$ upwards. Thus this kernel is the conditional law of
$V_{j-1}$ given $(V_j,V_{j+1},\ldots)$.

\subsection{Reconstruction and arbitrary positive times}

\begin{proposition}[Time evolution]\label{limit:semigroup}
The form
\[
   (F',F)_+=\E[\overline{\theta F'}F],
       \qquad F',F\in\mathcal{A}_+,
\]
is positive semidefinite and Hermitian. Let $\mathcal{H}$ be the
completion after dividing by its null space, and $[F]$ the class of
$F$. Then $\norm{[F]}\le\norm{F}_\infty$. There is a unique strongly
continuous semigroup with
\begin{equation}\label{limit:evolution}
    e^{-t\mathbb{H}}[F]=[\tau_t F]
    \quad\text{for }t\in\N_0/D_j,\quad
       F\text{ using only levels }m\ge j.
\end{equation}
Its Hamiltonian satisfies $\mathbb{H}=\mathbb{H}^*\ge0$.
The time-one operator
$P=e^{-\mathbb{H}}$ is a positive contraction, fixes $[1]$ and has
zero kernel.
\end{proposition}

\begin{proof}
By Lemma~\ref{limit:vectors} and Proposition~\ref{limit:law},
with all finite-cutoff vectors and operators below taken at $N_i$,
\begin{align}
    (F',F)_+
       &=\lim_i\langle v_{F'},v_F\rangle,\label{limit:gram}\\
    (F',\tau_t F)_+
       &=\lim_i\langle v_{F'},(K/\lambda)^{tD_{N_i}}v_F\rangle
           \label{limit:translate}
\end{align}
under the mesh restriction of \eqref{limit:evolution} in the second
line. The first line proves the assertions about the form and norm.
Before completing, every class has a representative using a single
level as high as desired. Indeed, take $j'$ at least as large as the
highest level in $F$. By \eqref{limit:reflected}, $F-F_{j'}$ pairs
to zero with every element of $\mathcal{A}_+$, and $F_{j'}$ retains
the same positive margin.

Fix $t\in\N_0/D_j$ and choose representatives for the second argument
using only levels $m\ge j$. By \eqref{limit:translate} and
$0\le K/\lambda\le1$,
\[
   |(F',\tau_t F)_+|\le \norm{[F']}\,\norm{[F]} .
\]
In particular the translate of a null difference is null, and
$P_t[F]=[\tau_tF]$ defines a contraction on the quotient. It extends
to $\mathcal{H}$. Taking both arguments on levels $m\ge j$ in
\eqref{limit:translate} shows that this contraction is self-adjoint
and positive. Its value is independent of the choice of mesh, since
representatives at the finer of two levels work in both definitions.
For any two times in
$\mathbb{D}=\bigcup_{j\ge0}\N_0/D_j$, choose a common mesh and
translate twice. The first translation preserves the level restriction
and the positive margin, giving $P_tP_{t'}=P_{t+t'}$.

Set $P=P_1$. It fixes the constant class, and $P_{1/D_j}$ is the
unique positive $D_j$-th root of $P$. Thus $P_t=P^t$ at every
positive time in $\mathbb{D}$. To check continuity at zero we use
the strict margin in the definition of $\mathcal{A}_+$. If $F$ is
based in $[\delta,\infty)$, choose $j$ above all its levels with
$1/D_j\le\delta/2$. Then $\tau_{-1/D_j}F_j$ is based in
$[\delta/2,\infty)$, so
\[
     [F]=[F_j]=P^{1/D_j}[\tau_{-1/D_j}F_j].
\]
Such vectors are orthogonal to $\ker P^{1/D_j}=\ker P$. Their density
proves $\ker P=0$.

Spectral calculus now defines the densely defined self-adjoint
$\mathbb{H}=-\log P\ge0$. The spectral measure has no atom at zero for
$P$, so $P^t$ tends strongly to the identity as $t\downarrow0$ by
dominated convergence. This gives the claimed semigroup, unique by
the density of $\mathbb{D}$ and continuity.
\end{proof}

\begin{proposition}[Spectrum and trace]\label{limit:spectrum}
The eigenspace of $P$ at one is spanned by $[1]$. On $[1]^\perp$ the
spectrum of $P$ lies in $[0,e^{-\Delta}]$. Moreover
\[
   \Tr P^k\le S_1\qquad(k\in\N,\ k\ge T_1).
\]
In particular $P$ is compact, and $\mathbb{H}$ has discrete spectrum
with at most $S_1 e^{T_1 E}$ eigenvalues up to energy $E$, counted
with multiplicity.
\end{proposition}

\begin{proof}
Let $m_N=\E_N[F]$ and $m=\E[F]$ for $F\in\mathcal{A}_+$.
The vector $v_F-m_N\Omega$ is orthogonal to $\Omega$.
By \eqref{limit:finitegap} and \eqref{limit:slab},
\[
   \E_N[\overline{\theta F}\,\tau_1 F]-|m_N|^2
      \le e^{-\Delta}\big(\E_N[\overline{\theta F}F]-|m_N|^2\big).
\]
In the limit this is $\langle w,Pw\rangle\le e^{-\Delta}\norm{w}^2$
for $w=[F]-m[1]$. Since $\langle[1],[F]\rangle=m$, such vectors
are dense in $[1]^\perp$. This subspace is invariant under $P$, so
positivity gives the spectral assertion and simplicity at one.

For the trace let $F_1,\ldots,F_d\in\mathcal{A}_+$ have linearly
independent classes, fix an integer $k\ge T_1$, and form
\[
   \Gamma^N_{ab}=\langle v_{F_a},v_{F_b}\rangle,\qquad
   B^N_{ab}=\langle v_{F_a},\mathbb{T}_N^k v_{F_b}\rangle .
\]
By \eqref{limit:gram} and \eqref{limit:translate} these matrices
converge along the chosen sequence to $\Gamma,B$ formed from the
classes and $P^k$. Invertibility of $\Gamma$ implies invertibility
of $\Gamma^N$ eventually. Orthonormalizing with $(\Gamma^N)^{-1/2}$
shows that the trace of the compression to the span of the $v_{F_a}$
is $\Tr((\Gamma^N)^{-1}B^N)$. Positivity and Lemma~\ref{limit:trace}
bound this by $S_1$. Taking the limit bounds the corresponding
compression trace $\Tr(\Gamma^{-1}B)$ by the same number.

By reflection invariance and Cauchy--Schwarz,
$\norm{[F]}\le\norm{F}_{L^2(\Pp)}$. Thus $\mathcal{H}$ is separable
and we can obtain an orthonormal basis by orthonormalizing a countable
dense family of classes. The compression bounds on its finite initial
segments give $\Tr P^k\le S_1$. The positive $T_1$-th root of the
compact operator $P^{T_1}$ is compact. Since $P$ is injective, its eigenbasis
gives an eigenbasis for $\mathbb{H}$, and each energy at most $E$
contributes at least $e^{-T_1 E}$ to $\Tr P^{T_1}$.
\end{proof}

The compression argument gives only an upper bound for the limiting
trace. A one-dimensional space would satisfy all these spectral
estimates. To exhibit excited states, we next prove a lower bound on
correlations.

\section{Winding loops and the first excitation}\label{sec:states}

We retain the hypotheses of Section~\ref{sec:limit}.
To detect a state orthogonal to the vacuum, we use spatial winding
loops at level zero. The centre symmetry makes their traces have mean
zero. Small plaquettes keep the traces nearly constant in time, and
an identity in $\SU(2)$ prevents three such traces from being small
simultaneously. We first transfer the bad slab estimate of
Section~\ref{sec:coarse} to the infinite-time probability law.

\subsection{Large plaquettes in a time interval}

Use the threshold and collar margin
\[
  \varepsilon_0=\frac{t}{200n^2}=\frac{M}{200n^2\sqrt b},
  \qquad q=2J_0+5>c_0 .
\]
Here $\varepsilon_0$ is the threshold $t'$ for a bad slab, and $c_0$
is the level-zero collar of Section~\ref{sec:limit}. Write $V_p$ for
the plaquette transport of $V_0$.

\begin{lemma}\label{states:rare}
For an integer $1\le s\le b$, let $\mathcal B_s$ be the event that
some plaquette $p$ with all its times in $[0,s]$ satisfies
$|V_p-1|>\varepsilon_0$. Uniformly in $N\ge0$,
\[
  \Pp_N(\mathcal B_s)\le b^{-3}.
\]
\end{lemma}

\begin{proof}
Let $r_0\in4\N$ be the slab length of Section~\ref{sec:coarse},
of order $\ell$. Take $h$ to be the least multiple of $r_0$ above
or equal to $s+2q$. The indicator $F=\1_{\mathcal B_s}$ is based in
$A=[-q,h-q]$, since both ends of $[0,s]$ are at distance at least
$q$ from the respective ends of $A$. Write $\lambda$ for the top
eigenvalue of $\mathcal T_N$ and $\Omega$ for its positive unit
eigenvector. With $\widetilde F$ the conditional expectation given
the finest field, set
\[
  D=\lambda^{-hD_N}K_{\widetilde F}
\]
using the slab kernel on $A$. Its bounded kernel makes $D$
Hilbert--Schmidt. By \eqref{limit:mu} and the singular
values of $D$, for every $k\in\N$,
\begin{equation}\label{states:singular}
  \Pp_N(\mathcal B_s)^{2k}
   =\langle\Omega,D\Omega\rangle^{2k}
   \le \|D\|^{2k}
   \le \Tr\bigl((D^*D)^k\bigr).
\end{equation}
This step requires no operator positivity of $D$.

Take $T=2kh$ and divide the time circle into the arcs
$A_i=[-q+(i-1)h,-q+ih]$ for $1\le i\le 2k$. Let $\phi_i$ carry
$A$ onto $A_i$ by reflection for odd $i$ and by translation for even
$i$. The kernel of $D$ is real, so its adjoint interchanges the two
end slices. Reflection of the Wilson integral implements this
interchange. On gluing the kernels in the trace, each pair of
spatial half-weights gives one full weight. By
Lemma~\ref{limit:collar}, the conditional expectations of the
$\phi_i F$ are the transformed copies of $\widetilde F$, and their
product is the conditional expectation of the product, since the
arc interiors are disjoint. Thus, for $T$ large enough,
\begin{align*}
  \Tr\bigl((D^*D)^k\bigr)
   &=\lambda^{-TD_N} Z_N(T)
     \E_{N,T}\biggl[\prod_{i=1}^{2k}\phi_i F\biggr]\\
   &=\lambda^{-TD_N}\int_{\mathcal E_k} q^T(V)\,\dd V .
\end{align*}
Here $\mathcal E_k$ requires a plaquette witnessing the violation
in each of the intervals $\phi_i[0,s]$. Each such plaquette has
all its times strictly inside $A_i$, even for the reflected copies.

In the notation of Section~\ref{sec:coarse}, the pointwise
comparison \eqref{coarse:pointwise} and Lemma~\ref{coarse:cover}
give
\[
  0\le e^{-vn^3T}q^T(V)
    \le (1+C_N e^{-a_*T})e^{-A_{\mathrm{per}}(V)}.
\]
Indeed the absolute sum over forced covers is at most one. This
upper bound suffices because we impose the violations on all arcs
at once. It allows arbitrary signs in the forced sum.

Let $R$ be the least multiple of $4r_0$ at least $\max(8r_0,h)$.
Since $h<s+2q+r_0$ and $r_0=O(\ell)$, we have $h\le R\le3b\le b^3$
for large $b$. For $T\ge R$ let $A_{\mathrm{circ}}$ be the action
of the short terms on the circle at this choice of $R$. The bound
on the long terms gives
\[
  A_{\mathrm{per}}\ge A_{\mathrm{circ}}-Tk_0,
  \qquad 4Rk_0\le 1/100 .
\]
Write $\rho_* = e^{-vn^3}\lambda^{D_N}=e^{-vn^3-E_0}$ for the
quantity denoted by $\lambda_0$ in Section~\ref{sec:coarse}. Then
\eqref{states:singular} gives
\[
  \Pp_N(\mathcal B_s)^{2k}
   \le (1+C_N)e^{Tk_0}\rho_*^{-T}
          \int_{\mathcal E_k}e^{-A_{\mathrm{circ}}}\,\dd V .
\]

Partition the slices into blocks of length $h$ starting at the
left ends of the arcs, omitting the right end of each arc. The
strict inclusion of every witness puts a bad slab in every block.
Consequently $\mathcal E_k\subseteq\Omega_{\varnothing}$ in
Lemma~\ref{coarse:bad}. Its parameter $u$ satisfies
\[
  u\le \exp\!\left(-\frac{c_1M^2}{4\cdot200^2 n^4}\right)
    \le b^{-5}.
\]
Here the cost in the exponent absorbs the factor
$\exp(Cn^3\ell^2)$ in the estimate of $u$ by
$n^7\ell^2\le cM^2$ with $c$ small. In particular $uR/r_0\le1$.
Since $h\in r_0\N$ and $h\le R$, the circle bound of that lemma gives
\[
  \int_{\mathcal E_k}e^{-A_{\mathrm{circ}}}\,\dd V
       \le \bigl(\eta\rho_*^h\bigr)^{2k},
  \qquad \eta=2uR/r_0\le6b^{-4}.
\]
The powers of $\rho_*$ cancel exactly. Taking the $2k$-th root
and sending $k$ to infinity at fixed $N$ eliminates the factor
$(1+C_N)^{1/(2k)}$. The threshold on $T$ can also depend on $N$.
What remains is
$\Pp_N(\mathcal B_s)\le e^{hk_0}\eta\le b^{-3}$ uniformly in $N$.
\end{proof}

\subsection{Centre symmetry and a trace identity}

For $i\in\{1,2,3\}$ define $\zeta_i$ on the joint field by multiplying
by $-1$ each positive link in direction $i$ that crosses from
$x_i=nD_m-1$ to $x_i=0$ at its level $m$. All other positive links
are unchanged. Define $\zeta_i^N$ by this rule through level $N$
and by the identity at all higher levels.

\begin{lemma}\label{states:centre}
The law $\Pp_N$ is invariant under $\zeta_i^N$, and $\Pp$ is
invariant under $\zeta_i$.
\end{lemma}

\begin{proof}
At level $N$ a plaquette meets the seam in either zero or two
of its edges in direction $i$. The Wilson weight is unchanged, as
is Haar measure. In particular simultaneous twists of the two end
slices preserve the transfer kernel. The positive unit ground state
is therefore fixed by the twist, by simplicity, and the infinite-time
Wilson law is invariant.

For the step $m\to m-1$, lift the input periodically and put
\[
  \gamma(x)=(-1)^{\lfloor x_i/(nD_m)\rfloor}
\]
on the covering lattice. The twisted input on the cover is the gauge
transform by $\gamma$. On each path from $x$ to $z$, the transport
acquires the two endpoint factors $\gamma(x)$ and $\gamma(z)^{-1}$.
Changing the lift by a period in direction $i$ changes both signs,
so the transformed transport is independent of this choice.

The paths in the frame and predictor rules are specified on the
cover \cite[\S 7.1, pp.~36--38]{I}. Under the twist, the frame
at a root $L_my$ transforms by
\[
  h_{y,x}\longmapsto
       \gamma(L_my)h_{y,x}\gamma(x)^{-1}.
\]
Indeed this change of variables preserves the rooted minimization
problem, all comparison tests and the eligibility inequality for
each axial frame. For a coarse link $e=(y,y')$ it takes every
sample $X_x$ to $\gamma(L_my)X_x\gamma(L_my')^{-1}$. It therefore
preserves the minimum value of the predictor cost and carries its
unique minimizer, when used, to the transformed minimizer. Order
the fallback labels once at each physical site and link. Since
eligibility and weights are unchanged, the same uniform draws
select the same labels, including on all lifted copies. Thus
$Q_e$ acquires exactly the two root factors. These factors are
central, so multiplication by the same noise $\xi_e$ gives
\[
  V_{m-1}(e)\longmapsto
    \gamma(L_my)V_{m-1}(e)\gamma(L_my')^{-1}.
\]
Since $\gamma(L_my)=(-1)^{\lfloor y_i/(nD_{m-1})\rfloor}$,
this is the desired coarse twist. Descending through the levels
proves the assertion for $\Pp_N$, with the identity padding above
$N$ untouched. For each continuous cylinder function the actions
of $\zeta_i^N$ and $\zeta_i$ agree once $N$ is large enough.
Weak convergence along the chosen subsequence proves the assertion
for $\Pp$.
\end{proof}

\begin{lemma}\label{states:quaternion}
For $A,B\in\SU(2)$, put
\[
  x=\tfrac12\Tr A,\qquad y=\tfrac12\Tr B,\qquad
  z=\tfrac12\Tr(AB),\qquad r=|ABA^{-1}B^{-1}-1|.
\]
Then
\[
  x^2+y^2+z^2=1+2xyz-r^2/4\ \ge\ 3/4-r^2/4 .
\]
\end{lemma}

\begin{proof}
Write $A=x+\alpha$ and $B=y+\beta$ as unit quaternions, with
$\alpha,\beta\in\R^3$ imaginary. Then $z=xy-\alpha\cdot\beta$
and $r=|AB-BA|=2|\alpha\times\beta|$. Hence
\[
  r^2/4=(1-x^2)(1-y^2)-(xy-z)^2
       =1-x^2-y^2-z^2+2xyz .
\]
If $S=x^2+y^2+z^2<3/4$, the arithmetic-geometric mean inequality
gives $|xyz|\le(S/3)^{3/2}<1/8$, so the identity gives the claimed
lower bound. For $S\ge3/4$ the bound is immediate.
\end{proof}

\subsection{Persistence of the winding loops}

At integer time $u$ let $H_i(u)$ denote the holonomy of $V_0$
around the positive spatial circle in direction $i$ based at the
spatial origin. Set
\[
  W_i(u)=\tfrac12\Tr H_i(u)\quad(i=1,2),\qquad
  W_3(u)=\tfrac12\Tr\bigl(H_1(u)H_2(u)\bigr).
\]

\begin{proposition}\label{states:persistence}
Under every $\Pp_N$ and under $\Pp$ the three observables have
mean zero. Writing $\E_\star$ for either expectation, we have
\begin{equation}\label{states:loops}
  \sum_{a=1}^3\E_\star[W_a(0)W_a(s)]\ge\frac7{10}
  \qquad
  \left(s\in\Z,\quad 0\le s\le\frac{10n\sqrt b}{M}\right).
\end{equation}
\end{proposition}

\begin{proof}
The first twist changes the signs of $W_1,W_3$ and leaves $W_2$
fixed. The second changes the signs of $W_2,W_3$ and leaves $W_1$
fixed. The mean assertion follows from Lemma~\ref{states:centre}.

Fix $N$ and first suppose $s\ge1$. Since $n\le M$ in our window,
$s\le b$ for large $b$. On $\mathcal B_s^c$ compare the two
successive times $u,u+1$ for $0\le u<s$. Let $g_x$ denote the
forward temporal link at $x$ between these times and $U_{xy}(u)$
a forward spatial link. Going around the corresponding plaquette
gives
\[
  U_{xy}(u)=p_{xy}g_x U_{xy}(u+1)g_y^{-1},
  \qquad |p_{xy}-1|\le\varepsilon_0 .
\]
Multiplication by a unit quaternion preserves length. Replacing
the $n$ links one at a time and cancelling the intermediate temporal
transports therefore gives
\[
  |H_i(u)-g_0H_i(u+1)g_0^{-1}|\le n\varepsilon_0
  \qquad (i=1,2).
\]
The same $g_0$ works in both directions, so the corresponding
error for $H_1H_2$ is at most $2n\varepsilon_0$. Taking real
parts and summing in time yields
\[
  |W_a(0)-W_a(s)|\le 2ns\varepsilon_0
     =\frac{sM}{100n\sqrt b}\le\frac1{10}.
\]

At time zero the commutator of $H_1(0)$ and $H_2(0)$ is the
boundary holonomy of an $n$ by $n$ square on the spatial cover.
Tiling the square by unit plaquettes expresses this holonomy as
a product of $n^2$ conjugated plaquette transports. Indeed, adding
one tile at a time along successive rows replaces a boundary path
by the complementary path of the tile, inserting its holonomy
conjugated by transport from the base point. The chord of the
commutator is thus at most $n^2\varepsilon_0$. Lemma~\ref{states:quaternion}
now gives, on the same event,
\[
  \sum_{a=1}^3 W_a(0)^2\ge\frac34-\frac{M^2}{4\cdot200^2b}.
\]

By stationarity,
\[
  \E_N[W_a(0)W_a(s)]
    =\E_N[W_a(0)^2]-\tfrac12\E_N[(W_a(0)-W_a(s))^2].
\]
Using $|W_a|\le1$ on the exceptional event and
Lemma~\ref{states:rare}, we obtain
\begin{align*}
  \sum_{a=1}^3\E_N[W_a(0)W_a(s)]
    &\ge (1-b^{-3})\left(\frac34-\frac{M^2}{4\cdot200^2b}\right)\\
    &\hspace{1em}{}-\frac32\left(\frac1{100}+4b^{-3}\right)
      \ge \frac7{10}
\end{align*}
for large $b$. For $s=0$ use $\mathcal B_1^c$ to estimate the
commutator and omit the difference term. The traces and their
products are continuous cylinder functions, so the same bound
holds in the limit.
\end{proof}

\subsection{Excitation energy and rank}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:gap}
  and~\ref{thm:limit}]
Put $w_a=[W_a(q)]$ in the reflection Hilbert space. Since $q>c_0$,
these are classes of observables with a strictly positive margin.
They are orthogonal to $[1]$ by the mean assertion, and
$\|w_a\|\le1$ since $|W_a|\le1$. The loops use only spatial links,
so $\theta W_a(q)=W_a(-q)$. For any integer $k\ge0$,
\begin{align*}
  \langle w_a,P^kw_a\rangle
    &=\E[W_a(-q)W_a(q+k)]\\
    &=\E[W_a(0)W_a(2q+k)] .
\end{align*}
At finite cutoff, Lemma~\ref{limit:vectors} gives precisely the
same identity with $w_a$ replaced by $v_{W_a(q)}$, $P$ by
$\mathbb{T}_N$ and $\E$ by $\E_N$. Those vectors also have norm at
most one and are orthogonal to $\Omega$.

Choose
\[
  k=\left\lfloor\frac{10n\sqrt b}{M}\right\rfloor-2q
      \ge\frac{9n\sqrt b}{M}
\]
for large $b$, since $q$ is fixed and $n\sqrt b/M$ tends to infinity
uniformly in the window. By \eqref{states:loops}, the three matrix
elements sum to at least $7/10$ in either space. Thus the time-one
operator has nonzero restriction to the orthogonal complement of
the vacuum. It is positive and compact in both cases, by
Proposition~\ref{limit:spectrum} in the limit and the transfer
kernel construction at finite cutoff. Write $e^{-g}$ for its top
eigenvalue on this complement. Then $g$ is the first positive
energy in the limit and $g=E_1-E_0$ at finite cutoff. In the
latter case every eigenvector with nonzero eigenvalue is gauge
invariant since the transfer operator annihilates the orthogonal
complement of the gauge invariant space. Estimating each matrix
element on the orthogonal complement of the vacuum gives
\[
  \frac7{10}\le3e^{-kg},
  \qquad
  g\le\frac{\log(30/7)}{k}\le\frac{M}{5n\sqrt b}.
\]
The lower bound $g\ge\Delta$ follows in the limit from
Proposition~\ref{limit:spectrum} and at finite cutoff from
\eqref{limit:finitegap}.

Finally, spatial permutations and the three twists preserve the
limiting law, commute with time reflection and respect the collar.
They therefore act unitarily on the reflection Hilbert space and
commute with $P$. For the $k$ just chosen, at least one $P^kw_a$
is nonzero. If it comes from a single loop, permuting the axes
gives three nonzero vectors, one for each direction. If it comes
from the product, the same argument gives the three pairs
$\{1,2\},\{1,3\},\{2,3\}$, since interchanging the factors
preserves the trace. In either case the $i$-th twist acts by $-1$
exactly when direction $i$ occurs in the loop or pair. Thus any
two of these vectors have opposite signs under some unitary twist,
and each has a negative sign under a twist fixing the vacuum.
The three vectors and $[1]=P^k[1]$ are mutually orthogonal and
belong to the range of $P^k$. Hence $P$ has rank at least four.
\end{proof}

\appendix
\section{The positive pole of the renewal kernel}\label{sec:pole}

We work on the Banach space of bounded measurable complex functions on a
measurable space \(\mathcal{X}\), with the pointwise supremum norm. The norm
of a kernel \(A\) is
\[
  \|A\|=\sup_{x\in\mathcal{X}}|A|(x,\mathcal{X}),
\]
where the absolute value denotes total variation of the row. This is the
operator norm, since one can test each row separately against a measurable
function of modulus at most one. We write \(u\otimes\nu\) for the map
\(f\mapsto u\,\nu(f)\).

\subsection{The determinant and cyclic integrals}

In Section~\ref{sec:renew} a cycle with a single return uses the kernel
on the diagonal. We keep the specified pointwise values throughout.

\begin{lemma}\label{pole:det}
Let \(\mu\) be a finite measure on \(\mathcal{X}\). Suppose that
\(a_z(x,y)\) is a bounded jointly measurable kernel for each \(z\) in
a disc about zero, analytic in \(z\) in the supremum norm on
\(\mathcal{X}^2\), with \(a_0=0\). Write \(A_z\) for its integral operator
against \(\mu\). The Fredholm series
\[
  D(z)=1+\sum_{k\ge1}\frac{(-1)^k}{k!}
    \int_{\mathcal{X}^k}\det [a_z(x_i,x_j)]_{i,j=1}^k
    \prod_{i=1}^k\dd\mu(x_i)
\]
is analytic throughout the disc. Its zeros are exactly the points where
\(I-A_z\) fails to be invertible on bounded measurable functions.
With \(x_{k+1}=x_1\), for \(z\) sufficiently close to zero,
\begin{equation}\label{pole:cycles}
  -z\frac{D'(z)}{D(z)}
    =\sum_{k\ge1}\frac{z}{k}\frac{\dd}{\dd z}
      \int_{\mathcal{X}^k}\prod_{i=1}^k a_z(x_i,x_{i+1})
      \prod_{i=1}^k\dd\mu(x_i).
\end{equation}
The left side gives the meromorphic continuation of the right side
to the whole disc.
\end{lemma}

\begin{proof}
Fix \(z\), abbreviate \(a=a_z\), \(A=A_z\), and let \(d(s)\) denote the
same series with coefficient \((-s)^k/k!\), so \(d(1)=D(z)\).
Define its first minor by
\[
  F_s(x,y)=\sum_{k\ge0}\frac{(-s)^k}{k!}
     \int_{\mathcal{X}^k}\det [a(v_i,w_j)]_{i,j=0}^k
     \prod_{i=1}^k\dd\mu(x_i),
\]
where \(v_0=x,\ w_0=y\) and \(v_i=w_i=x_i\) for \(i\ge1\).
Hadamard's inequality bounds a determinant of order \(j\) here by
\(j^{j/2}\|a\|_\infty^j\). The factorials therefore give locally
uniform convergence in \(s,z\), also uniform in \(x,y\) for the minor.
The integrals of the finite products are continuous multilinear
expressions in the kernel entries, so both series are analytic.

Expanding the minor in its first row and then, separately, in its
first column gives the pointwise kernel identities
\begin{equation}\label{pole:minor}
  F_s=d(s)a+s\,aF_s=d(s)a+s\,F_sa ,
  \qquad d'(s)=-\int_{\mathcal{X}}F_s(x,x)\,\dd\mu(x).
\end{equation}
Here juxtaposition denotes integration over the intermediate variable.
For the row expansion the term in column zero gives \(d(s)a\).
Each of the other \(k\) terms gives the same integral after relabelling
the variables. Moving the selected variable to position one by a
simultaneous row and column permutation leaves the determinant unchanged,
and the cofactor sign is then negative. This gives the factor \(s\)
and the denominator \((k-1)!\). The column expansion works in the
same way. The last identity follows by distinguishing one of the
integrated variables in the derivative of \(d\).

If \(d(s)\ne0\), the first two identities give the two-sided inverse
\(I+sF_s/d(s)\) of \(I-sA\), with \(F_s\) acting by integration.
Conversely, if \(I-sA\) is invertible at a point, its inverse is
uniformly bounded in a neighbourhood there. Applying it to the first
identity for each fixed \(y\) bounds \(\|F_s\|_\infty\) by a constant
times \(|d(s)|\) in that neighbourhood. Hence \(|d'(s)|\le C|d(s)|\)
there. This excludes a zero of any finite order, and \(d(0)=1\).
Taking \(s=1\) proves the assertion about invertibility.

For \(z\) near zero we have
\(\mu(\mathcal{X})\|a_z\|_\infty<1\). For \(|s|\le1\), the Neumann
series in \eqref{pole:minor} now yields, uniformly in \(x,y\),
\[
   F_s/d(s)=\sum_{k\ge1}s^{k-1}a_z^{\,k},
\]
where the powers are iterated kernels. Integrating the diagonal gives
\(-d'(s)/d(s)\). Integrating in \(s\) from zero to one gives
\(-\log D(z)\) as the sum of the cyclic integrals in
\eqref{pole:cycles} with weights \(1/k\). The series converges locally
uniformly near zero by the same geometric bound, so we may differentiate
in \(z\).
\end{proof}

\subsection{Separation on the positive axis}

\begin{theorem}\label{pole:theorem}
Let \(P_j\) be nonnegative kernels and \(E_j\) real signed kernels on
\(\mathcal{X}\), for \(j\ge1\). Set
\[
   P(z)=\sum_{j\ge1}z^jP_j,\qquad E(z)=\sum_{j\ge1}z^jE_j,\qquad
   G(z)=P(z)+E(z).
\]
Suppose that for some \(0<\alpha\le1\) and finite \(L_R,\varepsilon\),
\[
   \sum_{j\ge1}e^{\alpha j}\|P_j\|\le L_R,\qquad
   \sum_{j\ge1}e^{\alpha j}\|E_j\|\le\varepsilon .
\]
Let \(H=P(1)\). Assume \(Hh=h\) with \(0\le h\le1\) and \(\sup h=1\).
Suppose a
probability measure \(\nu\) and constants \(C,\Gamma\ge1\) satisfy,
for every \(x\),
\[
   H(x,\dd y)\le C\nu(\dd y),\qquad
   H^2(x,\dd y)\ge\Gamma^{-1}\nu(\dd y).
\]
Define
\begin{align*}
  M_R&=1+(1+\Gamma^{-1})C\Gamma,\\
  r&=\min\left\{1,\frac1{4M_R L_R^2},
                      \frac{\alpha}{6M_R^3 L_R^4}\right\},
        \qquad d_0=\alpha r .
\end{align*}
If
\begin{equation}\label{pole:small}
  \delta:=(2L_R+\varepsilon)\varepsilon
    \le\min\left\{\frac1{4M_R},\frac{d_0}{8M_R^2}\right\},
\end{equation}
then \(I-G(z)\) is invertible for \(0\le z\le e^{d_0}\) except at
exactly one point \(z_*\). It satisfies \(|\log z_*|\le d_0/3\),
and the inverse has a simple pole there with rank-one residue.
\end{theorem}

\begin{proof}
The series are analytic in operator norm for \(|z|<e^\alpha\).
Since \(Hh=h\), we have \(L_R\ge1\), so \(r\le1/4\).
Taking the supremum in \(h\le C\nu(h)\) and using \(h=H^2h\)
gives
\[
   \nu(h)\ge C^{-1},\qquad h\ge\Gamma^{-1}\nu(h)\ge(C\Gamma)^{-1}.
\]
Remove the common part of the rows of \(H^2\) by setting
\[
   u=\Gamma^{-1}\1,\qquad A=H^2-u\otimes\nu\ge0.
\]
Then \(Ah=h-u\nu(h)\le(1-(C\Gamma)^{-1})h\). Thus \(A\) is a strict
contraction in the equivalent norm \(\|f\|_h=\sup_x|f(x)|/h(x)\).
The Neumann series for \(K=(I-A)^{-1}\) gives \(K\ge I\).
Applying \(K\) to \((I-A)h=u\nu(h)\) gives
\begin{equation}\label{pole:inverse}
  Ku=\frac{h}{\nu(h)},\qquad \nu(Ku)=1,\qquad
  \|K\|=\|K\1\|_\infty=\frac{\Gamma}{\nu(h)}\le M_R .
\end{equation}

\paragraph{Reduction to a scalar equation.}
For \(0\le\tau\le1\) put \(G_\tau=P+\tau E\). In the complex coordinate
\(z=e^{\alpha x}\), let
\[
  U_\tau(x)=G_\tau(e^{\alpha x})^2-H^2 .
\]
All the following estimates hold for \(|x|\le r\). The coefficients
\(Q_j\) of \(P(z)^2\) are nonnegative, vanish for \(j<2\), and satisfy
\(\sum_j e^{\alpha j}\|Q_j\|\le L_R^2\) by convolution. The Taylor
tail of \(e^{\alpha j x}\) starting at degree \(k\) is bounded by
\(|x|^k e^{\alpha j}\). Hence
\begin{align*}
  \|U_0(x)\|&\le L_R^2|x|,\\
  \|U_0(x)-xU_0'(0)\|&\le L_R^2|x|^2,\\
  \|U_\tau(x)-U_0(x)\|&\le 2L_R\varepsilon+\varepsilon^2=\delta .
\end{align*}
The last line follows by expanding the square in the given operator
order. Thus \(\|KU_\tau(x)\|\le1/2\), and
\[
   K_\tau(x)=(I-A-U_\tau(x))^{-1}
            =(I-KU_\tau(x))^{-1}K
\]
is analytic on a neighbourhood of this disc with norm at most
\(2M_R\) on the disc. Define \(q_\tau(x)=\nu(K_\tau(x)u)\).
Factoring \(I-G_\tau(z)^2\) leaves the factor
\(I-K_\tau(x)u\otimes\nu\). It is singular exactly when \(q_\tau(x)=1\),
in which case its nullspace is spanned by \(K_\tau(x)u\).
Elsewhere, writing \(K_\tau=K_\tau(x)\), we obtain
\begin{equation}\label{pole:formula}
  (I-G_\tau(z)^2)^{-1}
    =K_\tau+\frac{K_\tau u\otimes(\nu K_\tau)}{1-q_\tau(x)} .
\end{equation}

\paragraph{Location and sign.}
By \eqref{pole:inverse}, \(q_0(0)=1\). Since all lengths in the
square are at least two,
\[
   U_0'(0)=\alpha\sum_{j\ge2} j Q_j\ge2\alpha H^2 .
\]
Consequently, using \(H^2Ku=Ku\) and \(K\ge I\),
\[
   m:=q_0'(0)=\nu(KU_0'(0)Ku)
      \ge2\alpha\,\nu(KH^2Ku)\ge2\alpha .
\]
Expand \(K_0(x)\) as \(K+KU_0(x)K\) plus
\(KU_0(x)KU_0(x)K_0(x)\). The preceding bounds give
\begin{align*}
   |q_0(x)-1-mx|
      &\le (M_R^2L_R^2+2M_R^3L_R^4)|x|^2
       \le\tfrac{\alpha}{2}|x|,\\
   |q_\tau(x)-q_0(x)|
      &\le4M_R^2\delta\le d_0/2 .
\end{align*}
For the second line we used the resolvent identity
\(K_\tau-K_0=K_\tau(U_\tau-U_0)K_0\).
On \(|x|=r\) the total error from \(mx\) in \(q_\tau(x)-1\)
is at most \(d_0<mr\). By Rouch\'e's theorem there is exactly one
zero \(x_\tau\) in the disc, counted with multiplicity. It is real by
conjugation symmetry, and
\[
   (3\alpha/2)|x_\tau|\le d_0/2 .
\]

The zero varies continuously with \(\tau\) by simplicity and uniqueness.
At \(z_\tau=e^{\alpha x_\tau}\), the operator \(G_\tau(z_\tau)\)
commutes with its square, so it preserves the nullspace of
\(I-G_\tau(z_\tau)^2\). On the spanning vector
\(f_\tau=K_\tau(x_\tau)u\) it acts by a sign. That sign equals
\(\nu(G_\tau(z_\tau)f_\tau)\) since \(\nu(f_\tau)=1\), hence is
continuous. At \(\tau=0\) we have \(x_0=0\) and
\(f_0=h/\nu(h)\), so the sign is always positive. Multiplication of
\eqref{pole:formula} by \(I+G_\tau(z)\) on the left gives the inverse
of \(I-G_\tau(z)\) away from the zero. At the zero this multiplication
doubles the vector in the rank-one numerator, and the functional
\(\nu K_\tau(x_\tau)\) takes value one on \(u\). Thus the simple pole
persists in the \(z\) coordinate. Taking \(\tau=1\) yields the asserted
point \(z_*=z_1\) and uniqueness on \([e^{-d_0},e^{d_0}]\).

\paragraph{Smaller fugacities.}
For \(|z|\le e^{-d_0}\), positivity and the absence of a constant term
give \(|P(z)f|\le e^{-d_0}H|f|\). In the norm \(\|\cdot\|_h\)
the operator norm is therefore at most \(e^{-d_0}\). Returning to the
supremum norm and using \(0<d_0\le1\) gives
\[
   \|(I-P(z))^{-1}\|
      \le\frac{C\Gamma}{1-e^{-d_0}}\le\frac{2M_R}{d_0}.
\]
Since \(\|E(z)\|\le\varepsilon\le\delta\), the product of this bound
and \(\|E(z)\|\) is at most \(1/(4M_R)\) by \eqref{pole:small}.
The Neumann series now gives invertibility of \(I-G(z)\) on this
whole disc.
\end{proof}

\section{Locality of a blocking step}\label{sec:local}

This appendix proves (M2) of Section~\ref{sec:flow}. The issue is that
two of the operations defining a coefficient involve sums over placements.
One sum collects a translation coefficient of a curvature polynomial.
The other collects affine Hessians at a root. We show exactly which
placements enter each sum. This also specifies the choices in the step
used in Section~\ref{sec:step}.

Write $\Lambda=\Z^4/\Gamma$, with coordinate periods $P_\mu$ and
$P=\min_\mu P_\mu$, and $\Lambda^f=\Z^4/L\Gamma$ for the input.
Here $r$ is the output cover radius, $L$ is odd and $\pi$ is nearest-root
projection. Write $t,t'$ locally for the fine and output thresholds.
Take $P\ge C_s r$, increasing the stage constant so that
every fixed multiple of $r$ used for a local construction below is
less than $P/100$. This restriction concerns individual local operations.
Chains, paths and clusters can be arbitrarily long. We use the
notation of \cite[Sections 10--15]{I} within a step, in particular
$g=\beta^{-1/2}$. The array data, cut lengths, path conventions,
indicator sets and masks at this step are fixed in common for all
periods.

\begin{theorem}[Correspondence of coefficients]\label{local:theorem}
Consider two steps on inputs of the class of Section~\ref{sec:flow},
with the same $P$, coupling and stage data and the choices below.
Include among chart maps the global maps
$x\mapsto z+hx$ with $h\in B_4$ and $h\Gamma_1=\Gamma_2$. Suppose the
local operations in question are defined and their sums and integrals
absolutely convergent.
\begin{enumerate}[label=(\roman*)]
\item For any box, time or global chart map $\phi$, correspondence
of the input labels under its fine map $\phi_f$ implies correspondence
of the regular family $F$ before the reset under $\phi$. This assertion
can be used for just the labels in the chart, before summing Hessians.
\item If the inputs correspond under all box maps, then the kinetic
shifts $\varepsilon$ and the output
couplings $\beta'$ agree. Here one needs absolute convergence of
the sum of affine Hessians at each root.
\item With the shifts equal, the correspondence in (i) extends to
$E',K'$. In particular the output retains (C4) and (C5), and time
correspondence of the inputs in addition to box correspondence gives
time correspondence of the outputs.
\end{enumerate}
\end{theorem}

These statements apply successively to the actual Wilson runs, with the
shortest-period cube as one of the tori. On a cube we use real
gauge-invariant families $E,K$ with the full signed permutation
symmetry for both, including their records. A $K$ factor can occur in
a component with no output flag. Thus its symmetry matters even in
part (i). Nothing requires the volume constants $v'$ to be equal.
Section~\ref{sec:step} supplies the analytic hypotheses of the theorem
and proves the density identity. Here we follow the definitions of its
coefficients.

\subsection{Geometry and comparison of local data}\label{local:geometry}

For a chart $\phi:B_1\to B_2$ write its formula on the cover as
$y\mapsto z+hy$. For a time chart the spatial directions are unrestricted
and the map is a time translation. The fine formula is $x\mapsto Lz+hx$
on $\pi^{-1}B_1$. Indeed the offsets from $Ly$ form the integer cube
of radius $(L-1)/2$, invariant under $h$. Thus
$\pi\phi_f=\phi\pi$, and an interval of $m$ sites pulls back to $Lm$
sites. In particular the fine chart has the same type.

\begin{lemma}\label{local:cover}
Chart maps preserve distances and the cover number $d_r(X)$ for
$X\subset B_1$. For $u\le P/16$ the same formula carries the closed
$u$-neighborhood of $X$ onto that of $\phi X$, and it carries $X^+$
onto $(\phi X)^+$. The analogous assertions hold at the fine scale.
\end{lemma}
\begin{proof}
For a global map this follows by isometry. In each bounded direction
the enlarged interval has at most one quarter of the corresponding
period plus $P/8$ sites, on either torus. Differences there are unique
short differences. This proves the metric and neighborhood assertions,
including the assertion for incident plaquettes.

Centers of covering balls may lie outside the chart. In a circle of $p$
sites retract onto the interval $[a,b]$ of $m\le p/4$ sites by fixing
the interval and sending $b+i$ to $\max(a,b-i)$ for $1\le i\le p-m$.
This map is nonexpanding even across the last edge. Use it in the
bounded coordinates, with the identity elsewhere. Retracting the
centers preserves the covering of $X$. When two balls contain equal or
neighboring points, their retracted centers have balls containing the
retractions of those points, again equal or neighboring. Thus a connected
cover stays connected. The new balls lie in the $r$-neighborhood of
the chart, where they can be transported intact. This gives one
inequality for the minimum, and the inverse chart gives the other.
The argument applies with the fine periods and fine cover radius.
\end{proof}

\begin{lemma}\label{local:paths}
Suppose a family on $\Z^4$ is permuted, with its functions, by
translations and signed permutations. Give each label a finite support
which is nearest-neighbor connected or contained in a box of at most
$P/4$ sites per side. Taking period orbits and evaluating on periodic
fields gives corresponding labels in every chart. The same holds for
mixed data, with translations by $Lz$ on fine positions and $z$ on
coarse positions, using the projected support on the coarse lattice.
\end{lemma}
\begin{proof}
Consider a label whose image lies in a chart. Put one site of a
representative in the lifted chart. In a bounded direction a neighbor
cannot leave the lifted interval and still project into it, since the
gap to its next translate exceeds one. Connectivity therefore puts
the whole representative in the lift. In the small-box case each
coordinate difference from the first site has magnitude less than
$P/4$. The difference between that coordinate and its representative
in the interval is a period multiple of magnitude less than half the
period, hence zero. Only periods in unrestricted directions remain to
be divided out, and the map identifies those periods. This gives the
bijection and its inverse, preserving every traversal of every path.
The proof for mixed data uses $\pi\phi_f=\phi\pi$.
\end{proof}

We use the final-predicate convention of \cite[pp.~43--44, 133--134]{I}.
The overlap set $X$ contains all dependencies, including tests with
negative answers, internal histories, paths and centers tested for
external flags. Only the one-plaquette reads solely for the final
predicate on the fixed external field may extend to $X^+$. When that
field is integrated, those endpoints enter the new overlap set.
They do not start a further round of flag tests. We keep the literal
tested sets in every indicator, even when two tests coincide on a
particular field.

Call a rule local and covariant if it uses just these data and the
chart identifies its labels with $X^+$ in the chart, preserving the
function, support, anchor and record. For a regular function comparison
is on $G_X=\{\operatorname{Bad}(V)\cap X=\varnothing\}$, including
the derivatives through order $k$ of the good branch with the tests
fixed. For forced functions comparison includes their predicates on
every field. It suffices to compare the formulas on those domains.
Products, lists, multisets and connected collections preserve this
property on union supports when the selection rules are preserved.
So do integrals by a measure-preserving change of variables and
absolutely convergent sums over corresponding index sets. Finite
matrix operations respect a simultaneous orthogonal change of bases.
We will specify the sets of indices whenever this observation is used
for a sum which might otherwise involve the whole torus.

\subsection{Choices made in common}\label{local:recipe}

Fix the translation-covariant path and tie rules on the cover once.
Use each oriented rule $R$ in the channels $hRh^{-1}$, $h\in B_4$,
with the prescribed equal weights. This includes the paths of the
kernels and of the curvature arrays in \cite[pp.~40--42, 110--111]{I}.
Use the same lifted labels, with all endpoint shifts, for the actual
arrays throughout the run. A change of chart with linear part $h'$
sends channel $h$ to $h'h$. Lemma~\ref{local:paths} explains how to do
this without applying a permutation of unequal periods to the torus.
Where an identity involves several operations depending on a choice,
carry out the complete identity before averaging. Where a protected
analytic exponent is chosen, average inside that exponent as detailed
below. No new factor of $1/|B_4|$ is applied to a weight already in
a row or coefficient.

For location tests use the oriented initial point of a row and the
initial point of the last plaquette of a curvature term in its channel.
For unoriented physical tests use the minimum distance over incident
vertices. Project fine sites by $\pi$. For an axial construction
call the indicated point the center. For a link or link block use
both ends as centers with weights $1/2$. Average axial orders uniformly
over the $24$ coordinate orders. Short hulls and common boxes are
max-norm balls of the stated stage radii about these centers, with
the union of the needed supports retained. An extra unit of radius
suffices for the second endpoint. Paths in each order stay in the
box. For a long curvature term use the anchor, actual paths and
plaquette sites in its indicator, and keep every additional test of
its mask in its dependency set. Use these same rules for prescribed
terms. We describe the particular alignments at the reset separately.

Distinguish a center of a formula from the anchor of a resulting
regular label. Use $\pi o_i$ for the linear term of
\cite[eq.~(13.4)]{I}. When assigning other result anchors to $F$ on
$X$, take the copies
\[
                    (x,X,F/|X|),\qquad x\in X .
\]
This assignment preserves the sum and commutes exactly with charts.
Keep the assigned anchor when normalizing a label or adding its
clover. Use the copy rule again for newly created regular differences
of path terms. This implements the result-root convention of
\cite[Section~12.2]{I} also for a large winding support, with no
choice of a representative in a symmetry orbit.

\subsection{The data of a sector}\label{local:sector}

Fix the output $V$, the list $\Sigma$ of typed seeds including its
actual flags, the tags $\vartheta$ and frozen values $U_F$. A link
is carried as an oriented link, with the inverse value on reversal.
In positive-link storage $U_e=\exp(a_e)\bar V_e$ the change for a
reversed link is
\begin{equation}\label{local:reversal}
             a_e\longmapsto -\Ad(\bar V_e^{-1})a_e .
\end{equation}
Indeed $U_e^{-1}=\bar V_e^{-1}\exp(-a_e)$. Use the same orthogonal
change on $Z_e$. The copy $\bar V$ is the identity inside a cell and
the corresponding bond value on a crossing. Haar measure on the frozen
variables is preserved.

Use independent uniform orders for the internal trees. Use the uniform
reference laws of \cite[pp.~37--38, 134]{I} on the full sets of labeled
axial alternatives and connector positions before eligibility. An
axial root and order are carried to their images. For a connector at $x$
on the bond from $y$ to $y+e_i$, use $\phi_f x$ if orientation is
preserved and $\phi_f(x+Le_i)$ on reversal. Its value in the second
case is the inverse and its weight is preserved, since
\[
       w(x+Le_i-L(y+e_i))=w(x-Ly)
\]
and $w$ is invariant under signed permutations. All uses of a physical
tag share the same sample. Transforming the patches takes the eligibility
criteria, the lists of allowed alternatives and the minimizing branches
onto one another. The likelihoods, including their denominators, thus
transform with the reference laws. At a tag of zero likelihood use
the formula for that very alternative. The product with the likelihood
then vanishes. Where a likelihood is replaced by one on the intact
sector the minimizing branch ignores the alternative. These conventions
give covariance of $Q_b(U)$ and its noise chords including on fallback
branches. Take all scalar input profiles radial, in particular
$\chi_{\rm int},\chi_{\rm rare},\chi_{\rm hard},\chi_{\rm out}$.
The exponential-coordinate Haar density and its extension are even
and $\Ad$-invariant.

Here are the dependency checks for the remaining data.

\paragraph{Rows and selections.}
Use the lifted length cut $R_d$ of \cite[p.~114]{I}, in fine units,
on each factor $\mathcal{L},M,N,\mathcal{L}'$ of the transported
kernels before forming products. In this list $M,N$ denote the two
maps of \cite[Section~10.2]{I}. An entry is the sum of the path
labels with the given endpoints and types passing this cut.
Lemma~\ref{local:paths}
applies, with the transport along the actual path. Intermediate
indices in a fixed product stay within the sum of the path ranges
and endpoint shifts. The row selectors $m_p,m'_q$ test just the
candidate plaquettes within a fixed multiple of the corresponding
$\log(2/t)$ or $\log(2/t')$ in native units, by the bounded chord
and the exponentially increasing threshold
\cite[pp.~45, 111]{I}. Keep the candidates even where a branch sets
the selector to one. Chords are unchanged by inversion and
conjugation. The curvature projection, clamping, transported vectors
$v^0,v,z$, all six rows of (10.9) and the factors of (10.10) therefore
transform with their oriented stencils.

The tree mask is given by the tag. A non-tree link is frozen if a
projected endpoint is within $10r$ of a seed, with the other non-tree
links active. These tests are preserved by Lemma~\ref{local:cover}.
The cutoff of the frozen logarithm in \cite[eq.~(10.16)]{I} is radial,
so \eqref{local:reversal} applies. The derivatives in (10.15) are
derivatives of local functions on the indicated stencils. The
potential link set of a row, hence the test that it meets an active
link, is transported before its numerical evaluation. Thus the selected
affine map, written $L_{\rm aff} a+f$, transforms orthogonally on both
the link and row spaces. Its Gram matrix $A$ and source $j$ are
formed by summing the rows reading the indices in question over all
channels, with identity completion on inactive links for $A$. These
are corresponding sums, including the active projections.

\paragraph{Windows and residuals.}
The indices $O_i$ are whole color blocks of links within $r/20$ in
coarse units of the midpoint of $i$, measured between true midpoints.
This is a metric test including under reversal. With the compression
of $A$ including its crossing-row contributions, put
\begin{align*}
  (\widetilde R_u)_{ji}
    &=\1_{\{j\in O_i\}}[(A|_{O_i}+uI)^{-1}]_{ji},
       & E_u&=(A+uI)\widetilde R_u-I,\\
  C&=(\widetilde R_0+\widetilde R_0^*)/2,
       & E&=AC-I,\\
  \bar a&=-\widetilde R_0^*j,
       & j_{\rm res}&=-g^{-1}(A\bar a+j).
\end{align*}
Here $E$ without a label index denotes a matrix error.
These formulas and $[\log(A|_{O_i})]_{ii}$ use finite matrices
with the same changes of basis, by
\cite[eqs.~(10.18), (10.19), (10.24)]{I}. The same reasoning applies
to $L_{\rm aff}\bar a+f$ and to the flat construction $A^\flat$ with
$V=1$, no seeds and the same trees, using the flat changes of basis
there. The entry ranges $r/100$, window radii $r/20$ and geometry
tests through $11r$ in \cite[pp.~124, 139--140]{I} put all these
dependencies within $20r$ of the relevant positions. A flag used
inside this calculation includes its actual plaquette links.
Neither the full inverse precision nor the infinite-range linear
predictor used in estimates enters a label by this construction.

\subsection{Factors before integration}\label{local:factors}

We check the list in \cite[Section~11.1, especially p.~145]{I}.
Supports here are integration supports. A formula with several
possible branches retains all the data used to decide between them.

\paragraph{Required products and incoming forced factors.}
Join typed seeds by overlap of their $500r$ halos. A component carries
one required product on the union of these halos. It contains the
rows of (10.9) with their selected affine subtractions, residual
rows and paired local logarithms through $200r$, the frozen-link
normalizations and the likelihoods with the $r$ location test,
partition factors and eligible $q_x$ of (11.1) through $300r$, and
broad charts and Haar ratios through $304r$. The further numerical
and decision ranges fit because $304r+8r+30r<500r$
\cite[pp.~137--138]{I}. Membership, even at the boundary, is a
distance test. Record each tested $q$ site, including those suppressed
by a selected $K$ support. Such a support necessarily intersects the
product at the query.

The factor for a selected $K_\alpha$ is its value times the hard
protectors on all regular inputs, including predicate inputs.
Keep $X_\alpha$ for the incoming disjointness rule. Its integration
support contains $\pi(X_\alpha^+)$, so if this support is in the
chart, $X_\alpha^+\subset\pi^{-1}B_1$. Thus the input correspondence
applies, both to the factor and to every eligibility decision it
can change.

\paragraph{Chains.}
Use the ordered block lists of \cite[Proposition~10.7, eq.~(11.4)]{I}
for the determinant chains, the linear term and the ordered quadratic
ratios. Keep the $A$ and $A^\flat$ chains separate. Each coefficient
is made from $\widetilde R_u,E_u,E,A,j_{\rm res}$ at the listed
positions, with the indicated integral in $u$ for the determinant.
Contract the entire color product in a trace or with its $Z$ endpoints.
Individual color entries need not transform by permutation. The
orthogonal maps cancel between consecutive factors and at the
contraction. Include the $20r$ neighborhood of every position and
endpoint, even when an index repeats or the flat formula needs less
data. This proves correspondence of the coefficient and of its
exponential minus one for any chain length.

\paragraph{Defaults and rare events.}
Outside the required products take the chart, plaquette and noise
defaults and the eligible $q_x$, each minus one. For hard evaluations
include the product of hard protectors on the full list of regular
inputs. The difference $\chi_{{\rm chart},e}-1$ itself is defined on
the whole Lie algebra and has no such protector. For each vanishing
factor $h_0$ to which the rare-event split of \cite[pp.~141--142]{I}
applies, take its full list $I_{h_0}$ of numerical and test arguments.
Write $\chi_i=\chi_{{\rm rare},i}(Z_i)$ and set
\[
    \theta_i=\underset{\sigma}{\operatorname{avg}}\,
         (1-\chi_i)\prod_{j\prec_\sigma i}\chi_j,
    \qquad
    \sum_{i\in I_{h_0}}\theta_i=1-\prod_{i\in I_{h_0}}\chi_i .
\]
The average is over all orders. The identity telescopes in each order
and the joint plateau is inside the zero region of $h_0$. The
alternatives $h_0\theta_i$ thus sum to $h_0$. There is one alternative
per argument. It requires the same large $|Z_i|$ event in every
order. This choice commutes with every permutation of the argument
list regardless of its size.

\paragraph{Curvature terms and base tails.}
The input $C_2,C_3,C_4$ arrays and base terms consist of plaquettes
joined by paths with the lifted types and coefficients. A base tail
has a pair of paths, at least one past $R_d$, with the signs of the
fine and output differences in \cite[eq.~(10.9), pp.~115, 140]{I}.
Keep their actual $m_p$ or $m'_q$ tests. Lemma~\ref{local:paths}
handles these connected paths including arbitrary winding. Adding
the selection stencils preserves correspondence by
Lemma~\ref{local:cover}. Use the actual raw exponential minus one
with its coefficient, indicator or selector, and hard protection as
in \cite[p.~140]{I}. A term in $V$ alone needs no fine protector.

\paragraph{Incoming regular factors.}
The remoteness test avoids seeds and freezing decisions within
$600r$ of the projected arguments and stencils, using $\pi(X_i^+)$.
For fine cover number $d\le L^{1/3}$ also impose it on the whole
ball about $\pi o_i$ of radius $Cr(1+d/L)$ containing the paths
and stencils of the sharp estimate. Keep the queried region on
success or failure. Lemma~\ref{local:cover} on both scales shows
that the decision agrees. On failure use the raw factor. On success
use the exclusive principal and companion alternatives of
\cite[eqs.~(11.6)--(11.7)]{I}, with the interior profile on all
regular non-tree arguments including the fine predicate reads.
The companion is the raw factor minus the principal one and undergoes
the indicated rare-event split. The raw indicator and the guard
of the principal term ensure that $E_i$ is evaluated only on its
good set. The inclusion of $\pi(X_i^+)$ permits the input comparison
as for $K$. No single lifted hull for the whole input is used at
$d>L^{1/3}$.

\paragraph{Short analytic factors.}
The remaining rows with their affine subtractions, the residual
squares of (11.2), the paired logarithms of (11.4) outside the
$200r$ region and the regular Haar terms outside the $304r$ region
use the analytic branches of \cite[pp.~142--144]{I}. A short
curvature term requires every path length at most $R_d$ and the
$600r$ avoidance test on its entire numerical hull of radius $C_J r$.
Failure uses the raw term with its failed test. Keep distinct the
numerical hull of the analytic formula and the integration support
containing the tags, variables, selection tests, covariance dependencies
and classification halos through the further $620r$. A short
integration support still fits in a lifted box of radius $C_J r$,
after a fixed change of constant.

On a numerical hull use axial paths from a center $c$ in order
$\sigma$, extending the coarse gauge rotation constantly through each
fine block. Use the minimizing predictor, good selectors, unclipped
rows and the indicated analytic subtractions there. A short curvature
indicator may be set to one in this formula. Every site it tested
stays in the support. These replacements agree with the original
expressions when all defaults and charts are intact. Keep the full
paired color trace, transforming its two logarithms in their respective
actual and flat bases.

There is a further orientation convention for the Taylor expansion.
For each $(c,\sigma)$ use the full channel $h$ of the term to orient
\emph{all} fine increments and coarse link logarithms of the axial
hull. Equivalently pull the entire oriented construction back to
the reference directions by $h^{-1}$, with the center, gauge paths
and stencils. Take homogeneous parts in those variables. Only after
grading, evaluate the pieces in the stored variables. Indeed on a
crossing with copied logarithm $b_e$, the reversal
\[
       a_e\longmapsto -\Ad(\exp(-b_e))a_e
                =-a_e+[b_e,a_e]+\cdots
\]
mixes degrees in stored coordinates. With our convention the argument
lists for $h$ and $h'h$ agree in their frames after transport by $h'$.
A further common color rotation preserves homogeneous degree. Thus
each evaluated grade corresponds. For an unchanneled germ with mixed
arguments use an additional uniform average of these frame choices
inside its exponent. Pure coarse logarithms change by signed
permutation, including the rebase on reversal. This suffices for
the residual squares and paired logarithms, which depend only on
coarse variables for fixed regular geometry and tags. For the Haar
germ evenness and adjoint invariance suffice degree by degree.

More explicitly, let $\lambda$ run over the preceding choices
within one physical label $\gamma$, including any auxiliary frame.
Let $H^\lambda_{\gamma,i}$ denote the analytic parts grouped as
on \cite[p.~150]{I}, with negative-log sign and all coupling weights.
Classical cubics and quartics have grades one and two. Unscaled
quadratics have grade two. The higher remainders and the classical
quadratic cut mismatch have grade three. If $D^\lambda$ denotes the
map to the oriented axial arguments and $\chi^\lambda$ is the
product of outer profiles on those arguments, set
\begin{align}
 T_{i,\gamma}&=\underset{\lambda}{\operatorname{avg}}\,
       \chi^\lambda\,(H^\lambda_{\gamma,i}\circ D^\lambda),
             \qquad 1\le i\le 3, \label{local:gradesdef}\\
 h_\gamma(\zeta)&=\exp\left(-\sum_{i=1}^3\zeta^i T_{i,\gamma}\right)-1 .
             \label{local:mayer}
\end{align}
All parts including the remainder use the very same profile for
that choice. The protected product extends by zero inside the chart
boundary. The average is taken before forming the single Mayer
factor \eqref{local:mayer}. At $\zeta=1$ each summand of the averaged
exponent agrees with the intended exponent on the intact sector.
Under a chart the centers, orders and frames are permuted with
their weights, proving the assertion also for the graded factor.

\subsection{Integration, the logarithm and exclusions}\label{local:components}

Take connected components of the overlap graph of the selected
integration supports as in \cite[Section~11.2]{I}. A component
$\mathcal{A}$ keeps complete seed products, original $K$ labels and
optional factors with their indices and alternatives. Impose the
original disjointness and seed incidence of the $K$ labels, join
every pair of seed lists required by the $500r$ rule, forbid a
second occurrence of an optional factor and require consistent
bindings of every shared variable. Recompute the assignments,
eligibility and branches from the retained choices. Any selected
seed component or $K$ which changes an answer meets the component
at a recorded query. Thus all these conditions are preserved under
the chart and need no outside choice.

Let $X$ be the union support and $D$ the recorded output flags.
With $I$ the set of physical Gaussian coordinates read, the
coefficient is
\begin{equation}\label{local:marginal}
 \1_{\{\operatorname{Bad}(V)\cap X=D\}}
 \int \dd\vartheta\int\dd U_F
 \int\prod_{\lambda\in\mathcal{A}} f_\lambda\,
           \mathcal{N}(0,C[I,I])(\dd Z).
\end{equation}
Here $f_\lambda$ includes the internal tests and the likelihoods
where called for, and one integrates just the tags and frozen
variables used. A repeated coordinate uses one variable. Each
entry of $C[I,I]$ is determined by the endpoint neighborhoods
already retained. A completion outside them cannot change it.
Disjoint supports use disjoint tags and frozen variables and have
zero cross covariance by the window range. These facts justify
the very same marginal for any compatible exterior. Transporting
all variables in \eqref{local:marginal} proves the assertion for
the regular coefficient $u_{\mathcal{A}}$ when $D=\varnothing$
and the flagged coefficient $d_{\mathcal{A}}$ otherwise.

A logarithm cluster $\kappa$ is a connected multiset of regular
components. Its coefficient $c_\kappa$ in \cite[eq.~(12.14)]{I}
is their product times a number determined by the intersection
graph and multiplicities. For a disjoint set of original flagged
components the omitted clusters in the logarithm meet at least
one such component. A connected collection of these components
and a multiset of the omitted clusters has coefficient
\[
       \prod_{\mathcal{A}}d_{\mathcal{A}}
           \prod_\kappa\frac{(-c_\kappa)^{m_\kappa}}{m_\kappa!}
\]
with the retained exclusions and the predicate that the actual
flags in the union equal the union of the recorded flags. A cluster
meeting several members occurs once per copy. All indices,
overlaps and factorials are transported, proving correspondence
for these two operations.

We use the indicator identities of \cite[p.~160]{I} at each change
of support below. Write $I_X=\1_{G_X}$. Moving $F$ from $I_X$ to
$I_Y$ or moving the constant $F(1)$ from $I_X$ to the scalar produces,
respectively, the optional factors
\begin{equation}\label{local:attachments}
          e^{-(I_X-I_Y)F}-1,\qquad e^{(1-I_X)F(1)}-1 .
\end{equation}
Keep $X\cup Y$ for the first factor, $X$ for the second and all
previous predicates. In the first move $Y\supset X$ unless the
function is defined and bounded on either good domain. In particular
one can pass through the union for an alignment in both directions.
Each nonzero correction detects an actual flag in its support, so
it joins a collection containing the original flagged component
covering that flag. Merging by overlaps retains the earlier
eligibility conditions. Formula \eqref{local:attachments} proves
covariance of these attachments as soon as the old and new
indicators and the moved term correspond.

\subsection{The terms through second order}\label{local:grades}

Clusters containing an incoming $E$ already correspond. For the
singleton principal factor separate the linear term
\cite[eq.~(13.4)]{I}
\[
   I_{X'_i}\int\dd\vartheta_{\rm tree}
       \int\chi_{{\rm int},i}(Z)\,
              E_i\bigl(U(\bar a+gZ)\bigr)\,
                   \mathcal{N}(0,C[I_i,I_i])(\dd Z).
\]
Here $X'_i$ includes the whole remoteness decision. The arguments
for \eqref{local:marginal} apply with no local seed. Its distinguished
anchor $\pi o_i$ transforms exactly, and the remaining difference
keeps the singleton support.

In the absence of incoming $E$, use \eqref{local:mayer} and multiply
each regular component containing an exceptional factor by $\zeta^3$
once, retaining all internal gradings \cite[p.~167]{I}. Exceptional
factors here include required products, the large-event and long-path
terms, chains and Gaussian ratios. In particular an incoming $K$
requires a seed product. The cluster function $c_\kappa(\zeta)$
corresponds for every $\zeta$ in its disk of definition. Therefore
its Taylor coefficients and the remainder after the first two
orders at $\zeta=1$ correspond on the original union support.

Only short analytic factors enter the first two orders. With the
negative-log sign their contributions are the singletons and
ordered overlapping pairs
\begin{align*}
 S_\gamma&=\E T_{1,\gamma}+\E T_{2,\gamma},\\
 P_{\gamma\eta}&=-\tfrac12\Cov(T_{1,\gamma},T_{1,\eta}).
\end{align*}
Use the no-seed Gaussian law and the actual shared tree tags.
Covariance is bilinear. The singleton retains its indicator and
the pair that of its entire union. Indeed a distinct overlapping
pair gives a joint moment in one integral, even for overlap only
of query sets, and a product of expectations in the second logarithm
term. Disjoint pairs factor. For $\gamma=\eta$, the coefficient in
\eqref{local:mayer} is $-T_{2,\gamma}+T_{1,\gamma}^2/2$.
Thus one squares the \emph{averaged} grade one, including cross
terms between choices within this label. Self-overlap in the
logarithm supplies the product of the means. This is precisely
\cite[eq.~(14.3)]{I}.

Remove the outer profiles only in these polynomial moments, keeping
the differences of the profiled and unprofiled contributions with
their indicators and supports. For fixed $V$ and tags, a fine
argument in a specified frame has the form $D_i(\bar a+gZ)$.
Here $D_i$ includes selection, the axial rotation and every link
reversal of that occurrence. In Wick's formula the mean and a
pairing are respectively
\begin{equation}\label{local:wick}
             D_i\bar a,\qquad g^2D_i C D_j^{\,t}.
\end{equation}
In a joint moment $i,j$ may have different centers, orders and
frames. The two transformations in \eqref{local:wick} are the
actual ones for that pair. For the product of expectations contract
each factor separately. All the data in either calculation are
retained by the union. In particular, removing a profile preserves
correspondence at each power of the coupling.

If the explicit power is $\beta^q$ and the degree is $\nu$, the
possibilities $(q,\nu)$ are $(1,3),(1,4),(0,2),(2,6)$.
After $j$ pairings the power is $\beta^s$ with $s=q-j$ in
$\{-1,0,1,2\}$. The remaining valuation in coarse logarithms is
at least $\nu-2j$, since every mean and coarse logarithm vanishes
at the trivial field. This leaves $\nu-2j-2s=\nu-2q\ge1$.
Color invariance eliminates a linear scalar term.

For a coefficient $f$ of $\beta^s$ use a common axial chart as in
\cite[p.~169]{I}. Average over the centers of the first label
and over orders. For each center $c$ enlarge the indicator to a
ball $Y_c$ of fixed radius $C_Jr$ containing the union, using
\eqref{local:attachments} on the old good set. Compute the moments
in their original frames before this change. Whole color
contractions and the common gauge transformation of the Gaussian
data imply scalar gauge invariance of $f$. If $B^{c,\sigma}(V)$
are the axial logarithms on $Y_c$ and $f_m$ is degree $m$ in
$B\mapsto f(e^B)$, retain
\[
        \sum_{m=0}^{n_s} f_m(B^{c,\sigma}(V)),
                 \qquad n_s=2+2s .
\]
Keep the signed remainder, with the same indicator for this
choice, before summing the weighted copies. The chart transports
$c,\sigma$ and signed coarse logarithms, so both terms correspond.
For $s=-1$ the retained part is just $\beta^{-1}f(1)$ with
its indicator. Keep this order-$g^2$ constant separate until
the scalar move \eqref{local:attachments}. It has zero Hessian.

\subsection{Ordinary jets and prescribed terms}\label{local:jets}

There are two Taylor operations in the preceding construction. We
record precisely how the degrees they retain enter the estimate on
the reference cube.

\begin{lemma}\label{local:raw}
For the profile-removed prescription the sum of the first two
grades has the ordinary link jets of the full classical germ
through degree four, up to contributions from its quadratic cut
mismatch. The unscaled prescription has the exact ordinary jets
through degree two. The error from the mismatch obeys the same
exponential estimate, including the single-tag difference, as in
\cite[eqs.~(14.10)--(14.11), pp.~176--178]{I}, given the cut
coefficient estimates there. The common chart preserves ordinary
jets through its stated cutoff.
\end{lemma}
\begin{proof}
Use raw coordinates $x=(a,B)$ with $V=e^B$, or $B$ alone for a
coarse germ, and omit hard indicators near the identity. Divide
out the explicit coupling. Let $H(x)$ be one complete scalar and
$H^\lambda(y)$ its expression in the chosen oriented frame. Let
$G(x)$ include the axial adjustment and the change of orientation
to that frame. Then
\[
                 H^\lambda(G(x))=H(x),\qquad G(0)=0 .
\]
This follows from the transformation of the whole oriented row,
including its affine part and paths. In a paired logarithm the
identity uses a full diagonal block trace in each of the two
bases. The identity holds also for a residual row since the mean
transforms with the window matrices. These are identities of
analytic germs for each fixed tag configuration.

Write $G_j$ for homogeneous degree $j$ and $[\,\cdot\,]_j$ for
ordinary degree in $x$. The classical scalar has zero constant
and linear terms. For $m=3,4$ the comparison is
\[
  [(H^\lambda_3+H^\lambda_4)\circ G]_m
       =H_m-[H^\lambda_2\circ G]_m .
\]
In particular the left side at degree four is
\[
     H^\lambda_4(G_1)+
        \mathrm{d} H^\lambda_3(G_1)[G_2] .
\]
This includes the effects of reversal and of both gauge paths.
The degree-two omission is itself the mismatch. At unscaled
valuation two one gets $H^\lambda_2(G_1)=H_2$ directly.
In the formal substitution \cite[eq.~(14.13)]{I} all fine and
coarse arguments start in degree one. The single expectations
therefore use the combined cubic and quartic comparison. For the
covariance only the leading cubic in each slot contributes through
second order in the formal parameter. This argument applies
separately to each summand of \eqref{local:gradesdef}.

For clarity, the estimate used for $H^\lambda_2$ is the cut-row
bound of \cite[pp.~150--151, 174--177]{I}. It includes the cut
residual square, since the uncut linear residual vanishes by
(10.28). The coefficient norms use the exponential of the length
of a connecting tree through the indices, with one index fixed.
The tag norm sums the difference under changing the tree at one
site $v$, including $v$ in this tree. In both norms the mismatch
has bound $C_L(1+r+\Upsilon)^C e^{-c_L r}$ with the available
rate and power. At fixed order, composing it with $G$ adds only
polynomially many positions and coefficients per hull, including
the possible placement of its center. The number of added paths
in a derivative is bounded and their total length is at most
$C'_L r$. Reducing the weight rate to $c$ with
$cC'_L<c_L/2$ absorbs the extra $e^{c C'_L r}$. The axial paths,
orientation and hull are chosen independently of the tree tags.
For a single-tag difference expand the difference of the product.
If it hits the old coefficient use its tag bound. If it hits
the embedding in active coordinates, the changed block touches
a position used by the composition. Fixing that position costs
only the same polynomial count and connects $v$ within the same
length allowance. This proves the estimate also in the tag norm.
The finite averages preserve both bounds.

Finally $f(V)=f(\exp B^{c,\sigma}(V))$ and
$B^{c,\sigma}(1)=0$. The common-chart Taylor remainder thus has
ordinary order at least $n_s+1$ for every choice.
\end{proof}

Use the full prescribed expression of \cite[eq.~(14.4)]{I},
including $\alpha A'_{\rm base}$ on its term indicators. Its
unmasked atoms and the prescribed $C_2,C_3,C_4$ paths are connected
families on the cover. Their array coefficients and $\alpha$ are
common data, fixed by the matching prescription of
\cite[pp.~42--43, 179--180]{I}. Apply Lemma~\ref{local:paths}
and cut each path separately at the stated native length $C_L r$,
including both paths of a row pair. Since the full prescription is
kept, compensate the tails with a minus sign on their literal good
sets. For the short part use the same common-chart procedure, with
the signed indicator corrections and the negative Taylor remainder.

For $s=0,1,2$ write $\mathcal{F}_s$ for the family at power $\beta^s$
of the retained moment polynomials minus the short prescribed
polynomials, stripping off $\beta^s$. Its degrees begin at
$j_s=\max(2,2s+1)$ and run through $n_s$. Every support lies in a
box of radius $C_L r$. These coefficients are independent of the
incoming $E,K$ activities and the kinetic reset. To form the
translation-summed ordinary jet at one relative displacement, fix
its last link. Every contributing placement then lies in a fixed
enlargement of this box. A translation chart to the cube identifies
the entire sum, including colors, orientations and paths. Thus
the ordinary coefficient arrays of \cite[Lemma~14.1]{I} are
identical to those of the cube. The estimate (14.5) transfers
as an estimate on the summed array, without any estimate of that
size on separate placements.

\subsection{Conversion to curvature}\label{local:conversion}

We now track the placement sum in \cite[Section~15]{I}. Use $m$ for
the current curvature degree. Choose on the cover the exchanges,
canonical paths, null decomposition and cube operations of the whole
conversion. For each $h\in B_4$ perform its transformed conversion
on the same full family $\mathcal{F}_s$. Average the complete
identities, including all remainders and attachments. The linear lift
of a potential tensor will be the same equivariant lift in all
channels.

\paragraph{Paths and roots.}
An axial link with its two gauge paths is a loop at the center.
Sort the steps of a path into coordinate order, erasing inverse
pairs. An adjacent exchange inserts a plaquette transported along
the preceding path. For two paths of length $O_L(r)$ with the
same lifted endpoints this expresses their ratio as a product of
$O_L(r^2)$ transported plaquettes in a box of radius $C_Lr$. The
local inverse of $k$, whose linearization is the identity, thus
expresses the axial logarithms in transported curvatures
\[
           K(p,\delta_p)=\Ad(W(\delta_p))\,k(V_p)
\]
as in \cite[eq.~(15.1)]{I}. Each logarithm starts in positive degree.
Expand through $n_s$, keeping the analytic remainder on the enlarged
good set and retaining the indicator correction.

At degree $m=j_s,\ldots,n_s$ polarize first by all $m!$ permutations
with equal weight, carrying the oriented plaquette, path and color
with each argument. Return to positive orientations with the wedge
sign and change of base point. Now root at the initial site $x$
of the last plaquette, translating the old indicator and all
dependencies as well. By color invariance transport all arguments
to $x$. Replace each path by the canonical path from $x$. The
exchange identity changes a transported curvature only in degree
at least two, so the differences have degree at least $m+1$.
Align all leading terms to a common box $Q_x$ of radius $C_L r$
covering the old supports, new paths and the range of the Laurent
operations below. Use \eqref{local:attachments} at every change.
Polarizing before rooting ensures that the correct translated
predicate belongs to each permutation.

\paragraph{Translation coefficients.}
At fixed $x$ and relative positions $a=(a_1,\ldots,a_{m-1},0)$
sum the leading coefficients, including all types, to give $T_a$.
All summands now have the same indicator and canonical arguments.
Use the Laurent notation of \cite[eq.~(15.3)]{I}
\[
    T(z)=\sum_a T_a\prod_{j<m}z_j^{a_j},
             \qquad z_m=(z_1\cdots z_{m-1})^{-1}
\]
componentwise. Polarization gives symmetry with the last momentum
dependent, since translating all positions by the same vector
does not change their monomial. The placements contributing at
$x$ are in a fixed ball about $x$. Translations show independence
of $x$, and the translation chart to the same ball on any other
torus gives exactly the same $T_a$ in this channel. In particular
no coefficient requires sampling a different momentum mesh.

Let $i_j$ contract the $j$th dual exterior argument by $z_j-1$.
The linearization at a face is the additive curl and transport
does not affect it. Thus $J=(\prod_j i_j)T$ is the ordinary
degree-$m$ translation coefficient still to be converted. In
the first degree it is the full such jet of $\mathcal{F}_s$. In
later degrees the higher jets of the previously separated terms
must be subtracted. All indicators equal one near the trivial
field and all discarded Taylor remainders have order above $n_s$.

Use the real linear simultaneous lift $\mathscr{L}$ of
\cite[Section~8.5.1, pp.~62--65]{I}, averaged over signed
permutations and over permutations of the arguments with their
constrained Laurent action. Set $T^0=\mathscr{L}(J)$. The lift
applies since $i_j J=0$ in every slot and for $m=2$ the two
contractions give second-order vanishing at identity momentum.
We have
\begin{equation}\label{local:null}
    \left(\prod_j i_j\right)(T-T^0)=0,\qquad
           T-T^0=\sum_{j=1}^m i_j T_j .
\end{equation}
The second equality uses the linear null decomposition of the
same section, with degree three in argument $j$ of $T_j$ and two
elsewhere. For $m\ge3$ the first equality suffices. The extra
condition for two arguments deserves a check in each channel.

\begin{lemma}\label{local:fourform}
For $m=2$ one has $(T-T^0)(1)=0$ in every conversion channel.
\end{lemma}
\begin{proof}
Only $s=0$ has $m=2$, both its first and last degree. For
$B=T-T^0$ the quadratic term of $i_1 i_2 B=0$ at identity momentum
gives $\sum_{i,k}v_i v_k B(1)_{ij,kl}=0$ for all $v$, at fixed
color indices. Polarization makes the first and third indices
alternating. Together with alternation in the two pairs this
makes $B(1)$ a four-form \cite[p.~63]{I}.

Insert two affine link fields with constant curls $\omega,\omega'$
on the lifted hull. At quadratic order all the path exchanges and
the change of root are exact, and the first variation at every
plaquette is the corresponding component of the same constant
curl. Consequently $T(1)(\omega,\omega')$ is half the sum of the
affine Hessians of the original $\mathcal{F}_0$ terms at a fixed
center, using the center weights. Indeed translating an occurrence
to put its last plaquette at $x$ is a bijection from occurrences
at a fixed original center, separately for each polarized offset.
Translation leaves the constant curls unchanged. The sum is
independent of the conversion channel and invariant under the box
maps fixing the center. Likewise $J$ is the ordinary quadratic jet
of the full family and is covariant under these maps. Equivariance
of $\mathscr{L}$ gives invariance of $T^0(1)$, since the base-point
monomials at identity momentum are one. Thus $B(1)$ is invariant
under a reflection, which acts by $-1$ on four-forms in dimension
four. This proves the claim.
\end{proof}

\paragraph{Increasing the degree.}
Keep $T^0$ with its paths as regular labels. In the null part of
\eqref{local:null}, a factor $z_{j,\nu}-1$ for $j<m$ gives the
difference of argument $j$ at $x+a_j+e_\nu$ and $x+a_j$. For
$j=m$ the monomial $z_{m,\nu}$ shifts every other relative position
by $-e_\nu$. Change the root to $y=x-e_\nu$ in the sum over all
$x$. This is a bijection of any torus. Now the first $m-1$ arguments
agree with the unshifted term at $y$, and the last is at $y+e_\nu$.
Its indicator is still that of $Q_{y+e_\nu}$. Move both indicators
to a box about $y$ containing the two old boxes and the new paths,
keeping both differences. Transport to the common base and use the
single extra edge for the shifted plaquette. All further path
differences raise the degree.

The alternating differences supplied by $i_jT_j$ now give
the covariant curl of $k$, as in \cite[eq.~(15.4)]{I}.
The two orders of elementary exchanges from path $123$ to $321$
give equal products of three transported plaquettes by (15.5).
Substitute $k^{-1}$ on these six arguments and take the logarithm
of one product times the inverse of the other. It vanishes on
actual fields and its linear term is this alternating difference.
The difference therefore equals the negative higher terms and
has curvature degree at least two. The whole monomial now has
degree at least $m+1$.

Iterate, keeping every remainder above $n_s$. The Laurent operations
enlarge range by a fixed factor plus a fixed shift and the number
of degrees is bounded. All reads and displacements thus remain in
balls of radius $C_Lr$ after one final choice of the constant.
This justifies inductively the comparison at fixed $x$ at every
degree. A general box map carries the conversion in channel $h$ to
that in channel $h'h$, and the average transports all its regular
terms and attachments. Time maps allow the same comparison on each
local ball by translation. Even when one of the balls extends past
the boundary of the particular chart, the placement sums used as
numbers are independently identical by the comparison of whole
balls. Their computation uses no input $E$ or $K$ labels.

\subsection{The reset and proof of correspondence}\label{local:reset}

Collect in $F$ the linear term and remaining clusters with $E$,
the terms of order at least three in the auxiliary expansion,
the profile errors, Taylor remainders, degree-zero terms at
$s=-1$, negative prescribed tails, and the regular terms and
remainders of the conversion. Restore the coupling powers in all
these terms. Assign the anchors of Section~\ref{local:recipe}.
The order-$g^2$ constants count in $F$ for the scalar formula
\eqref{flow:scalar} and are separated from the remainder estimate
of \cite[eq.~(15.6)]{I}.

\begin{proof}[Proof of Theorem~\ref{local:theorem}]
The construction through Section~\ref{local:conversion} proves (i).
In particular every selected input activity used by an integral
has its $X^+$ in the fine chart whenever the resulting integration
support is in the output chart. The earlier uses of a $K$ selection
to change an eligibility decision were at recorded intersections.
All comparisons are on the actual good domains, so equality of
arbitrary continuations off them is unnecessary. The same argument
on one torus gives (C4) and (C5) for $F$ from those properties of
the input.

For each label move $F_i(1)$ to the scalar, retaining the second
factor of \eqref{local:attachments}. The chart fixes the trivial
field. For a nonwrapping label take the affine Hessian $B_i$ of
\cite[eq.~(15.7)]{I}, in the notation of
Proposition~\ref{flow:reset}. The steps above preserve gauge
invariance by the simultaneous change of integration variables,
the full color contractions and the based transports. In particular
the proposition applies to the regular family. Under $\phi$ the
affine fields are transported with their constant curls transformed
by $h$, so
\[
                  B_{\phi i}(h\omega,h\omega')=B_i(\omega,\omega').
\]
The nonwrapping decision uses $X_i$ and the actual paths, and is
preserved on corresponding labels by the metric comparison.

Specifically, let $\rho$ be the largest integer strictly below
$P/10$. At a fixed anchor $o$ use the box of radius $\rho+1$.
Its side has $2\rho+3\le P/4$ sites for $P\ge60$. Among the
corresponding labels with $X_i^+$ in this box and anchor $o$,
select those with $X_i$ in the ball of radius $\rho$. These are
exactly the nonwrapping labels at $o$. The extra layer includes
every final predicate read. Translating this box to any chosen
anchor of the second torus identifies all summands of
\eqref{flow:shift}. Absolute convergence now gives the same
$\varepsilon$ on both tori. Since $\alpha$ is common, so is
\begin{equation}\label{local:beta}
                       \beta'=\beta+\alpha+\varepsilon .
\end{equation}
This proves (ii).

We give the remaining comparison also for a single chart with the
shifts already equal. Write $\mathcal{C}(o)$ for the clover of
\cite[p.~187]{I}. Its $\mu\nu$ entry is the average over
$u,v=\pm1$ of $uv\,k(V_{u\mu,v\nu}(o))$, where the loop starts
at $o$ in the two indicated signed directions. Reversing an axis
changes the corresponding sign in the average and interchanging
axes inverts the based loop. This is precisely the two-form
action of $h$. It uses $\{o\}^+$, and its linearization on affine
fields is the constant curl. For each nonwrapping $i$ form
\[
 F_i-F_i(1)-\tfrac12
           B_i\bigl(\mathcal{C}(o_i),\mathcal{C}(o_i)\bigr)
\]
on $X_i\cup\{o_i\}^+$ with its indicator and the original anchor.
Keep all changes of indicator. Each clover is bounded already
under the old predicate because the anchor is tested. Thus we
may also align the extracted clovers to $\{o_i\}^+$, keeping the
union for the corrections. The normalized term has zero affine
Hessian when still nonwrapping. For a wrapping term retain
$F_i-F_i(1)$ on the original support. By \eqref{flow:shift} the
extracted clovers now give
$\varepsilon|\mathcal{C}(o)|^2/2$ on the common indicator at $o$.
The signed corrections still belong to the individual original
labels.

The next replacement is an identity of numbers on the cover.
An atom $a_\gamma$ of the unmasked output base is a direct
plaquette or a row with a pair of paths to its curvatures. Its
root is the channel's initial site. Compute its affine response
$B_\gamma$ from the lifted paths even if its image winds. At
quadratic order the transports multiply linear curvatures, so
only their flat values matter. The zero-momentum identity
\[
      c'_d I+\mathcal{L}'(0)^*\mathcal{L}'(0)=I
\]
with the channel average gives, for each root $o$,
\[
       \sum_{\gamma:o_\gamma=o}
             \tfrac12 B_\gamma(\mathcal{C}(o),\mathcal{C}(o))
                   =\tfrac12|\mathcal{C}(o)|^2
\]
as in \cite[pp.~187--188]{I}. Align these responses to their
atom indicators with the clover reads included, using
\eqref{local:attachments}. Retain as regular differences
\[
   \varepsilon\left(
       \tfrac12 B_\gamma(\mathcal{C}(o),\mathcal{C}(o))-a_\gamma
                \right).
\]
Their supports at this stage consist of $\{o\}^+$, the paths
and the plaquettes. Assign their result anchors on these supports.
Lemma~\ref{local:paths} applies even at winding lengths and the
constant-curl response is independent of the choice of affine
origin.

It remains to put the $(\alpha+\varepsilon)$ multiple of the
atoms on the actual clipped base of \eqref{flow:base}. Use the
prescribed indicator containing the vertices for a direct
plaquette, aligning it first if necessary. The discrepancy with
the clipped direct term is supported on its failed predicate.
For a row pair only now enlarge the base indicator by all
$m'_p$ tests, keeping the signed corrections on the unions.
On the enlarged support $Y$, $I_Y\le m'_p$ and the remaining
discrepancy uses $m'_p-I_Y$ with the actual row paths. This change
does not enlarge the earlier regular response difference. Both
discrepancies detect a flag and use corresponding stencils, hence
give corresponding attachments with the sign of the replacement
\cite[eq.~(15.10), p.~188]{I}. Finally change $\beta$ to $\beta'$
on the prescribed $C_3,C_4$ paths and keep the regular differences
with multiplier $\beta-\beta'$ on the same indicators. Assign
their anchors by the same copy rule.

The normalized terms and these new regular differences give $E'$.
The flagged collections with all attachments merged by the rule
of Section~\ref{local:components} give $K'$. This proves (iii),
using the same-torus charts for symmetry and $\phi_f$ of time
type for time correspondence. Neither the determinant in the
scalar of \cite[eq.~(11.3)]{I} nor the sum of constant values of
wrapping labels enters \eqref{local:beta} or any label.
\end{proof}

\section{One blocking step with unequal periods}\label{sec:step}

We prove the stability assertion used in Section~\ref{sec:flow}.
There are two uses of cubes. For local sums we compare with the actual
Wilson trajectory at the shortest time period. For fieldwise inequalities
we pull a configuration back to a larger cube.

\begin{theorem}\label{step:theorem}
Assume Hypothesis~\ref{hyp:input}. Fix the data before the choice of
$L$ as in \cite[Theorem~7.1]{I}, with the conventions of
Section~\ref{sec:local}. For $L$ sufficiently large and then
$\widehat g$ sufficiently small, let the output lattice be
\[
 \Lambda=(\Z/P\Z)^3\times\Z/H\Z,\qquad H\ge P\ge C_s r .
\]
The fine lattice $\Lambda^f$ has periods multiplied by $L$. Use a step
of the Wilson run with input coupling in its band. In comparing with
$Q=(\Z/P\Z)^4$, assume inductively that the fine inputs satisfy
\textup{(C1)--(C6)}, have the same coupling and arrays, and correspond
in every box chart. On $Q^f$ use the full input from the run at $T=n$,
with the full signed permutation symmetry on both families.

Then \textup{(M1)} holds, with $\sigma=1$, and the output comparison
with $Q$ persists. The output coupling is common to both runs.
Membership of this coupling in its next band is left to the tuning
argument. The thresholds depend only on the stage data and $L$.
\end{theorem}

The cube case itself needs only the hypotheses on the cube input,
with the comparison then given by its own symmetries. In particular,
the assertion can first be used on that run throughout the interval
on which the preceding steps stay in their bands. The input on $Q^f$
includes its own scalar and all winding labels. Removing these labels
could change the density. No completion of prescribed local data to an
arbitrary signed cube input is needed.

\subsection{Norms and choices on the reference cube}

For the step from level $m$ to $m-1$ write $g=\beta^{-1/2}$,
$\widehat g=\widehat\beta_m^{-1/2}$ and
$\widehat g'=\widehat\beta_{m-1}^{-1/2}$. Use $t,t'$ for the fine
and coarse thresholds and $M_f,r$ for the two covering radii. Put
$\varpi_* = t/g$, write $\varpi$ for the input threshold multiplier
and let $\pi$ project to the coarse root. Write $C_J$ for constants fixed
before $L$ and $C_L,c_L$ for constants allowed to depend on $L$.
The letter $p$ in estimates denotes one of finitely many fixed powers
of $C_L(1+r+\varpi+\Upsilon)$, as in \cite[(12.2)]{I}.
Thus $p=g^{-o(1)}$ under the delays of the construction. We distinguish
the input support exponent $a$ from the larger exponents $a_{\rm out}$
reserved in \cite[(12.1)]{I}. For each of these exponents $u$ we require
$Cu/L<a/2$, where $C$ is the projection constant below.

Write $\|F\|_{;x}$ for the unweighted good-domain norm with directions
bounded by $t'(1+\dist(e,x))^{P_d}$, through order $k$, with $P_d$
the direction power. A hit sum at $y$ includes all labels with
$y\in X$, an anchored sum only those rooted there. We use the fixed
good branch, including equality at the threshold. In particular
differentiation leaves the hard indicators fixed. The distinction
between constants $C_J$ and $C_L$ matters for the inherited linear
term and for every operation on its leading bound in the reset.

\begin{lemma}\label{step:copies}
For a term with support $X$, the copies $F/|X|$ at $x\in X$ preserve
the sum of the terms. If $b_F\ge\|F\|_{;x}$ for all $x\in X$, the
anchored majorant of the copies is bounded by the hit majorant of
the original family at the same exponent. From a bound at $o\in X$
one may take
\[
 b_F=\big(1+(2r+1)d_r(X)\big)^{kP_d}\|F\|_{;o}.
\]
\end{lemma}
\begin{proof}
The weights sum to one, and a copy at $x$ requires $x\in X$.
Transferring a direction from $x$ to $o$ costs at most
$(1+\dist(x,o))^{P_d}$ by the triangle inequality. Follow a chain
in the connected cover to bound the distance by $(2r+1)d_r(X)$.
\end{proof}

For later use we give the more precise path estimate. Let a
translation-invariant family on $\Z^4$ have root $o_\gamma$,
coefficient $c_\gamma$, total length $l_\gamma$ and
\[
 S=\sum_{o_\gamma=0}|c_\gamma|e^{c l_\gamma}<\infty.
\]
Its support lies within distance $h\le C_0r$ of the rooted paths.
For their period orbits on either torus, any fixed $m,u$ and
sufficiently large $r$,
\begin{equation}\label{step:paths}
 \sum_{\substack{y\in X_\gamma\\l_\gamma\ge D}}
 e^{u d_r(X_\gamma)}|c_\gamma|(1+l_\gamma)^m
 \le C(1+h)^4 S e^{-cD/4}.
\end{equation}
Indeed, an orbit hitting $y$ has a representative hitting a fixed
lift of $y$. A rooted shape has at most $(2l_\gamma+2h+1)^4$ such
translates. Cutting the paths at intervals $r$ and covering the
$h$-neighbourhood of each piece gives
$d_r\le C(C_0)(1+l_\gamma/r)$, also after projection. The exponential
absorbs the two polynomial costs and the cover weight. The same proof
on the fine lattice groups roots by their offsets modulo $L$ and
allows constants $C_L$. If the label is unboxed then
$2l_\gamma+2h+3>P/4$, whence $l_\gamma\ge P/9$ for $C_s$ large
enough, in coarse units.

For an atom of the reset the support consists of the paths, their
plaquettes and the clover stencil at the root. Thus $h=O(1)$ and
the change of derivative anchor costs at most
$(3+l_\gamma)^{kP_d}$. By the preassigned path width of the base
rows, \eqref{step:paths} and Lemma~\ref{step:copies} give the
anchored cost $C_J|\varepsilon|(t')^2$ of the response clover minus
the atom, including its multiplier $\varepsilon$. Each of the two
curls supplies one $t'$ also in normalized derivatives
\cite[p.~188]{I}. The selector $m'_p$ is dealt with only in the
subsequent correction to the clipped base. Including its entire
test region in the supports used to assign these copies would introduce
a growing cost in the leading estimate. The change of coupling on
the three- and four-curvature paths costs $C_L(t')^3$ by the same
argument once $|\beta'-\beta|\le C_L$.

For products and clusters the majorant of \cite[(12.9), \S12.2]{I}
already allows any result anchor. Each site is within $Cr$ times
the component size of such an anchor, and the same direction transfer
is made on the union for a product. Thus the hit bounds in (13.2)
and (14.2) there suffice without a second transfer. For local
expectations, covariances, profile errors, Taylor remainders and small
lift terms, a diameter $C_Lr$ costs only another $p$. For long tails
one uses the length exponential in \eqref{step:paths}. The exceptional
linear term of \cite[(13.4)]{I} keeps precisely the anchor $\pi o_i$.
Its auxiliary axial gauge in the estimate does not change the term.
The selected tree law obeys the same single-block bounds, and the
small-support hull about $\pi o_i$ has bounded cover number. The
input norm already sums any copies at their own anchors. The affine
condition holds for every affine pair independently of the root.
Consequently the estimate \cite[(13.13)]{I} retains its constant
before $L$.

For the reset, the constant-curl test at $x$ uses the affine field
$u_\mu(z)=\tfrac12\omega(z-x,e_\mu)$ on a nonwrapping lift.
The definition of the norm gives
\[
 |B_F|\le C_J(t')^{-2}\|F\|_{;x},\qquad
 \left\|\tfrac12 B_F(C(x),C(x))\right\|_{;x}
       \le C_J\|F\|_{;x}.
\]
Here $C(x)$ is the clover of \cite[\S15.1]{I}. Its stencil is good
when $x\in X$ and $G_X$ holds. Enlarging the support by that stencil
costs at most a fixed factor in the exponential. These observations
also apply to the linear term.

\subsection{Averages and the low orders}

The choices in Section~\ref{sec:local} must preserve the cube
estimates before we transport them. A short protected exponent is
averaged over admissible centres and axial orders before forming
the factor $e^{-T}-1$. Each version agrees with the prescribed
exponent on the intact sector, has the bounds of
\cite[(11.8), (12.3)]{I} and uses a convex lattice box containing
its axial paths. The two projected ends of a link are at distance at
most one. Taking their common hull and averaging therefore preserves
the bounds, with at most a fixed adjustment of the cover reserve.
The axial orders used here are independent of the integration tree
tags. Norm profiles are invariant under every link rotation.

For the list $I_h$ of a vanishing factor put
\[
 \theta_i=\operatorname{av}_{\sigma}
   (1-\chi_i)\prod_{j\ {\rm before}\ i\ {\rm in}\ \sigma}\chi_j .
\]
Then $0\le\theta_i\le1$, $\sum_i\theta_i=1-\prod_j\chi_j$, and
$\theta_i$ and its derivatives vanish off
$|Z_i|\ge c_L\varpi_*$. The order-$m$ derivative in direction $v$
costs at most $(C_m|I_h|\max|v|/\varpi_*)^m$, by the product rule
before averaging. There are only $|I_h|$ representatives. The
unprotected chart complement has absolute value at most one and
has the same large-coordinate requirement.
The chain majorants in \cite[Proposition~10.7]{I} are for ordered
blocks with colour fully contracted. The flat matrix is the
empty-seed, flat-field case of the selected precision estimate.
Keeping the two lists of determinant chains separate costs at most
a factor two on an exponentially small bound.

For clarity, an orientation change acting on fine logarithmic
increments can depend on the coarse field. We grade in the oriented
channel \emph{before} pulling back. A classical row keeps its cubic
and quartic in grades one and two. Its quadratic cut mismatch is
in grade three with the higher remainder. An unscaled row keeps its
quadratic in grade two. Keep each common outer profile until the
profile-removal estimate. In the second cumulant, if the protected
cubic is $\sum_i w_i T_i$, its pairing with $\sum_j v_j S_j$ is
\[
 \sum_{i,j}w_i v_j\,\Cov(T_i,S_j)
\]
in the shared Gaussian and tag law, including all distinct channel,
centre and order choices. Thus the average commutes with the linear
operations used to form a single jet, while the variance uses the
full bilinear expansion.

By Lemma~\ref{local:raw}, after removal of the profiles the raw
jets through degree four of each classical prescription and through
degree two of each unscaled prescription agree with those of the
complete germs up to the exponentially small mismatch of
\cite[\S\S14.2--14.3]{I}. In particular the quartic includes the
chain-rule term of the cubic. For a covariance only the leading
cubic is needed, so this comparison works in both slots, with the
same polynomial losses on the mismatch. The common chart recovers
the raw jets through the cutoff because its substitution fixes the
origin and the complete scalar is gauge invariant. The independent
block tags have the same law in every block. Consequently the summed
jet estimate \cite[Lemma~14.1]{I} applies on $Q$, with possibly
adjusted $C_L,c_L$.

The conversion of \cite[\S15]{I} is made in complete channels.
Each transformed construction has the same exchange counts, path
lengths and coefficient sums. For the leading Laurent tensor $T$,
the simultaneous lift $T^0$ of its potential jet is linear with
polynomial cost in the range, including the specified averages
\cite[\S8.5]{I}. The first such jet has the bound (14.5) there.
At each later degree subtract the higher jets of the small terms
already separated in that channel. They cost at most a fixed power
of $1+r$ times the previous exponential bound, since only finitely
many derivatives and insertion positions occur at each fixed order.
Thus $T^0$ stays exponentially small through the last degree.
The null decomposition of $T-T^0$ has polynomial cost, with the
two-argument obstruction excluded as in
Section~\ref{local:conversion}. The remainders and signed indicator
changes therefore retain respectively the $pg^3$ and $pg$ bounds
of \cite[(15.2), pp.~182--185]{I}. Averaging the complete identities
cannot increase these majorants.

\subsection{Fieldwise estimates on a covering cube}

\begin{lemma}\label{step:cover}
On $\Lambda$, at any $\beta$ in the input band, the conclusions of
\cite[Lemma~10.3, Corollary~10.4, Lemmas~10.5--10.6,
(10.20)--(10.23), Lemma~10.8(2),(3)]{I} hold under their respective
hypotheses, uniformly in the periods.
\end{lemma}
\begin{proof}
Take a common multiple $m$ of $P,H$ and let $q$ be the covering by
$(\Z/m\Z)^4$ and also its fine version with factor $L$. Denote the
deck group by $\mathcal{D}$ and its order by $d$. Lift the fields,
tags, shared samples, frozen values and the whole typed seed list
periodically. We apply the fieldwise statements on this cube with
these particular data and the given $\beta$. They require no Wilson
trajectory on the covering cube. In particular the precision estimates
allow formal fine and noise seeds.

Distances to a full inverse image agree with distances downstairs,
since $\dist(qx,qy)=\min_{\gamma\in\mathcal{D}}\dist(x,\gamma y)$.
This lifts selection, freezing, output flags and remoteness exactly.
The selectors use the prescribed locations in each channel, and the
transport along a lifted path agrees pointwise. All bounded test
patches used here embed for $P\ge C_s r$. Neighbouring seeds within
the component radius $20r$ can be lifted within that radius starting
at any lift of one of them. Thus the inverse image of a seed
component $A_0$ is a union of components $\widehat A_i$. Its
energy regions lift, and
\[
  \sum_i|\widehat A_i|=d|A_0|,\qquad
  \sum_i E_{\widehat A_i}=d E_{A_0}.
\]
The intact-sector hypotheses around $A_0$ hold on every such region,
also on the support of a differentiated partition. Summing the cube
inequality gives (10.11) downstairs. The same argument for the
annular subtraction, merging overlapping neighbourhoods first,
gives Corollary~10.4.

For a deck-invariant matrix use the quotient
$K(qi,qj)=\sum_{\gamma\in\mathcal{D}}\widehat K(i,\gamma j)$.
It intertwines pullback with the action of $\widehat K$, and
respects products, adjoints and invertible inverses. In particular
\[
 \sum_j e^{c\,\dist(qi,j)}\|K(qi,j)\|
 \le \sum_{\hat j} e^{c\,\dist(i,\hat j)}
                    \|\widehat K(i,\hat j)\|.
\]
This holds for columns too and for the projected distance $d_L$.
The selected row matrix and precision $A$ are quotients and the
source lifts. The principal window $O_i$ lifts to separate windows
of midpoint radius $r/20$, with no matrix entry between distinct
lifts since $A$ has range below $r/50$. A compression retains the
Gram contributions of rows crossing its boundary. Therefore the
window resolvents and all products in \cite[(10.18)--(10.19)]{I}
are quotients, including the covariance $C$, and $\bar a$ lifts.
The identity
\[
 \langle q^*f,\widehat K q^*f\rangle=d\langle f,Kf\rangle
\]
transfers both spectral bounds for $A,C$, then also for every
principal compression by zero extension.

For the normalized derivative bounds at $i$ choose the lift of
the origin nearest the chosen lift of $i$. All pulled-back directions
are admissible since distances downstairs can only decrease. The
normalizing weight at $i$ agrees exactly. For a weight at the opposite
endpoint make the choice there instead. This proves the derivative
and entry bounds as well. Finally the guard and sensitivity assertions
are pointwise on one stencil or coordinate. Lift its arguments and
$Z$, choosing the nearest lift of the fine anchor for the native
denominator in (10.30). Its projection is a lift of the coarse
origin, so all direction bounds still hold.
\end{proof}

A single short analytic row has the estimates of \cite[(12.3)]{I}
and the preceding Taylor bounds directly. Its $C_Jr$ hull embeds
and all data on the hull transport by Section~\ref{sec:local}.
Equivalently one can lift the data of the preceding lemma. This
uses only the short formulas and their local hypotheses, independently
of the convergence of any cluster sum.

\subsection{Summable majorants without a small support assumption}

We give the transfer of the estimates for arbitrary supports in
their order of use. In this subsection we invoke the derivations
in Hypothesis~\ref{hyp:input} at the indicated places. The checks
below specify the geometry, counting and analytic inputs to each.
All distances in a test are torus distances. A ball of radius $R$
has at most $(2R+1)^4$ sites even for $R>P$.

\paragraph{Chains and ratios.}
In \cite[Proposition~10.7, (10.24)--(10.26)]{I} an ordered list
of length $j$ has cover cost $O(1+j)$, by joining the entry
neighbourhoods along the list. A hit leaves at most
$C_L(1+(1+j)r)^4$ starting blocks. The intermediate-index sums
use the weighted entry estimates of Lemma~\ref{step:cover}, with
a fraction of the exponential decay left for summation and a
polynomial for the differentiated positions. Closing a trace only
restricts this positive sum, even when the trace winds. This gives
the exponentially small determinant hit and
\[
 \sup_y\sum_{\gamma:\,y\in X_\gamma}
       e^{u d_r(X_\gamma)}\sqrt{b_\gamma}
        \le p e^{-c_L r}
\]
for the ratio envelopes $b_\gamma$. For \cite[(10.27)]{I} take
one principal marginal $C_I$ on the distinct physical endpoints.
The diagonal matrix of the quadratic majorant has at each coordinate
a sum of $\sqrt{b_\gamma}$, counting a coincident pair twice.
This sum is small by the hit estimate. Conjugation by $C_I^{1/2}$
costs at most $C_L$ in operator norm, and the trace is bounded by
$C_L\sum_\gamma\sqrt{b_\gamma}$. Thus the Gaussian determinant
estimate gives the joint fourth moment bound, including its fixed
derivative versions. There is no independence assumption at
shared endpoints.

\paragraph{Required products.}
A required product is formed on a component of the overlapping
$500r$ seed neighbourhoods of \cite[\S11.1]{I}. It contains complete
energy components, and its partition and chart factors enforce
the hypotheses of Lemma~\ref{step:cover} wherever it is nonzero.
The channels in the energy estimate share the physical fields and
samples. For $m$ seeds the gain in the exponent is
$c_L\beta t^2 m=c_L\varpi_*^2m$. The annular error of
Corollary~10.4 there costs a vanishing fraction of this. The local
window, likelihood and frozen-link costs in the exponent are bounded by
$C_L(1+r)^4m(1+\log(1/g))$ by counting anchors. The remaining
reference squares enter with nonpositive sign. This gives
\cite[(11.5)]{I}, with a decreased $c_L$, including overlapping
neighbourhoods and the defaults retained in that product.

\paragraph{Projection and single factors.}
A connected fine cover by $d$ balls can be traversed along a
spanning tree of touching balls with total length $O(M_f d)$.
Cut the traversal at intervals $Lr$ in fine units, then project
each piece. The two radii are comparable in native units.
The projected balls and the extra fixed $r$-neighbourhoods are
covered by boundedly many balls per piece, also across a seam.
Include the one-time fine flag reads, window and tag queries, and
the common hull when $d\le L^{1/3}$. The latter costs boundedly many
balls. This gives \cite[(11.7)]{I},
\begin{equation}\label{step:project}
 d_r(X')\le C(1+d_{M_f}(X)/L).
\end{equation}
For an output hit the possible fine anchors or queried sites number
at most $C_L(1+r)^4(1+d)^4$. The unused $e^{-ad/2}$ from (12.1)
sums this count and the fixed powers of $d$ in derivatives and
representative choices. Thus the inherited $E,K$ factors have
respective hit bounds $p\delta,pw$. For $E$ this includes raw,
principal and companion variants, using the actual good predicate
in the raw term and the guard of Lemma~\ref{step:cover} for the
principal one. Short curvature terms have hit $pg$ by the short
bounds and the supplied path sums. For the long curvature and
base tails, \eqref{step:paths} applies with a fixed multiple of
$r$ for the neighbourhood, including every relevant selector test.
The lower length cutoff $c_Lr$ pays all powers of $\beta,\Upsilon$
as well as insertion and derivative counts. Together with the
chain estimates these are the factor bounds of \cite[p.~149]{I}.

\paragraph{Shared rare events.}
Take the set $Z_*$ of distinct coordinates required to be large
in a component. There are boundedly many background types using
any one coordinate at fixed $L$ since their numerical stencils
have fixed range. Group these choices at that coordinate with
their union of queries. Each $E$ companion using it remains a
separate occurrence with its own support, representative and
$E$ weight. Even when there is no background present the event
is charged just once. The group and all its users meet at that
coordinate. By the upper bound on the principal covariance,
exponential Markov applied to $\sum_{i\in Z_*}|Z_i|^2$ gives
\[
 \Pr\bigl\{|Z_i|\ge c_L\varpi_*\ \text{for all }i\in Z_*\bigr\}
 \le C_L^{|Z_*|} e^{-c'_L\varpi_*^2|Z_*|}.
\]
The fixed multiplicities and the $C_L(1+r)^4$ possible positions
per hit are absorbed by decreasing the rate. In \cite[(12.4)--(12.5)]{I}
the ratio product and this event take fourth roots and the remaining
polynomial takes its second moment, all in the same Gaussian law.
The other factors use their pointwise bounds.

\paragraph{One integrated component.}
Use \cite[(12.6)--(12.9)]{I} on the actual coordinates $I_\Gamma$
of the product. If any hard fine argument uses a regular link,
hold its $U$ value throughout the product, including in smooth
factors. Each such link has a compact injective-chart protector.
Let $J_\Gamma$ be the set of those links, $d_G=\dim G$, $j$ the
Haar coordinate density and $p_V$ the marginal Gaussian density.
The new density on the held Haar and remaining Euclidean coordinates is
\[
  g^{-d_G |J_\Gamma|}p_V(z)
    \prod_{e\in J_\Gamma} j(a_e)^{-1},\qquad
  a_e=\log(U_e\bar V_e^{-1}),\quad z_e=(a_e-\bar a_e)/g
\]
on the held coordinates. A repeatedly visited physical link occurs
once. In particular the inverse in this formula's Gaussian score
is the inverse of $C[I_\Gamma,I_\Gamma]$.

Let $s_\Gamma$ be one plus the sum of the factor cover numbers
outside the required products plus $C$ times the total seed count.
There are at most $C_Lr^4s_\Gamma$ Gaussian coordinates, all within
$Cr s_\Gamma$ in projected distance of any result anchor. The
spectral and derivative estimates in Lemma~\ref{step:cover} give
the score bound
$C_L(1+r+\varpi+s_\Gamma)^C(1+|z|)^{2k}$ of (12.7).
The sum of the ratio quadratic envelopes is small relative to the
Gaussian precision. Thus Gaussian decay remains for the polynomials,
also locally in the good-branch extension. Hard arguments stay fixed,
and the principal $E$ arguments stay in their smooth domains by the
strict profile margin. This justifies differentiation followed by
the exact change back to the original variables.

Each derivative of a required product still has the partition
margins of the energy estimate. Its extra $g^{-C}$ in (12.8) is
absorbed in the seed gain. The rare-event derivatives retain their
large-coordinate condition. On a principal $E$ term use the norm
on the entire array of direction values. On a differentiated ratio
use the fourth moment estimate with the held velocities and put the
remaining polynomial in the second moment. Only the at most $k$
differentiated factors require these additional powers. Returning
to $Z$ cancels the chart Jacobians. This proves the bound (12.9)
for the regular derivatives and the flagged values, with a single
polynomial in $s_\Gamma$ and the scales multiplying the product of
ordinary weights, ratio weights $C_L\sqrt{b_\gamma}$, seed gains
and distinct event weights. The remaining frozen and tag measures
have mass one.

\paragraph{Directions, seed sets and decorations.}
For products of components only the differentiated components need
direction transfer, at total cost
$C_L(1+r+\sum_i d_r(X_i))^C$. A fixed increase of the support
exponent absorbs the size powers and part of the seed gain pays
$e^{Cm}$ for $m$ seeds. The remaining scale polynomial occurs once
per product. In the count \cite[(12.10)]{I} first count only
\emph{bare typed seed sets}. A seed within $500r$ of the hit and
a return traversal of a spanning tree of the seed neighbourhoods
give the upper bound
\[
 C_L(1+r)^4\big(C_L(1+r)^4\big)^{2m}.
\]
The count includes the fine offsets. Each selected $K$ is counted
separately with its support and its weight. Given the seed sets,
the selected $K$ list and the selected optional physical labels with
their explicit variants, every suppression of a default, assignment
to a required product and query of a seed or $K$ is determined.
Any label changing a decision meets that product at a recorded
test. Thus one can reconstruct the decorated products from the
counted data, without counting a $K$ again for each test it changes.
No unused sector or sample tables are summed. This is why the bare
count suffices even though the seeds alone need not determine all
numerical factors.

\paragraph{Positive tree sums.}
For every overlap union the connected cover cost is subadditive.
If the weights obey
\[
 (2r+1)^4\sup_y\sum_{X_i\ni y}\omega_i e^{(u+1)d_r(X_i)}
 \le \tfrac12 ,
\]
then, starting at $T_0=1$,
\[
 T_{j+1}(X)=\exp\left(\sum_{X_i\cap X\ne\varnothing}
            \omega_i e^{u d_r(X_i)}T_j(X_i)\right)
 \le e^{d_r(X)} .
\]
Indeed, sum over the at most $(2r+1)^4d_r(X)$ sites of $X$.
Expansion counts distinct rooted trees since permutations of
children cancel the factorials. For numbered repeated occurrences,
distinguishing one root leaves $1/(m-1)!$ for $m$ occurrences.
Distributing the other positions among the children and choosing
one root in each child subtree yields the same recursion
\cite[Lemma~12.1]{I}. This works for arbitrary torus covers.

The factor estimates meet this test with the fixed reserves after
delay. Every component has a factor and hence the regular hit in
\cite[(12.13)]{I} is $O(g^{1-o(1)})$. A component with a selected
$K$ has a seed product, since its nonempty fine flag set requires
a fine seed. An output flag itself gives a seed. Extracting one
seed gain and retaining the test gives flagged hits at most
$C_L e^{-c_L\varpi_*^2}$. More generally, for a required type of
small total hit $v>0$, increasing its majorant by
$1/(C' r^4 v)$ when greater than one preserves the test for $C'$
large enough. Dividing back extracts the small weight up to a
polynomial. A zero majorant needs no extraction. This operation
can be repeated on the component weights for the logarithm.
At finite volume the total of the value majorants is bounded by
summing the hits over all sites. The exponential of that sum
bounds the disjoint-family expansion of the absolute integrals.
In particular we may restore countable lists and rearrange their
terms.

\paragraph{The logarithm and exclusions.}
The alternating sum over connected overlap graphs in
\cite[(12.14)]{I} is bounded by the spanning tree count. With
breadth-first layers from position one and the least possible
parent in the preceding layer fixed, the free edges are those
within a layer or to an admissible later parent index. Each such
interval of graphs has alternating sum of modulus at most one.
Choosing a root hit in the logarithm changes $1/m!$ to $1/(m-1)!$.
Thus the second tree sum converges through the required derivatives,
including repeated labels. The product of the indicators is the
indicator on the union. Exponentiation recovers the disjoint gas
by grouping graphs into connected components, first on finite lists
at small common activity, then by absolute convergence on a disk
containing the physical value one.

For a fixed disjoint flagged family subtract the clusters meeting
its union from the unrestricted logarithm. Expand the resulting
correction exponential with its repetition factorials. An occurrence
meeting several flagged components is used once. Joining overlapping
occurrences and original components gives collections which recover
the original family and multiset on disjoint assembly. Identical
occurrences belong to one collection, so the factorials are correct.
The repeated-occurrence tree bound and extraction of one original
flagged weight preserve $C_L e^{-c_L\varpi_*^2}$ with a decreased
rate. The same argument applies to the changes of indicators of
\cite[p.~160]{I} once their hit estimates are established below.
Every nonzero change requires a flag on its recorded union, so it
meets an original flagged component.

\paragraph{Inherited interactions.}
In the regular logarithm mark an $E$ occurrence. Apart from the
linear principal singleton of \cite[(13.4)]{I}, the cluster has
a second small factor. For the nonlinear principal singleton
Taylor's remainder has two $E$ factors, bounded at a given fine
root by
$\sum_i e^{a d_{M_f}(X_i)/2}\|E_i\|^2\le\delta^2$ with the sum
restricted to that root. The companion requires a tail event and
a nonremote raw term meets a required product. In the two tree
estimates rescale the marked weights by $\epsilon_*/\delta$ and
the other small weights by $\epsilon_*/g$ (twice the first
rescaling for a pair of $E$ factors), with $\epsilon_*$ a small
inverse polynomial as in \cite[(13.3)]{I}. Projection and the
reserved exponents give both tree tests after this choice. Dividing
back and using $\delta^2\le Cg\delta$ gives the $pg\delta$ hit of
(13.2). This use of a marked expansion is an identity on the
common label lists.

For the linear singleton with $d=d_{M_f}(X_i)\ge L^{1/3}$ apply
\cite[(10.30)]{I} separately at each link with the same anchor,
returning from the local gauge by an orthogonal rotation. No chart
for the whole support is needed. In a whole direction array the
leading first sensitivity costs $C_J$ without a link count.
Higher sensitivities have a factor $t$, as do the terms from
differentiating the Gaussian density by (10.20). Only these errors
need moments involving the marginal dimension, bounded by
$C_Lr^4(1+d)$. Hence \cite[(13.5)]{I} reads
\begin{equation}\label{step:linear}
 \|\operatorname{Lin}_i\|_{;\pi o_i}
 \le \big(C_J+C_L(1+r+d)^C t\big)\|E_i\|.
\end{equation}

\paragraph{Orders three and higher.}
For the part without $E$ use the auxiliary variable $\zeta$ of
\cite[(14.1)--(14.2)]{I}. Multiply the parts of each short
exponent by their respective powers before exponentiation, keeping
the common profile. A component containing an exceptional factor
(seed product, tail group, long path, determinant chain or ratio)
takes one additional $\zeta^3$, leaving its exceptional factors
intact. The bounds $pg^i$ for grade $i$ and the exceptional gains
allow both tree estimates on $|\zeta|\le c g^{-1}/p$ for a
sufficiently large fixed polynomial $p$. The estimates control
the sum of individual circle majorants. Cauchy's estimate thus
bounds the order-three and higher remainders at one by $pg^3$
after adjusting the polynomial, on the original supports.

At this point each integral and each sum through the first two
cumulants is defined on $\Lambda$. The latter involve only single
short labels and overlapping pairs, including repeated occurrences.
Their finite local operations and the summable prescribed path
tails define the family $F$ before the reset. None of the preceding
bounds used the output coupling or the convergence of its Hessian sum.

\subsection{Local sums and the coupling}

Apply Theorem~\ref{local:theorem}(i) to the two fine inputs in the
hypothesis of Theorem~\ref{step:theorem}. A box preimage has at
most $LP/4$ sites per side. Thus every summand used in forming a
boxed coefficient of $F$ has its prescribed counterpart. In
particular the short Laurent arrays agree at a fixed root.
The sharp singleton estimate of
\cite[\S13.1]{I} uses the small-support hull when
$d_{M_f}< L^{1/3}$, which lies in such a chart. The low-order
expectations and covariances, profile errors, common Taylor
remainders, the short prescribed terms and all steps of the
curvature conversion also have $C_Lr$ hulls. Increase $C_s$ to
include them. In particular the summed translation coefficients
of \cite[(14.5)]{I} are identical to those of $Q$. This is where
the use of a cube momentum mesh ends.

Here is the multiplicity argument for sums over \emph{all} boxed
labels, which need not fit simultaneously in one chart. Fix the
hit site or anchor $y$ and its lift. For $y\in X$ lift $X^+$
relative to this point, taking the unique coordinate differences
of modulus $<P/2$. For boxed labels this is the lift in any
admissible box, translated to the fixed lift of $y$. Partition
the labels by the coordinate minima and maxima of this lift
relative to $y$. In each class use the translation of its minimal
bounding box to the identical box relative to the chosen point of
$Q$. The chart bijection preserves the extrema, the hit or anchor
condition and the multiplicity, in both directions. This argument
requires no agreement between choices of bijections in different
boxes. Cover costs agree by Lemma~\ref{local:cover}. Link data on
the chart can be extended arbitrarily outside it. All predicate
reads are inside and all direction bounds on the links used agree.
Thus the norms agree, including at threshold equality. Summing the
disjoint classes proves equality of the positive boxed sums, both
anchored and through a site.

Denote by $\epsilon_{\rm step}$ the bound in \cite[(15.6)]{I},
with the constant adjustments proved above. It is of the form
\[
 \epsilon_{\rm step}
   =(C_J/L+o_L(1))\delta+g^{3-o(1)}
\]
where $o_L(1)$ tends to zero as $\widehat g\to0$ at fixed $L$.
The boxed part of $F$ has anchored norm at $a_{\rm out}$ bounded
by this number, apart from the field-independent terms at power
$\beta^{-1}$ of \cite[p.~169]{I}. Their anchored cost is
$pg^2$, and their Hessians vanish. We include them in $F$.

Set $\rho$ equal to the largest integer strictly below $P/10$.
The reset tests $X\subset N_\rho(o)$, including every path.
Use the chart $N_{\rho+1}(o)$ for the comparison, since it also
contains $X^+$. It has at most $P/4$ sites per side for our
threshold. The translation of this chart transports exactly the
subfamily satisfying the test. The norm estimate for $B_F$ gives
absolute convergence and
\[
  \sum_{\substack{o_i=o\\ X_i\subset N_\rho(o)}}
  e^{a_{\rm out}d_r(X_i)}|B_i|
      \le C_J(t')^{-2}\epsilon_{\rm step}.
\]
By \eqref{flow:shift} and Theorem~\ref{local:theorem}(ii) the
number $\varepsilon$ is the same on both lattices. Since $\alpha$
is defined on the cover, \cite[(15.9)--(15.10), (16.8)]{I} give
\eqref{flow:drift}, in particular $|\beta'-\beta|\le C_L$.
The post-reset terms can now be formed. Their local operations,
including the indicator corrections, agree in the same charts by
Theorem~\ref{local:theorem}. We verify the convergence of the
remaining mergers below.

\subsection{The caps}

The positive sum for boxed $E'$ is bounded by the corresponding
full cube sum
\[
 C_J\epsilon_{\rm step}+p(t')^3
\]
by the bounding-box partition and \cite[pp.~187--189]{I}.
Choose $L$ so that the leading $C_J/L$ contribution, including
the reset constant, is at most $(1-4\eta)\delta'$ for some fixed
$\eta>0$, using the allowed adjacent reference ratios. Then take
$\widehat g$ small enough that the rest is at most $\eta\delta'$.
Here $\delta'=(\widehat g')^{11/5}$.

If $X'$ is unboxed, projection of an enlarged connected cover
onto each axis shows that $(2r+3)d_r(X')>P/4$. Hence for an
unboxed linear singleton, \eqref{step:project} implies
\[
 d_{M_f}(X_i)\ge D=L\big(C_s/(12C)-1\big)\ge L
\]
for $C_s$ large enough. Apply \eqref{step:linear} with the $L^4$
fine anchors over one output anchor and the unused support exponent.
The unboxed anchored sum at $a_{\rm out}$ is bounded by
\[
 L^4 e^{Ca_{\rm out}}\delta
 \sup_{d\ge D}\big(C_J+C_L(1+r+d)^C t\big)e^{-ad/2}.
\]
For small coupling $C_L(1+r)^Ct\le1$. The supremum then tends to
zero uniformly as $C_s$ grows. Fix $C_s$ after $L$ so this sum
is at most $\eta\delta'/2$.

The other unboxed clusters cost $pg\delta+pg^3$. The only
unboxed terms from the first two orders and the prescribed
comparison are path tails, of cost $pg^{-C}e^{-c_Lr}$ by
\eqref{step:paths}. Subtracting the value at one at most doubles
the norm. Every subtracted clover and its enlarged support remain
boxed. Unboxed atom differences and changes on the higher curvature
paths cost at most
\[
 C_L\big(|\varepsilon|(t')^2+(t')^3\big)e^{-c_LP}
\]
by \eqref{step:paths}. Together the unboxed contributions apart
from the linear term are below $\eta\delta'$ after delay.
Thus the full regular norm is strictly below $\delta'$. The same
estimates before normalization, adding $pg^2$ for the constants,
give $\sum_{o_i=o}e^{a d_r(X_i)}|F_i(1)|\le1$.

For the flagged norm we need the hit sums of all attachments.
Spend a fixed part of the reserved exponent converting the anchored
estimates to hits. Indeed, a hit at $y$ implies
$\dist(o,y)\le (2r+3)d_r(X)$, so the exponential left for
summing over $o$ gives at most $C(1+r)^4$. This also covers
fixed enlargements. For local indicator changes in the Taylor
and Laurent operations the estimate is $pg$ before cancellation,
by the positive degree deficit of \cite[pp.~169--170, 182--185]{I}.
The constants, including the $\beta^{-1}$ terms, give at most
$p(\epsilon_{\rm step}+pg^2)$, with the bounds on unboxed $F$
included by increasing constants. For the clover alignments use
the preceding bound on $\sum|B_i|$ and the atom path sums. Either
predicate used in such an alignment makes the clover small.

For clarity, write $A_\gamma$ for an unmasked atom. For a row
pair at $p$ enlarge its original indicator set to $Y_\gamma$
including every site needed to test $m'_p$. Retain the signed
difference on the original good domain. Then
$\1_{G_{Y_\gamma}}\le m'_p$ exactly. The remaining discrepancy is
$(m'_p-\1_{G_{Y_\gamma}})A_\gamma$ times the signed coupling change.
Where this multiplier is nonzero both endpoint chord sizes are
bounded by $t'$ times the corresponding exponential relaxations
of the selector. The chosen inverse selector length is smaller
than the available path rate. Thus \eqref{step:paths} with the
remaining width and the enlarged neighbourhood gives a hit at most
$p(t')^2$, even for multiple traversals. For a direct plaquette
the clipped discrepancy costs $C_L(t'+(t')^2)$ by compactness,
and requires a failed indicator. These are the clipping estimates
of \cite[p.~188]{I}. All attachment hits, with a further fixed
reserve for mergers, are consequently $o((1+r)^{-4})$. The
exponentials minus one obey the same smallness. The flagged tree
argument applies successively, giving
\[
 \sup_y\sum_{\alpha:\,y\in X_\alpha}
      e^{a d_r(X_\alpha)}\|K'_\alpha\|_\infty
      \le e^{-c_L\varpi_*^2}<w'.
\]
This proves absolute convergence through the last operation and
completes (C2). Smaller outgoing orders, direction powers and
support exponents are obtained by restriction.

\subsection{The identity for every output field}

We verify the regrouping underlying \cite[Lemma~11.1, \S\S12--15]{I}.
Write $k(U,V)$ for the block density, including its tag average.
We claim, pointwise in $V$, that
\begin{equation}\label{step:identity}
  \int k(U,V)q(U)\,\dd U=q'(V),
\end{equation}
where $q'$ is \eqref{flow:format} with the primed data. The preceding
bounds justify the sums of absolute integrals used below.

\paragraph{Sector and square completion.}
Each bond kernel has mass one by Haar translation. The local tag
likelihoods against their reference laws give the prescribed branch
probabilities, with the same actual choice wherever a sample is
used. Conditional on the block trees, set their bonds to one by the
gauge transformation fixing the root of every block. Haar
invariance and the root-fixed predictor identity leave the kernel
at this $V$ unchanged, and the tree-link integrations have mass
one. For a disjoint incoming $K$ list, test absence of a flag at
each site outside its original supports. Together with the retained
predicates this is exactly the coverage condition
\cite[(11.1)]{I}. Insert \cite[(10.10)]{I} on the physical
plaquettes and noise bonds, keeping every actual output flag.
At each specified fine flag a nondefault plaquette is necessary
since $2\delta_{\rm fine}t<t$. Retain this incidence. On the intact
sector the comparison patches away from seeds have the minimizing
branch, so likelihoods can be set to one there before expanding
defaults. This uses the lifting patches of \cite[\S10.1]{I}.

In each channel cut the individual factors of $M,N,\mathcal{L},
\mathcal{L}'$ at the lifted length $R_d$ of \cite[\S10.2]{I}
before composition, using fine units, including displacements,
connectors and orientation shifts. In (10.9) there, $(v,z)=M_Rv^0$
cancels the mixed terms by adjointness. The auxiliary squares cancel
by the finite matrix identity
\[
 \|M_Rv^0\|^2+\|N_Rv^0\|^2-\|v^0\|^2
 +\langle v^0,(I-M_R^*M_R-N_R^*N_R)v^0\rangle=0 .
\]
The mismatch and defect are retained. In each full row square
minus its cut square the mask on a path pair is exactly
$1-\1_{\{l_1\le R_d\}}\1_{\{l_2\le R_d\}}$ with the original row
selector. Keep the fine tails with positive sign in the action
difference and the output tails with negative sign. The identities
hold for each channel with its weight included once.

\paragraph{Gaussian factor and flat determinant.}
Insert the broad charts, equal to one on the intact sector, and
add and subtract the selected affine squares. The frozen variables
retain their Haar measure. On the active variables set
$a=\bar a+gZ$ and use the centered Gaussian with covariance $C$.
Lemma~\ref{step:cover} ensures positive precision and covariance.
The Jacobian and change of density give exactly
\cite[(11.2)--(11.4)]{I}, since on active coordinates
$\det C=\det(AC)/\det A$. Inactive identity coordinates integrate
to one. The residual linear and quadratic terms and
$\log\det A,\log\det A^\flat,\Tr\log(AC)$ have the ordered
expansions there by the small residual bounds in
Lemma~\ref{step:cover}. Pair the local window logarithms at the
same position and tree tag, keeping the two signed tails.

Here is the tree independence needed to extract the flat determinant.
Let $R$ be the matrix of \emph{unprojected} flat affine rows on
all fine links before imposing the tree, with empty seed set and
$V=1$. The no-hole selection uses every plaquette and block row
for every tree. A plaquette cannot be contained in a tree and the
straight connector stencils cross a cell boundary. The flat rows
annihilate $d_0\phi$ for $\phi$ zero at the roots, by
$d_1d_0=0$ and the linear predictor identity
$Q_r d_0\phi=d'_0(\phi|_{\rm roots})$ of
\cite[\S8.7.2, pp.~72--73]{I}.
Cut kernels multiplying these zero inputs preserve the identities.
The positive definite completion plays no role in this annihilation.

Let $J_\tau$ insert free coordinates by setting tree $\tau$ to
zero. To pass from $\tau$ to $\tau'$ solve on the target tree
for the unique root-zero potential making
\[
 J_{\tau'}Sx=J_\tau x+d_0\phi(x).
\]
Successive differences along the rooted tree give integral linear
combinations of the old coordinates, colour by colour. The reverse
construction is the inverse, by uniqueness of the root-fixed
representative. Thus $S$ is integral unimodular. For the restricted
Gram matrices,
\[
 S^* A^\flat_{\tau'} S=A^\flat_\tau,\qquad
 A^\flat_\tau=(RJ_\tau)^*(RJ_\tau).
\]
The congruence has determinant factor $|\det S|^2=1$.
Completing by identity on tree coordinates changes neither
determinant. This argument applies on the periodic lattice because
the potentials are solved inside the blocks and extended as a
single periodic site field.

\paragraph{From products to components.}
For each seed component gather the required factors with the
$200r$, $300r$, $304r$ rules of \cite[pp.~137--138]{I}. Numerical
stencils and geometry queries extend at most to
$(304+8+30)r<500r$. A compulsory factor meeting two such lists
belongs to their already joined component. Keep even the tested
sites at which a selected $K$ suppresses a numerical factor.
This assigns every compulsory factor once, including the actual
likelihoods near seeds.

Retain each selected $K$ as a factor, multiplied by its hard
protectors, and expand the remaining optional factors as $1+h$
as in \cite[pp.~139--144]{I}. In particular, for a raw $E$ or
curvature term $I_i$ the factor is
\[
  1+h_i=\exp\bigg(-\1_{G_{X_i}} I_i
                       \prod_{e}\chi_{{\rm hard},e}\bigg),
\]
where the product covers every possible regular fine input,
including predicate reads. A base tail has its actual selector
in the exponent, and terms depending only on $V$ use no fine
protector. These insertions do not change the intact integrand.
All analytic replacements are equalities on their protected
sector by the local chart comparisons and Lemma~\ref{step:cover}.
An average of equal exponents is made before exponentiation.
For a remote $E$ the principal factor and its companion add up to
the raw factor, and the alternatives for a single occurrence are
exclusive. The $\theta_i$ split is exact on a vanishing factor.
The sector matrices and frozen coordinates remain fixed throughout
this expansion. Summing the choices at a physical label restores
its original factor. An unselected default imposes no condition
on a single expanded summand.

For fixed $V$, join intersecting integration and selection
supports. Each decision that changes a selected factor comes from
the same component, since the modifying seed or $K$ meets a
recorded query. To evaluate a marginal away from the other
components, one may complete the list by the actual external
output flags and no extra fine seeds, noise seeds or $K$ labels.
Keep the listed seed-component membership fixed in this evaluation.
Any additional seed changing a recorded answer would intersect the
component. In particular the marginal bounds use the allowance
for formal selections in Lemma~\ref{step:cover}.
The covariance vanishes between distinct components
by the endpoint buffers, and the retained tag and frozen variables
are disjoint there. Thus each integral uses exactly its principal
marginal and the product laws of the variables it reads. Disjoint
assembly recovers the selection uniquely. This gives
\cite[(11.9)]{I}, with the extension to infinite lists justified by
the absolute bound proved above. Taking the regular logarithm and
restoring exclusions by the connected collections already described
preserves this identity with the actual flags.

\paragraph{Low orders and conversion.}
Add and subtract the principal singleton in each inherited
linear term. For the remaining part without $E$, recover the value
at $\zeta=1$ by adding the higher-order remainder to
\[
  \sum_\gamma \E(T_{1,\gamma}+T_{2,\gamma})
       -\tfrac12\sum_{\gamma,\eta}\Cov(T_{1,\gamma},T_{1,\eta})
\]
on the respective indicators, as in \cite[(14.3)]{I}. Here the
sign of $T$ is that of the negative logarithm. Self-overlap
includes the square from the same Mayer factor, overlapping pairs
use the common marginal, and disjoint pairs factor. Remove the
profiles only on these polynomials, retaining the signed errors
and the indicators. The contraction of $j$ Gaussian pairs lowers
the power of $\beta$ by $j$ and the number of surviving arguments
by $2j$. The cutoff at $2+2s$ for power $\beta^s$ therefore leaves
a remainder of deficit at least three, as in \cite[p.~169]{I}.
Keep this remainder on its common chart. Add and subtract the full
prescription \cite[(14.4)]{I} on identical indicators. Each short
mask is applied to \emph{every} path individually, including both
members of a pair. Keep the negative tail and negative Taylor
remainder on their respective domains.

The transformations \cite[(15.1)--(15.5)]{I} are exact on the
lifted hulls, with the higher-degree terms retained. Polarize before
changing the root. Collecting the leading tensor at its last
argument uses translation invariance of the whole family on
$\Lambda$. Moving a difference off the last argument uses only
the substitution $x\mapsto x-e_\nu$ in a sum over the finite
group. Each changed indicator contributes its signed correction,
evaluated on the domain where its factor was defined. The same
identities hold after averaging completed channels.

\paragraph{Reset.}
Writing $I_X=\1_{G_X}$, extract the constant by
\[
  -I_X F=-I_X(F-F(1))-F(1)+(1-I_X)F(1).
\]
Use this also for the terms at power $\beta^{-1}$. Subtract the
clovers of \cite[(15.8)]{I} for the nonwrapping labels. Align
them at the common clover support at each root, retaining
differences of indicators on the unions. By \eqref{flow:shift}
the result at that root is $\tfrac12\varepsilon |C(o)|^2$ on
the common predicate. The flat base normalization on the cover is
\[
 c'_d I+\mathcal{L}'(0)^*\mathcal{L}'(0)=I,
\]
where zero denotes zero momentum. Hence the response forms of
all atoms at this root, including paths winding on $\Lambda$,
sum to the two-form metric. Replacing the common term by their
responses, aligning to their atom indicators and subtracting
$\varepsilon A_\gamma$ gives the regular differences estimated
above. The exact discrepancies between the atom masks and the
clipped base for $\alpha+\varepsilon$ are the direct and row
corrections already retained. Finally change $\beta$ to $\beta'$
on the prescribed higher-curvature paths and keep the signed
difference on the same paths. The copies add to the original
terms. This proves \eqref{step:identity} also at flags and in
sectors of nontrivial holonomy.

\subsection{Completion of the step}

\begin{proof}[Proof of Theorem~\ref{step:theorem}]
The arrays $c'_d,\mathcal{L}',r_2^0,r_3^0,r_4^0$ and the number
$\alpha$ are the prescribed cover data of \cite[Theorems~8.1
and~9.1, \S16.1]{I}. Their weighted bounds and the propagated loop
bound are part of the input hypotheses. Taking period orbits
preserves the bounds by absolute summation, with all transports
evaluated along the actual lifted paths. The kernel identities
descend as in Section~\ref{sec:flow}. This gives (C1) apart from
the coupling band, by \eqref{step:identity}. The caps above prove
(C2).

All operations at physical parameters are real on real inputs,
including the forced factors. Taylor extraction in the auxiliary
complex variable preserves reality by conjugation. Gauge changes
act on the integrated coordinates by Haar translations and
orthogonal rotations with simultaneous conjugation of the
precision, covariance and marginal. The radial profiles, full
colour contractions, and predicates are invariant. This gives
gauge invariance term by term, also in the regular extensions
by invariant averaging as in \cite[p.~186]{I}. Subtraction at
one, and vanishing of the clovers, atoms and higher curvature
terms there, give $E'_i(1)=0$. Every forced collection contains
an original flagged component. A flag anywhere on the union is
covered by a component intersecting that union, hence already
present in the collection. Keep this equality as its predicate.
The forced terms are measurable with
$D_\alpha=\operatorname{Bad}(V)\cap X_\alpha\ne\varnothing$
whenever nonzero. These are (C3). Theorem~\ref{local:theorem}
now applies through the last mergers, giving (C4), (C5) and the
output comparison. In particular on $Q$ both families have the
full $B_4$ symmetry, so the cube hypotheses persist.

For (C6), $C(o)$ vanishes at one and its derivative on affine
fields is their constant curl. A label still nonwrapping after
clover enlargement was nonwrapping before it, so the subtracted
clover cancels its affine Hessian. A wrapping label without this
subtraction stays wrapping. For an atom copy whose support is
nonwrapping about its new anchor, the original lifted paths and
plaquettes lie in a single lift of the ball. Indeed their connected
union cannot pass between different translates of the ball.
Their affine Hessian is therefore the response on the cover,
independent of the origin used to express the affine fields.
The response clover cancels it. The remaining coupling-change
terms have at least three curvatures.

The drift assertion is \eqref{flow:drift}. To obtain
\eqref{flow:scalar}, each block contributes $L^4-1$ tree links
and $3L^4+1$ free positive links. There are four output bonds per
site. With $Z_{\beta\kappa}$ the noise normalizer and $j(0)$ the
Haar density at zero, \cite[(11.3)]{I} gives
\[
 \lambda(\beta)=-4\log Z_{\beta\kappa}
   +(3L^4+1)\log\!\big((2\pi g^2)^{d_G/2}j(0)\big).
\]
The old scalar contributes $L^4v$, the flat determinant contributes
$-(2|\Lambda|)^{-1}\log\det A^\flat$, and the constant extractions
contribute $-\sum_{o_i=o}F_i(1)$ by translation invariance.
We proved the absolute weighted bound with $\sigma=1$.
By the tree congruence choose a common tree in every block.
On its free coordinates $A^\flat$ is symmetric and invariant under
coarse translations, with $(3L^4+1)P^3d_G$ coordinates per slice.
The truncated rows and their products have range at most $r/50$
in coarse units. Their lifts determine the same time blocks for
all $H\ge P$ since $P\ge C_s r$. Taking an integer range
$1\le W\le r$ and the spectral bounds $c_L,C_L$ from
Lemma~\ref{step:cover} gives precisely the hypotheses of
Lemma~\ref{flow:det}.

Finally fix the periods, labels, thresholds and discrete tests in
the continuity assertion of (M1). We give the domination argument
of \cite[\S15.2]{I} here to specify the use of the caps. Hold
every hard fine argument fixed as in (12.6), also for a forced
component. At the same $V$ both parameter values have identical
hard predicate answers. The gap and compact chart protections
give uniform convergence of the smooth data for a fixed component
on bounded sets of the remaining Gaussian coordinates. Moving
principal $E$ arguments stay in their good sets with uniform
guard slack. Apply norm convergence first and then uniform
continuity of the limiting jets on those compact sets. The
polynomial score and small ratio envelopes leave a common
integrable Gaussian tail. This proves fixed-label convergence
through the stipulated derivatives, or in supremum norm for a
forced term.

From any subsequence of converging inputs take a further one
with norm deviations from the limit at most $2^{-j}\epsilon$.
Use as majorants the limiting individual norms plus the sum of
their individual deviations along this subsequence. The anchored
and hit sums are bounded by $2\delta,2w$ for small enough
$\epsilon$ at this fixed volume. Only the nonnegative
\emph{majorants} are doubled. The positive tree tests retain their
slack after delay, the individual linear estimates use the old
norm linearly, and the short comparison terms without inherited
interactions use the fixed arrays. Thus the component, logarithm,
indicator and path majorants are summable with the required
reserves. Sums at a root, including the Hessian sum, and sums over
the finite volume for the scalar admit the same domination.
This proves convergence of the data on the common list, including
unused labels with zero value, and hence continuity by the
subsequence criterion.

Every increase of a support reserve was fixed before $L$.
The remaining delays and $C_s$ depend on the transition alone,
independently of $P,H,H/P$ and the depth.
\end{proof}

\section{The Wilson action at the finest scale}\label{sec:start}

We construct the initial data for (M3). The main point is an exact
separation of the Wilson action into the clipped base action, the cubic
and quartic curvature corrections, regular terms of order at least five,
and terms supported on configurations with a bad plaquette. The last
terms will give the forced family in Section~\ref{sec:flags}. We keep
the paths on the covering lattice throughout the construction.

\subsection{Conventions at the initial scale}

Fix the cutoff $N$. In this section and the next write
\[
 j=J_N,\qquad \widehat\beta=\widehat\beta_N,\qquad
 r=r_N,\qquad \varpi=\varpi_N,\qquad
 t=t_N=\widehat\beta^{-1/2}\varpi .
\]
Write $a=a_{\mathrm{in}}(j)$ and use the orders $k,P$ at this stage.
The parameters of the top metric and the clipping rule satisfy
\[
 \varsigma>0,\qquad 0<c_d<(1+16\varsigma)^{-1},\qquad
 0<b_f<\min\{1/8,c_d/16\}.
\]
Constants in the estimates may depend on the stage data, including
the group and its representation. They are independent of $\widehat\beta$,
$\beta$, $N$ and the periods.

Let $\Gamma$ be the direct sum of the four coordinate period lattices
and $\Lambda=\Z^4/\Gamma$. The periods of $\Lambda_N(T)$ are $nD_N$
in space and $TD_N$ in time. Write $\mathcal{U}$ for the fields on the
oriented links of $\Z^4$, with $U(-e)=U(e)^{-1}$. A field on $\Lambda$
is identified with its periodic lift. We use the maximum norm on sites.
For a path $\eta$ let $U(\eta)$ denote the ordered link product.
A positive plaquette $q=(z_q;i,j)$, $i<j$, has loop
$(e_i,e_j,-e_i,-e_j)$ starting at $z_q$, with holonomy $U_q$.
A \emph{lasso} based at $o$ is
\[
 W=U(\eta)U_qU(\eta)^{-1},\qquad \eta:o\longrightarrow z_q .
\]
We count its length as $|\eta|+4$, since the return path is determined.
All lengths below count traversals with multiplicity.

For the defining representation of $\mathrm{SU}(2)$ put $d=2$ and
use the normalized Hilbert--Schmidt norm
$|A|=d^{-1/2}\|A\|_{\mathrm{HS}}$. Define
\[
 r(V)=|V-1|,\qquad
 \kappa(A)=\operatorname{proj}_{\mathfrak{g}}\tfrac12(A-A^\dagger),
 \qquad k(V)=\kappa(V-1).
\]
Here $\mathfrak{g}$ is the real Lie algebra with its induced real
inner product. Write $r_q=r(U_q)$ and $k_q=k(U_q)$, so that
$s(U_q)=r_q^2/2$. We have $|k(V)|\le r(V)\le2$ and
$k(V^{-1})=-k(V)$. Conjugation preserves $r$ and intertwines $k$.
For $Y_\nu=W_\nu-1$ we shall use
\begin{align}
 |(\operatorname{Ad} W-1)X|&\le 2\sqrt d\,r(W)|X|,\nonumber\\
 |\kappa(Y_1\cdots Y_m)|&\le d^{(m-1)/2}\prod_{\nu=1}^m r(W_\nu)
 \qquad (m=2,3).
 \label{start:bounds}
\end{align}
The first bound follows by expanding
$(W-1)XW^{-1}+X(W^{-1}-1)$, and the second by the matrix norm
inequality and contractivity of orthogonal projection.
There is an analytic map $e$ on a ball $|K|<\kappa_G$ in $\mathfrak{g}$
with $e(0)=1$ and $k(e(K))=K$. Indeed,
$k(\exp X)=X+O(|X|^3)$, so we can compose the local inverse with
the exponential. Uniqueness gives equivariance and $e(-K)=e(K)^{-1}$.
By compactness and faithfulness there is $0<t_G\le1$ such that
$r(V)\le t_G$ implies $|k(V)|\le\kappa_G/2$ and $V=e(k(V))$.

Use the group $\mathcal{G}=\Z^4\rtimes B_4$ on the cover, with
$(gU)(e)=U(g^{-1}e)$ and translation $\tau_x$. Keep the whole
orientation convention in each channel. In the identity channel choose
shortest paths $\pi_{pq}$ from $z_p$ to $z_q$ by a translation
invariant rule, with $\pi_{qp}=\pi_{pq}^{-1}$ and the path empty for
equal endpoints. One such convention uses coordinate order from the
lexicographically smaller site to the larger and the reversed path in
the opposite direction. Denote this particular path by $c(x,y)$ for
endpoints $x,y$. We use actual reversed paths for adjoints.

With the kernel $\ell_{\mathrm{top}}$ below, the transported row
and its selector are
\begin{align}
 (\ell_U k)_p
 &=\sum_q \ell_{\mathrm{top}}(p,q)
       \operatorname{Ad}(U(\pi_{pq}))k_q,\nonumber\\
 m_p&=\1\{r_q\le t\exp(|z_q-z_p|/r_{\mathrm{sel}})
                   \text{ for all }q\}.
 \label{start:row}
\end{align}
Take one lift of $p$ and sum or test over all positive plaquettes on
the cover. Periodicity makes the selector equivalent to the test at
the nearest lifts. In the notation of \cite[\S7]{I} put
\begin{align*}
 A^1_{\mathrm{base},t}
 &=\sum_{p\in\Lambda} b_t(r_p)
     +\tfrac12\sum_{p\in\Lambda}m_p|(\ell_U k)_p|^2,\\
 b_t(u)&=\begin{cases}
 c_d u^2/2 & u\le t,\\
 b_f t u & u>t.
 \end{cases}
\end{align*}
Here $p\in\Lambda$ denotes the positive plaquettes of the torus.
For any such channel expression set
\[
 F^h_\Lambda(U)=F^1_{h^{-1}\Lambda}(h^{-1}U),\qquad
 h^{-1}\Lambda=\Z^4/h^{-1}\Gamma .
\]
The average over $h\in B_4$ gives $A_{\mathrm{base},t}$.
For $A_{\mathrm{base}}$ take $b_t(u)=c_du^2/2$ and all $m_p=1$.
This convention works on rectangular tori because the pullback simply
permutes the periods.

\subsection{Labels on the covering lattice}

A type $\tau$ consists of a finite connected set $X_\tau\subset\Z^4$
containing $0$, a function $f_\tau$ on $\mathcal{U}$, and its data.
The set contains all paths, plaquettes and other reads, including
the sites of the tests. A final flag test at $x\in X_\tau$ can inspect
every plaquette incident to $x$. Thus all link endpoints used are in
$X_\tau^+$, obtained by adjoining the sites of the plaquettes meeting
$X_\tau$. We use $X$ including the paths for the wrapping test and
$X^+$ for the chart correspondences. A \emph{free family} is a countable
collection of types with labels $i=[g,\tau]$ on $\Lambda$, where
$(g,\tau)$ is taken modulo left translation by $\Gamma$. Put
\[
 o_i=[g(0)],\qquad X_i=[gX_\tau],\qquad
 f_i(U)=f_\tau(g^{-1}U).
\]
Brackets on sites and sets denote projection to the torus. The label
retains its paths even if projection identifies some of their sites.

\begin{lemma}\label{start:S2}
The anchor, support and function are well defined. Each $u\in\mathcal{G}$
normalizing $\Gamma$ acts by $u[g,\tau]=[ug,\tau]$, transporting the
data and satisfying $f_{ui}(uU)=f_i(U)$. For any box or time chart
of Section~\ref{sec:flow}, the labels with $X_i^+$ in the source
correspond bijectively to those with $X_i^+$ in the target. Corresponding
functions agree for fields agreeing under the chart.

For fixed $\tau$ and $x\in\Lambda$ there are $|B_4|$ labels anchored
at $x$ and at most $|B_4||X_\tau|$ whose supports contain $x$.
Also $d_r(X_i)\le d_r(X_\tau)$. If
$F^1_\Lambda(U)=\sum_{x\in\Lambda}\sum_\tau f_\tau(\tau_x^{-1}U)$
on all tori, then, for absolutely convergent sums,
\[
 \frac1{|B_4|}\sum_h F^h_\Lambda(U)
   =\frac1{|B_4|}\sum_i f_i(U).
\]
\end{lemma}

\begin{proof}
For $\gamma\in\Gamma$, $(\gamma g)^{-1}U=g^{-1}U$ by periodicity,
and projection removes $\gamma$ from the anchor and support.
The action follows from $u\Gamma g=\Gamma ug$ and
$(ug)^{-1}uU=g^{-1}U$. In particular we have all translations and
$B_3\times\Z_2$ for every $T$, and $B_4$ when $T=n$.

Let a lifted box $B$ have at most one quarter of the shortest period
in each direction. Its translates by distinct period vectors are
separated by more than a nearest-neighbor step. If $X_i^+\subset[B]$,
the connected set $gX_\tau^+$ is in one of those translates. Thus
there is a unique representative with $gX_\tau^+\subset B$.
For the chart induced by $u:B\to uB$, send this representative to
$[ug,\tau]$ on the target torus. The inverse uses $u^{-1}$.
All link arguments of $f_\tau$ are transported inside the chart.
For a time chart use the disjoint lifted slabs $\Z^3\times(I+mT_1)$,
where $T_1$ is the source time period. The representative in the
chosen slab is unique up to spatial periods, common to both tori.
Translation in time gives the same conclusion, even for paths winding
in space.

Write $g=\tau_y h$. For each $h$ the anchor fixes $y$ modulo $\Gamma$,
and $x\in[y+hX_\tau]$ allows at most $|X_\tau|$ such classes.
A connected cover by balls projects to a connected cover by balls.
Finally $g^{-1}U=\tau_{h^{-1}y}^{-1}h^{-1}U$, with $h^{-1}y$
running through $h^{-1}\Lambda$. This gives the sum identity.
\end{proof}

\subsection{The top curvature metric}

\begin{lemma}\label{start:S3}
Let $d_2$ be the cellular coboundary from two- to three-cochains
on $\Z^4$. Put
\[
 \widetilde H=(1+\varsigma d_2^*d_2)^{-1},\qquad
 \ell_{\mathrm{top}}=(\widetilde H-c_d)^{1/2},\qquad
 c_\ell=\sqrt{1-c_d}.
\]
Then $(1+16\varsigma)^{-1}\le\widetilde H\le1$ and the symbol of
$\widetilde H$ at zero is the identity. For a translation invariant
kernel $\Phi$ on three-cells we have
\[
 \widetilde H=c_d+\ell_{\mathrm{top}}^*\ell_{\mathrm{top}},\qquad
 \ell_{\mathrm{top}}=c_\ell+d_2^*\Phi d_2 .
\]
For each $F$ among $\Phi,\ell_{\mathrm{top}},\widetilde H,
\widetilde H^{-1}$ there are stage constants $C,\mu>0$ such that
\[
 |F(y,y')|\le C\exp(-\mu|z_y-z_{y'}|).
\]
Row and column sums weighted by $\exp(\mu|\pi_{yy'}|/8)$ are bounded
by a stage constant. These identities and bounds hold after periodization
with the lifted paths retained.
\end{lemma}

\begin{proof}
In Fourier space $d_2$ is exterior multiplication by the vector with
entries $\exp(ip_i)-1$. Thus $d_2^*d_2$ and $d_2d_2^*$ have spectrum
in $[0,16]$, and both vanish at zero momentum. This gives the assertions
on $\widetilde H$. The cellular coboundary intertwines the actions on
oriented cells, and these actions are orthogonal signed permutations.
Consequently the metric and its square root correction have the full
coordinate symmetry, including the shifts when a cell is expressed
in the positive orientation convention. The functions
\[
 F_0(z)=\sqrt{(1+\varsigma z)^{-1}-c_d},\qquad
 \phi(z)=\frac{F_0(z)-c_\ell}{z}
\]
are analytic on a neighborhood of the spectral interval, using the
positive root there and the removable value at zero. For a polynomial
$P$, $d_2^*P(d_2d_2^*)d_2=d_2^*d_2 P(d_2^*d_2)$. Approximation
of $\phi$ gives the asserted formula with $\Phi=\phi(d_2d_2^*)$,
as in \cite[(16.1)]{I}.

Each analytic function used here admits polynomial approximations of
degree $m$ with error $Ce^{-\mu m}$ on $[0,16]$. Indeed, after an
affine rescaling to $[-1,1]$, composition with $(w+w^{-1})/2$ is
analytic on an annulus about the unit circle. The Laurent coefficients
decay exponentially, and the symmetric pairs $w^j+w^{-j}$ are
polynomials of degree $j$ in the rescaled variable. The operators
$d_2^*d_2$ and $d_2d_2^*$ have range one in the maximum norm.
Consequently an entry at distance $m+1$ is bounded by the approximation
error. A shortest path at distance $s$ has length at most $4s$, giving
both weighted sums. Absolute summability permits periodization of
products by convolution, and the torus symbols are the restrictions
to the allowed momenta. With paths retained, each lifted row or column
is simply partitioned according to the projected endpoints. This also
bounds the periodized sums.
\end{proof}

\subsection{Changes of path and the cube identity}

\begin{lemma}\label{start:S4}
For any path $\omega:x\to y$ of length $s$ there is a translation
invariant choice of paths $\omega=\omega_0,\ldots,\omega_E$ of
length at most $s$, with $E\le s^2/2$, and lassos or inverse lassos
$W_e$ at $x$ of length at most $s+7$, such that for every field
\[
 U(\omega_{e-1})=W_eU(\omega_e),\qquad
 U(\omega_E)=U(c(x,y)).
\]
In particular,
\begin{equation}\label{start:paths}
 \operatorname{Ad} U(\omega)-\operatorname{Ad} U(c(x,y))
   =\sum_{e=1}^E(\operatorname{Ad} W_e-1)
                      \operatorname{Ad} U(\omega_e).
\end{equation}
\end{lemma}

\begin{proof}
Order the coordinate axes as in $c(x,y)$, using increasing order if
$x=y$. Exchange the first adjacent pair of steps on axes in the wrong
order. Each exchange removes one inversion. For the change
$\alpha u v\eta\mapsto\alpha v u\eta$ the extra factor is the
holonomy of $uvu^{-1}v^{-1}$ conjugated by $U(\alpha)$. This loop
is a plaquette in one of its orientations. Following the boundary
from the end of $\alpha$ to its positive base point takes a path
$\delta$ of at most three steps. The factor is therefore the lasso
with path $\alpha\delta$ or its inverse. After sorting, cancellation
of inverse steps within each axis leaves $c(x,y)$ and preserves the
holonomy. Subtract successive adjoint actions and sum.
\end{proof}

For a three-cell $c=(z;i,j,l)$, $i<j<l$, write
$(d_2 k)(c)=\sum_q s(c,q)k_q$ and let $\varepsilon_{cq}$ be the
empty or one-step path from $z$ to the base of the face $q$.
The first row of the ordered list below has negative incidence and
the second has positive incidence.
\[
 \begin{array}{lll}
 (z;i,j), & (z+e_j;i,l), & (z;j,l),\\
 (z+e_i;j,l), & (z;i,l), & (z+e_l;i,j).
 \end{array}
\]

\begin{lemma}[Cube identity]\label{start:S5}
Let $W_1,\ldots,W_6$ be the corresponding lassos at $z$ using
$\varepsilon_{cq}$. Then $W_1W_2W_3=W_4W_5W_6$.
With $Y_\nu=W_\nu-1$ and
$P(A,B,C)=AB+AC+BC+ABC$ we have
\begin{align*}
 B_c(U)&=\sum_q s(c,q)\operatorname{Ad}(U(\varepsilon_{cq}))k_q\\
 &=\kappa(P(Y_1,Y_2,Y_3))-\kappa(P(Y_4,Y_5,Y_6)).
\end{align*}
\end{lemma}

\begin{proof}
Cancel the adjacent inverse links in the two triple products.
Both give the holonomy of the path from $z$ with steps
$(e_i,e_j,e_l,-e_i,-e_j,-e_l)$. Expand the products in the $Y_\nu$,
apply $\kappa$, and move the linear terms to one side, using
$\kappa(Y_\nu)=k(W_\nu)$. This is the identity of \cite[(15.5)]{I}.
\end{proof}

\begin{proposition}\label{start:S6}
For every $p$ and $U\in\mathcal{U}$,
\begin{equation}\label{start:rowsum}
 (\ell_U k)_p=c_\ell k_p+\sum_{\gamma\in R_p}w_\gamma y_\gamma(U).
\end{equation}
Each $y_\gamma$ has one of the forms
\[
 (\operatorname{Ad} W_1^{\pm1}-1)k(W_2),\qquad
 \kappa(Y_1Y_2),\qquad \kappa(Y_1Y_2Y_3),
\]
with lassos based at $z_p$. Thus
$|y_\gamma|\le C r(W_1)r(W_2)$. The indices, paths and weights
are translation covariant. For some stage constant $\mu_1>0$ and
total lasso lengths $\ell_\gamma$,
\[
 \sup_p\sum_{\gamma\in R_p}|w_\gamma|e^{\mu_1\ell_\gamma}\le C .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{start:S3}, the coefficient of $k_q$ before transport
is
\[
 \ell_{\mathrm{top}}(p,q)
 =c_\ell\delta_{pq}+\sum_{c,c'}s(c,p)\Phi(c,c')s(c',q).
\]
Fix $c$ incident to $p$ and any $c'$. Let $\omega$ be the canonical
path from $z_p$ to $z_{c'}$. The inner sum
over the faces of $c'$ equals
\begin{align*}
 &\sum_q s(c',q)\operatorname{Ad}(U(\pi_{pq}))k_q\\
 &\quad=\operatorname{Ad}(U(\omega))B_{c'}(U)\\
 &\qquad+\sum_q s(c',q)\big[
   \operatorname{Ad} U(\pi_{pq})-
   \operatorname{Ad} U(\omega\varepsilon_{c'q})\big]k_q .
\end{align*}
By Lemma~\ref{start:S5} and equivariance of $\kappa$, the first
term gives eight products of two or three differences. Apply
\eqref{start:paths} to both paths in the brackets. Their canonical
end paths agree, and each remaining adjoint acting on $k_q$ is
$k(W_2)$ for a lasso around $q$. This yields the first displayed
form in the proposition. The bounds on the functions follow from
\eqref{start:bounds} and $r\le2$ on the group.

For $s=|z_p-z_{c'}|$ there are at most $C(1+s)^2$ summands for
this pair of cells, each of total length at most $C(1+s)$ and
weight at most $Ce^{-\mu|z_c-z_{c'}|}$. Only boundedly many $c$
meet $p$. Summation over $c'$ with $\mu_1$ sufficiently small
gives the stated estimate, including absolute uniform convergence.
The same argument applies separately to each choice in a finite
average of shortest paths.
\end{proof}

\subsection{The energy difference by rows}

\begin{lemma}\label{start:S7}
On every torus, for every field,
$A_W-A^1_{\mathrm{base},t}=\sum_p Q_p$, where
\[
 Q_p=\begin{cases}
 r_p^2/2-b_ftr_p\ \ge 3r_p^2/8 & r_p>t,\\
 (1-c_d)r_p^2/2 & r_p\le t,\ m_p=0,\\
 \displaystyle\sum_{\lambda\in\mathcal{L}_p}F_\lambda & m_p=1 .
 \end{cases}
\]
Here $\mathcal{L}_p=\{p\}\sqcup R_p\sqcup (R_p\times R_p)$ and
\begin{align*}
 F_p&=\tfrac12(1-c_d)(r_p^2-|k_p|^2),\\
 F_\gamma&=-c_\ell w_\gamma\langle k_p,y_\gamma\rangle,\\
 F_{\gamma\gamma'}&=-\tfrac12w_\gamma w_{\gamma'}
                                \langle y_\gamma,y_{\gamma'}\rangle.
\end{align*}
Each $F_\lambda$ is a scalar $w_\lambda$ times one of a fixed finite
list of invariant real polynomials in at most six lassos at $z_p$
and their inverses. Three of the lassos, with repetition allowed,
can be designated as leading so that on every field
\[
 |F_\lambda|\le C |w_\lambda|\prod_{\nu=1}^3 r(W_\nu),\qquad
 \sum_{\lambda\in\mathcal{L}_p}|w_\lambda|e^{\mu_1\ell_\lambda}\le C ,
\]
where $\ell_\lambda$ is the total length.
\end{lemma}

\begin{proof}
The Wilson action is $\sum_p r_p^2/2$. If $r_p>t$ the selector
fails at $q=p$, and $b_f<1/8$ gives the lower bound. Whenever
$m_p=0$ only the direct cost enters the row. For $m_p=1$ expand
\[
 \tfrac12(1-c_d)r_p^2-\tfrac12|(\ell_U k)_p|^2
\]
by \eqref{start:rowsum} and use $c_\ell^2=1-c_d$.
The exponential estimate follows from the row bound and its square,
absorbing numerical factors and $c_\ell$ in the scalar weights.
For $F_\gamma$ take $U_p$ and the first two lassos of $y_\gamma$.
For $F_{\gamma\gamma'}$ take the first two of $y_\gamma$ and
one of the first two of $y_{\gamma'}$, bounding the other factor
by two. In the direct term use $U_p$ three times. Indeed in the
defining representation of $\mathrm{SU}(2)$ a group element $V$
has eigenvalues $e^{\pm i\theta}$, whence $|k(V)|^2=\sin^2\theta$
and $r(V)^2=2(1-\cos\theta)$. Thus
$r(V)^2-|k(V)|^2=r(V)^4/4\le r(V)^3/2$.
\end{proof}

In particular $(1-m_p)Q_p$ can be evaluated using just the selector
and $r_p$. No transported row sum is needed in this function.

\subsection{Taylor expansion and changes of base}

A \emph{term} $f=w_f\Psi(W_1,\ldots,W_m)$ has a bounded number of
lassos at a common base, and $\Psi$ is one of a fixed finite list
of real polynomials in their entries and inverse entries, invariant
under simultaneous conjugation. Write $\ell_f$ for their total length
and $s(f)$ for the connected set of sites of their paths and
plaquettes. In the chart $W_\nu=e(K_\nu)$ we say $f$ has order at
least $v$ if the Taylor expansion in the independent variables
$K_\nu$ has no terms below degree $v$. All $F_\lambda$ have order
at least three by Proposition~\ref{start:S6} and the direct
term identity in the preceding proof.

Fix a basis of the invariant real $m$-linear forms on $\mathfrak{g}$
for each degree needed. A monomial of degree $m$ has the form
\[
 M=w_M T(k(W_1),\ldots,k(W_m))
\]
for a basis form $T$. Its plaquettes may repeat. Each argument is
leading, since $|M|\le C|w_M|\prod_\nu r(W_\nu)$.
For a term of order at least three denote its cubic and quartic
lists of monomials by $\mathcal{M}_3(f)$ and $\mathcal{M}_4(f)$.
Indeed, the homogeneous Taylor parts are invariant by equivariance
of the chart. Separate by degree in each variable, polarize and
expand in the fixed bases. This uses only lassos of $f$, with
repetitions, and at most $C$ monomials with $|w_M|\le C|w_f|$.
Write $\mathcal{M}(f)$ for their combined list. Define on all fields
\begin{equation}\label{start:taylor}
 f^{\ge5}=f-\sum_{M\in\mathcal{M}(f)}M .
\end{equation}
This is a polynomial in the real link coordinates, since inverses
are adjoints. On the branch $r(W_\nu)\le t_G$ it is $w_f$ times an
analytic function of the $K_\nu=k(W_\nu)$ of order at least five.

\begin{lemma}\label{start:S8}
Suppose $M,M'$ have degree $m$, the same $w,T$ and the same ordered
plaquettes $q_1,\ldots,q_m$, with bases $o,o'$ and paths
$\eta_\nu,\eta'_\nu$, respectively. Let $s$ be the sum of their
lasso lengths. There is a translation invariant rule giving
\[
 M=M'+\sum_{f\in\mathcal{X}(M,M')} f
\]
on every field. The list has at most $Cs^2$ terms based at $o'$
of length at most $Cs$, with $|w_f|\le C|w|$ and order at least
$m+1$. Their leading lassos surround the original plaquettes, with
\[
 |f|\le C |w|\prod_{\nu=1}^m r_{q_\nu}.
\]
\end{lemma}

\begin{proof}
Let $\sigma=\eta'_m\eta_m^{-1}$ from $o'$ to $o$. By invariance
we may replace all paths of $M$ by $\sigma\eta_\nu$. Write
$W''_\nu$ for the resulting lassos. Apply \eqref{start:paths}
to $\sigma\eta_\nu$ and $\eta'_\nu$ and cancel the common canonical
transport. This gives
\[
 k(W''_\nu)-k(W'_\nu)
    =\sum_e \pm(\operatorname{Ad} W_e-1)k(W_{\nu,e}),
\]
where $W_e$ is a lasso or its inverse and $W_{\nu,e}$ surrounds
$q_\nu$, both at $o'$. Telescope the multilinear form in argument
order. Each resulting term contains the $m$ original curvature
arguments with possibly changed transports and one extra adjoint
difference. The difference vanishes when its extra lasso equals the
identity, raising the order by one. Inequality~\eqref{start:bounds}
and $r(W_e)\le2$ give the uniform estimate. Lemma~\ref{start:S4}
gives the count and lengths, since the degree is bounded.
\end{proof}

For a monomial $M$ write $M^{\mathrm{can}}$ for the one based at
$z_{q_m}$ with paths $c(z_{q_m},z_{q_\nu})$, and set
$\mathcal{X}(M)=\mathcal{X}(M,M^{\mathrm{can}})$.
The set $X(M^{\mathrm{can}})$ contains all sites of the
plaquettes and these paths. For long terms take precisely this union.
For short terms include the prescribed ball about the last insertion
as in Section~\ref{sec:local}. Its radius is at most a stage constant
times $r$. The set is connected and determined by the ordered tuple
of plaquettes at the given stage. The same convention is used at all
periods, before averaging over channels.

\subsection{An exact decomposition with good-set indicators}

Write $\operatorname{Bad}(U)$ for the sites incident to a plaquette
with $r_q>t$, and $\1_X$ for the indicator of
$G_X=\{U:\operatorname{Bad}(U)\cap X=\varnothing\}$.
Call a site in $\operatorname{Bad}(U)$ a flag. Put
\[
 \rho=\left\lceil r_{\mathrm{sel}}\log(2/t)\right\rceil+2 .
\]
At distance at least $\rho-2$ from $z_p$ the selector threshold
is at least two. Every plaquette actually tested by $m_p$ has
all sites within $\rho-1$ of $z_p$. In what follows assume
\begin{equation}\label{start:choices}
 t\le t_G,\qquad \rho\le r,\qquad r_{\mathrm{sel}}\ge12/\mu_1 .
\end{equation}
The last condition concerns only the stage data. The first two
hold for large enough $\widehat\beta$ at that stage, since
$\rho=O(1+\log\widehat\beta)$ and $r\ge(\log\widehat\beta)^2$.

Fix a row $p$ based at $0$ and $\lambda\in\mathcal{L}_p$.
In the following lists retain the parent and monomial at each
occurrence.
\begin{align*}
 \mathcal{D}_0&=\{F_\lambda\},\\
 \mathcal{D}_1&=\bigsqcup_{M\in\mathcal{M}_3(F_\lambda)}
                                    \mathcal{X}(M),\\
 \mathcal{D}_2&=\bigsqcup_{f\in\mathcal{D}_0\sqcup\mathcal{D}_1}
               \ \bigsqcup_{M\in\mathcal{M}_4(f)}\mathcal{X}(M).
\end{align*}
Let $\mathcal{D}_*=\mathcal{D}_0\sqcup\mathcal{D}_1$. The parent
$\operatorname{pa}(f)$ of an exchange term is the term whose
Taylor list supplied the monomial. Lemma~\ref{start:S8} gives
order at least four in $\mathcal{D}_1$ and at least five in
$\mathcal{D}_2$. Define
\[
 Y(f)=s(f)\cup\bigcup_{M\in\mathcal{M}(f)}X(M^{\mathrm{can}})
 \qquad (f\in\mathcal{D}_*).
\]
Choose the supports recursively by
\begin{align*}
 X(F_\lambda)&=B(0,\rho)\cup Y(F_\lambda),\\
 X(f)&=X(\operatorname{pa}(f))\cup Y(f)
                       &&(f\in\mathcal{D}_1),\\
 X(f)&=X(\operatorname{pa}(f))\cup s(f)
                       &&(f\in\mathcal{D}_2).
\end{align*}

\begin{proposition}\label{start:S9}
For every $U\in\mathcal{U}$ we have
\begin{align}
 m_pF_\lambda
  &=\sum_{f\in\mathcal{D}_*}\sum_{M\in\mathcal{M}(f)}
           \1_{X(M^{\mathrm{can}})}M^{\mathrm{can}}\nonumber\\
  &\quad+\sum_{f\in\mathcal{D}_*}\1_{X(f)} f^{\ge5}
          +\sum_{f\in\mathcal{D}_2}\1_{X(f)} f
          +\sum_\zeta f_\zeta .
 \label{start:masked}
\end{align}
The last functions, called attachments, are
\begin{align*}
 &(m_p-\1_{X(F_\lambda)})F_\lambda,\\
 &(\1_{X(f)}-\1_{X(M^{\mathrm{can}})})M^{\mathrm{can}}
         &&(f\in\mathcal{D}_*,\ M\in\mathcal{M}(f)),\\
 &(\1_{X(\operatorname{pa}(f))}-\1_{X(f)})f
         &&(f\in\mathcal{D}_1\sqcup\mathcal{D}_2).
\end{align*}
The support $X_\zeta$ is $X(F_\lambda)$ in the first line and
$X(f)$ in each of the other two. They satisfy
\begin{equation}\label{start:attachments}
 |f_\zeta|\le C|w_\lambda|e^{\mu_1\ell_\lambda/4}t^3
              \1\{\operatorname{Bad}(U)\cap X_\zeta\ne\varnothing\}.
\end{equation}
There are at most $C(1+\ell_\lambda)^4$ terms, counting all
descendants, canonical monomials and attachments. Their lengths
are at most $C(1+\ell_\lambda)$ and their weights at most
$C|w_\lambda|$ in absolute value. The supports are connected,
contain $0$ except possibly for $X(M^{\mathrm{can}})$, and obey
\[
 d_r(X)\le C_0(1+\ell_\lambda/r).
\]
Every function is gauge invariant and reads only links with endpoints
in $X^+$.
\end{proposition}

\begin{proof}
Absence of flags in $B(0,\rho)$ implies $m_p=1$. Split off the
first attachment to give $F_\lambda$ the mask $\1_{X(F_\lambda)}$.
For a term $f$ with this mask or its descendant mask apply
\eqref{start:taylor}. Every monomial in the resulting sum satisfies
\[
 \1_{X(f)}M=\1_{X(f)}M^{\mathrm{can}}
           +\sum_{u\in\mathcal{X}(M)}\1_{X(f)}u .
\]
Changing the first mask to $\1_{X(M^{\mathrm{can}})}$ gives the
second kind of attachment. Changing the mask of each $u$ to
$\1_{X(u)}$ gives the third kind. Apply the same procedure once
more to the terms in $\mathcal{D}_1$. They have no cubic part, so
all remaining exchange terms belong to $\mathcal{D}_2$. This proves
\eqref{start:masked} without restricting the field.

For a nonzero attachment of the first kind, $m_p=1$ and there is
a flag in $X(F_\lambda)$. Each leading lasso surrounds a plaquette
at distance at most $\ell_\lambda$ from the origin. By the selector,
its chord is at most $t\exp(\ell_\lambda/r_{\mathrm{sel}})$.
Lemma~\ref{start:S7} and \eqref{start:choices} give
\eqref{start:attachments}. For the second kind, the canonical set
is contained in $X(f)$. If the indicators differ, the canonical set
is free of flags and $X(f)$ has a flag. All the monomial's plaquettes
then have chord at most $t$. For the third kind, the smaller support
$X(\operatorname{pa}(f))$ must be free of flags while $X(f)$ has a
flag. All leading plaquettes of $f$ occur in the parent. Hence
Lemma~\ref{start:S8} gives the required $C|w_\lambda|t^3$ bound
even if the additional lasso of the exchange is large. This is why
the exchange terms initially keep their parent's indicator.

There are boundedly many Taylor monomials per term. Each exchange
costs at most $C(1+\ell_\lambda)^2$ choices and increases length by
at most a fixed factor up to an additive constant. With at most two
exchanges per branch this proves the count and the length and weight
bounds. Each canonical path joins sites of the parent lassos. Each
exchange term shares its leading plaquettes with its parent. Thus the
supports are connected unions of a bounded number of paths, plaquettes
and balls, with total path and plaquette length $O(1+\ell_\lambda)$.
Each ball costs a bounded number of radius $r$ balls. Along a path
place centers every $r$ steps and at its endpoints. The resulting cover
has connected union and gives the asserted bound. Lassos at one base
transform by common conjugation. The selectors inspect plaquettes
inside the row ball, and the final flags read only the one-plaquette
enlargement. This proves invariance and the claim about the reads.
\end{proof}

\subsection{Summation over rows and the curvature arrays}

We now sum \eqref{start:masked} over the six row orientations based
at the origin, their indices $\lambda$, and all translations and
channels. For each $f\in\mathcal{D}_*\sqcup\mathcal{D}_2$ take a type
with support $X(f)$ and anchor $0$, retaining the row and the
occurrence of $f$. For the resulting regular label $i=[g,\tau]$ put
\[
 E_i(U)=\frac{\beta}{|B_4|}
 \begin{cases}
 f^{\ge5}(g^{-1}U)& f\in\mathcal{D}_*,\\
 f(g^{-1}U)& f\in\mathcal{D}_2 .
 \end{cases}
\]
Use the attachments as another free family, with $f_\zeta$ denoting
also the translated channel function. For each row $p$ at the
origin introduce a row type with support $B(0,\rho)$ and function
$(1-m_p)Q_p$. Write $m_i,Q_i$ for evaluation in the coordinates
$g^{-1}U$ of its label $i$.

For the canonical terms of degree $m=3,4$ use ordered tuples
$\mathbf{q}=(q_1,\ldots,q_m)$ with $z_{q_m}=0$. Each occurrence of
a canonical monomial translates to a unique such tuple. Let
$r_{m,\mathbf{q}}$ be the sum of the forms $w_M T_M$ over these
occurrences in the six rows, including all $\lambda$. This is a
real invariant $m$-linear form. With $W_\nu$ the canonical lassos
at $0$, define
\[
 A_{\mathbf{q}}(U)=
 r_{m,\mathbf{q}}\big(k(W_1),\ldots,k(W_m)\big),\qquad
 X_{\mathbf{q}}=X(M^{\mathrm{can}})
\]
in the translated coordinates. The masks depend only on the tuple.
In particular the translated anchor is in $X_{\mathbf{q}}$. Write
\[
 (C_mr_m)_{\mathrm{masked}}(U)=
  \frac1{|B_4|}\sum_{[g,\mathbf{q}]}
          (\1_{X_{\mathbf{q}}}A_{\mathbf{q}})(g^{-1}U).
\]
Dropping the indicators defines $C_mr_m$. Set $r_2=0$.

Summing Proposition~\ref{start:S9} using Lemmas~\ref{start:S2}
and~\ref{start:S7} gives the following identity on every torus and
every field.
\begin{align}
 -\beta A_W
 &=-\beta A_{\mathrm{base},t}
       -\beta\sum_{m=3,4}(C_mr_m)_{\mathrm{masked}}\nonumber\\
 &\quad-\sum_{i\ \mathrm{regular}}\1_{X_i}E_i
       -\frac{\beta}{|B_4|}\sum_{i\ \mathrm{row}}(1-m_i)Q_i
       -\frac{\beta}{|B_4|}\sum_\zeta f_\zeta .
 \label{start:identity}
\end{align}
Here $A_W$ is unchanged by passage to the pulled-back channel, since
a change of orientation or starting corner preserves the plaquette
chord. Regrouping is legitimate. The weights have an exponential
length moment, each occurrence has at most polynomial multiplicity,
and the functions before multiplication by their weights are uniformly
bounded on the compact group. Thus the sums converge absolutely and
uniformly in the field for each torus.

\begin{proposition}\label{start:arrays}
The arrays $r_3,r_4$ with their channels have full signed coordinate
symmetry on the cover. They have the form of \cite[(9.1)]{I}, with
the last argument as base and the actual canonical paths retained.
For a stage constant $\sigma>0$ the norms of \cite[(9.2)]{I}
are bounded by stage constants for any fixed path power. The
indicator sets contain the complete paths and plaquettes and satisfy
\[
 d_r(X_{\mathbf{q}})\le C_0(1+\ell_{\mathbf{q}}/r)
\]
for the actual total length $\ell_{\mathbf{q}}$. The loop bound is
automatic. On every torus the unmasked expression
$A_{\mathrm{base}}+C_3r_3+C_4r_4$ agrees with $A_W$ through degree
four in the link logarithms at the identity.
\end{proposition}

\begin{proof}
Fix any argument and its plaquette. In a given channel each relative
placement contributing to that argument has at most one common
translation to the prescribed plaquette. The change from the last
argument as base therefore costs at most a finite orientation factor.
By Proposition~\ref{start:S9} each placement and tensor index can
be charged to its occurrences, with a bound on the norm of path
power $s$ of the form
\[
 C\sum_{p:\,z_p=0}\ \sum_{\lambda\in\mathcal{L}_p}
 |w_\lambda|(1+\ell_\lambda)^{4+s}
              e^{\sigma C(1+\ell_\lambda)} .
\]
A fixed change of tensor basis is absorbed in $C$. For
$\sigma C\le\mu_1/2$ this is bounded by Lemma~\ref{start:S7}.
The cover estimate follows by covering the canonical paths
themselves and any prescribed short ball. Signed permutations
permute the complete channels, including any orientation shifts.
The loop array vanishes.

For the matching assertion take the unclipped row on every
plaquette. With $m_p=1$ throughout, the last case of
Lemma~\ref{start:S7} now holds identically for this row. Omit every
indicator in the expansion. Equation~\eqref{start:taylor} and
Lemma~\ref{start:S8} decompose the row difference into its canonical
terms and the remainders $f^{\ge5}$ and $f\in\mathcal{D}_2$.
The latter have order at least five in the curvature chart.
Since each lasso is the identity at the trivial field, all their
link derivatives through order four vanish there. Differentiating
any of the products a fixed number of times gives at most a polynomial
in $1+\ell_\lambda$ times $C|w_\lambda|$, also when one link is
traversed repeatedly. These bounds are summable, so the derivatives
can be taken termwise. Summing the rows and averaging the channels
proves the assertion.
\end{proof}

\subsection{The regular family}

\begin{proposition}\label{start:regular}
Each $E_i$ is a real gauge invariant polynomial in the real link
coordinates, defined on all fields. Its derivatives of orders zero
through four vanish at the trivial field. With the regular norm of
(C2), for $\widehat\beta/2\le\beta\le2\widehat\beta$ and
$2aC_0\le\mu_1r$,
\[
 \sup_x\sum_{i:\,o_i=x}e^{a d_r(X_i)}\|E_i\|
     \le C\beta t^5
     \le 2C\widehat\beta^{-3/2}\varpi^5 .
\]
If each label is split equally over all anchors in $X_i$, the bound
holds with an extra factor $(1+r)^{kP}$. Both bounds are at most
$\widehat\beta^{-11/10}$ for sufficiently large $\widehat\beta$
at the given stage.
\end{proposition}

\begin{proof}
The polynomial extension and the vanishing follow from the
construction and the order argument of Proposition~\ref{start:arrays}.
For the norm work in the channel of one occurrence with row anchor
$0$. On $G_X$ write the unscaled coefficient as $w_f\Psi(K)$, with
$K_\nu=k(W_\nu)$ and $\Psi$ analytic of order at least five.
We have $|K_\nu|\le t$ since $X$ contains every lasso plaquette.
The polynomial extension agrees with this analytic formula in a
neighborhood of the branch, including the threshold itself, by our
choice of $t_G$. All derivatives here keep the indicators fixed.

For $h\le k$ vary the positive links by
\[
 U_e\longmapsto
 \exp(s_1u^1_e)\cdots\exp(s_hu^h_e)U_e,\qquad
 |u_e^j|\le t(1+\operatorname{dist}(e,0))^P .
\]
Every occurrence of a link in the coefficient is within
$C(1+\ell_\lambda)$ of the anchor, first on the lift and hence
on the torus. For any subset $S$ of the derivative indices write
$\partial_S$ for the corresponding mixed derivative at zero.
We claim
\[
 |\partial_S K_\nu|\le C(1+\ell_\lambda)^C t .
\]
For $S=\varnothing$ this is the chord bound. Otherwise use
\[
 K_\nu=\kappa\big(U(\eta)(U_q-1)U(\eta)^{-1}\big).
\]
Each derivative inserts a direction at one of $2|\eta|+4$
positions, with a sign for an inverse factor. If no derivative
falls on the middle factor then $U_q-1$ still has norm at most
$t$. If a derivative does fall there, the corresponding direction
contributes at most $Ct(1+\ell_\lambda)^P$. The remaining factors
have a polynomial bound since $t\le1$ and $h\le k$. This proves
the claim, including paths with multiple visits to the same link.

On this chart $|D^m\Psi(K)|\le Ct^{\max(5-m,0)}$ for $0\le m\le k$
by Taylor's formula and the finite list of analytic functions.
For every partition of the derivative indices into $m$ nonempty
parts the chain rule gives a bound
\[
 C|w_\lambda|(1+\ell_\lambda)^C t^{\max(5-m,0)+m}
 \le C|w_\lambda|(1+\ell_\lambda)^C t^5 .
\]
This also bounds the undifferentiated coefficient. Lemma~\ref{start:S2}
gives $|B_4|$ copies per anchor, canceling the channel denominator.
Using the count and cover cost of Proposition~\ref{start:S9} gives
an upper bound on the regular norm of
\[
 C\beta t^5\sum_{p:\,z_p=0}\ \sum_{\lambda\in\mathcal{L}_p}
 |w_\lambda|(1+\ell_\lambda)^C e^{aC_0(1+\ell_\lambda/r)} .
\]
The sum is bounded by Lemma~\ref{start:S7} under the stated
condition on $r$.

For equal splitting, fix one type and one channel. Its translated
supports have equal cardinality on the torus, and exactly that
many placements contain a prescribed site. Thus the weights
$1/|X_i|$ sum to one there. Moving the anchor inside its support
adds at most $C(1+\ell_\lambda+r)$ to any distance used in the
directions, giving the extra factor $(1+r)^{kP}$ after absorbing
path powers. Finally $\beta t^5\le2\widehat\beta^{-3/2}\varpi^5$,
and $\varpi^5(1+r)^{kP}$ grows more slowly than any positive
power of $\widehat\beta$. This proves the cap in both conventions.
\end{proof}

\section{Flags and the initial Wilson arrays}\label{sec:flags}

We finish the construction of the initial density in two steps. First
we collect the failed rows and the differences of indicators in
\eqref{start:identity} into the forced coefficients of
\cite[(7.4)]{I}. Then we put the initial arrays of
\cite[Theorem~9.1]{I} in the exponent. A change of paths or tensors
can preserve a summed Taylor coefficient while changing the masked
action. We will account for the change on every field.

\subsection{Components of the flagged sites}

Keep the notation of Section~\ref{sec:start}. In particular
$\widehat\beta=\widehat\beta_N$, $t=\varpi/\sqrt{\widehat\beta}$,
$r=r_N$, and $\beta\in[\widehat\beta/2,2\widehat\beta]$.
Write $\theta=\beta/|B_4|$ and put
\[
 R=2\rho+2,\qquad \widehat D=\bigcup_{x\in D}B(x,R).
\]
We may take $2R\le r$ by increasing the lower bound on
$\widehat\beta$ at the fixed stage. All balls use the torus maximum
distance. Join two sites when their $R$-balls intersect. Call a
nonempty connected set for this graph \emph{linked}. The components
of any set of sites give its unique partition into linked sets with
pairwise disjoint $\widehat D$.

For every linked $D$ define
\[
 K_D^0(U)=
 \1_{\{\operatorname{Bad}(U)\cap\widehat D=D\}}
 \prod_{i:\,\dist(o_i,D)\le\rho}
     \exp\bigl\{-\theta(1-m_i(U))Q_i(U)\bigr\},
\]
where $i$ runs over the row labels, including the channel. The list
retains every candidate test of each such row, even when one failure
would decide the test.

\begin{lemma}\label{flags:S12}
For every field,
\[
 \prod_i e^{-\theta(1-m_i)Q_i}
    =\prod_{D\ \mathrm{component\ of}\ \operatorname{Bad}(U)}
      K_D^0(U).
\]
The support of $K_D^0$ is $\widehat D$, with all reads in
$\widehat D^{+}$, and
\[
 d_r(\widehat D)\le |D|,\qquad
 0\le K_D^0(U)\le e^{-3\varpi^2 |D|/64}.
\]
\end{lemma}

\begin{proof}
If $m_i=0$, a failed plaquette has chord greater than $t$ and its
sites are flagged within $\rho-1$ of $o_i$. Thus $o_i$ is within
$\rho$ of one component. It cannot be this close to two, since it
would belong to both enlarged sets. Rows with $m_i=1$ contribute
one. For each actual component $D$ the other flagged sites lie
outside $\widehat D$. This proves the identity.

In the row factor we first test $m_i$. On failure,
Lemma~\ref{start:S7} uses just the chord of the row plaquette to
evaluate $Q_i$. Thus all row reads are within $2\rho$ of $D$.
The final predicate can also read the plaquettes meeting
$\widehat D$. The $r$-balls about $D$ cover $\widehat D$ and have
connected union.

Suppose the predicate holds. Each $x\in D$ belongs to a plaquette
$q$ with $r_q>t$. All four sites of $q$ are flagged in $\widehat D$
and hence lie in $D$. There are at least $|D|/4$ such plaquettes.
For each of them and each signed permutation, exactly one row has
this geometric plaquette in that channel. Its anchor is a corner of
$q$, its selector fails, and $Q_i\ge 3t^2/8$ by
Lemma~\ref{start:S7}. The other failed rows cost nonnegative
energy. The sum in the negative exponent is therefore at least
\[
 \theta |B_4|\,\frac{3t^2}{8}\frac{|D|}{4}
 \ \ge\ \frac{3}{64}\varpi^2|D|.\qedhere
\]
\end{proof}

For each attachment in \eqref{start:identity} put
$M_\zeta=e^{-\theta f_\zeta}-1$. By
Proposition~\ref{start:S9}, $M_\zeta$ can be nonzero only if
$X_\zeta$ contains a flag. A forced label $\alpha=(\mathcal D,S)$
consists of a finite nonempty collection $\mathcal D$ of linked
sets with disjoint $\widehat D$, and a finite set $S$ of attachment
labels. Require the intersection graph of the sets $\widehat D$
and $X_\zeta$ to be connected. Define
\begin{align*}
 X_\alpha&=\bigcup_{D\in\mathcal D}\widehat D
            \ \cup\ \bigcup_{\zeta\in S}X_\zeta,
 &D_\alpha&=\bigcup_{D\in\mathcal D}D,\\
 K_\alpha(U)&=
 \1_{\{\operatorname{Bad}(U)\cap X_\alpha=D_\alpha\}}
 \prod_{D\in\mathcal D}K_D^0(U)
 \prod_{\zeta\in S}M_\zeta(U).
\end{align*}
Keep the predicates of all factors. The support includes their
tested sites, paths and records. Only final flag tests on the
external field may read out to $X_\alpha^+$. When this field is
integrated, those entire plaquettes enter the data and overlap
tests, as in \cite[pp.~43--44]{I}.

\begin{lemma}\label{flags:S13}
On every field one has the absolutely convergent identity
\begin{equation}\label{flags:gas}
 \prod_i e^{-\theta(1-m_i)Q_i}
 \prod_\zeta e^{-\theta f_\zeta}
 =\sum_{\mathfrak b\ {\rm admissible}}
     \prod_{\alpha\in\mathfrak b} K_\alpha(U).
\end{equation}
Admissibility means that the $X_\alpha$ are disjoint and the
$D_\alpha$ partition $\operatorname{Bad}(U)$.
\end{lemma}

\begin{proof}
The attachment estimate in Proposition~\ref{flags:S15} below gives
$\sum_\zeta\sup_U|M_\zeta|<\infty$ on each finite torus directly
from Proposition~\ref{start:S9}. Expand $\prod_\zeta(1+M_\zeta)$
over finite sets of labels and use Lemma~\ref{flags:S12}.

In a nonzero term, draw the intersection graph for the actual flag
components and the selected attachments. Each attachment meets a
component at a flag, so every connected part gives a forced label.
These labels have disjoint supports and cover the flags. If a
flag lies in $X_\alpha$, its own component meets this support and
therefore belongs to $\mathcal D_\alpha$. This verifies the extra
predicate in $K_\alpha$.

Conversely, in a nonzero admissible product the linked sets across
all labels partition the flags and their enlargements are pairwise
disjoint. They must be the actual flag components. No attachment
can occur in two labels, and taking the union of the attachment
sets recovers the unique term of the expansion. Connectivity within
each label and disjointness between labels recover exactly the same
graph components. This bijection also preserves absolute values.
With no flags the empty choice on either side gives one.
\end{proof}

\subsection{The forced norm}

\begin{lemma}\label{flags:S14}
Let a countable family of objects $\omega$ have finite supports
$Y_\omega$, numbers $d_\omega\ge1$ and weights $v_\omega\ge0$.
Write $H=(2r+1)^4$ and $\epsilon=1/(2H)$. Suppose
\[
 |Y_\omega|\le H d_\omega,\qquad
 \sup_x\sum_{\omega:\,x\in Y_\omega}
       v_\omega e^{d_\omega/2}\le\epsilon.
\]
Then for every $x$,
\[
 \sum_{\substack{A\ \mathrm{finite,\ connected}\\
                  x\in\bigcup_{\omega\in A}Y_\omega}}
       \prod_{\omega\in A}v_\omega\le\epsilon,
\]
where connectivity is by intersection of supports.
\end{lemma}

\begin{proof}
For a finite subfamily $\mathcal P$ let $Z_{\mathcal P}(\omega)$
sum the products over connected subsets containing $\omega$.
Induct on $|\mathcal P|$. When $\omega$ is removed from such a
subset, each remaining component contains an object meeting
$Y_\omega$. Mark the first such object in a fixed order in each
component. These marked objects are distinct and their marked
components determine the original set. Discarding the disjointness
constraints between the components gives, for
$\mathcal P'=\mathcal P\setminus\{\omega\}$,
\begin{align*}
 Z_{\mathcal P}(\omega)
 &\le v_\omega\!
    \prod_{\substack{\eta\in\mathcal P'\\
                     Y_\eta\cap Y_\omega\ne\varnothing}}
             (1+Z_{\mathcal P'}(\eta))\\
 &\le v_\omega\exp\left(
       \sum_{y\in Y_\omega}\sum_{\eta:\,y\in Y_\eta}
       v_\eta e^{d_\eta/2}\right)
 \le v_\omega e^{d_\omega/2}.
\end{align*}
The empty product starts the induction. Sum over objects containing
$x$ and increase the finite subfamily to the whole family.
\end{proof}

\begin{proposition}\label{flags:S15}
For all sufficiently large $\widehat\beta$ at the fixed stage,
\[
 \sup_x\sum_{\alpha:\,x\in X_\alpha}
       e^{a d_r(X_\alpha)}\sup_{\beta,U}|K_\alpha(U)|
 \le e^{-3\varpi^2/128}\le w_N=e^{-\varpi^{1/5}},
\]
with the supremum over the entire band.
\end{proposition}

\begin{proof}
Use the objects
\[
\begin{array}{c|ccc}
 \omega & Y_\omega & d_\omega & v_\omega\\ \hline
 D & \widehat D & |D| &
       \exp\{(a-3\varpi^2/128)|D|\}\\
 \zeta & X_\zeta & d_r(X_\zeta) &
       e^{a d_r(X_\zeta)}\sup_{\beta,U}|M_\zeta(U)|.
\end{array}
\]
The size condition in Lemma~\ref{flags:S14} follows by covering.
We check its sum condition for the two rows separately.

There are at most $(2R+1)^4$ choices of a point $y$ with
$x\in B(y,R)$. For $|D|=m$ and $y\in D$ a walk from $y$ around
a spanning tree visits precisely $D$ in $2(m-1)$ steps of length
at most $2R$. This bounds the number of possibilities by
$(4R+1)^{8(m-1)}$, also when balls wrap. Since $2R\le r$,
\[
 \sum_{D:\,x\in\widehat D} v_D e^{|D|/2}
 \le \sum_{m\ge1}
       \bigl(H^2 e^{a+1/2-3\varpi^2/128}\bigr)^m
 \le \frac1{4H}.
\]
For the last inequality it suffices that
$H^3 e^{a+1/2-3\varpi^2/128}\le1/8$, which holds eventually.

For attachments, Proposition~\ref{start:S9} gives
$\theta\sup_U |f_\zeta|\le C\widehat\beta t^3\le1$ for large
$\widehat\beta$. Hence $|M_\zeta|\le2\theta|f_\zeta|$.
For a type descended from $\lambda$ the weight estimate costs a
factor $e^{\mu_1\ell_\lambda/4}$, and
$d_\zeta\le C_0(1+\ell_\lambda/r)$.
There are at most $C(1+\ell_\lambda)^4$ descendants per initial
term. The number of placements through $x$ is at most
$|B_4|H d_r(X)$ for a type with support $X$ on the cover, by
Lemma~\ref{start:S2}. Choose $(a+1)C_0/r\le\mu_1/4$. Summing over
the finitely many row orientations and their initial terms yields
\begin{align*}
 \sum_{\zeta:\,x\in X_\zeta}v_\zeta e^{d_\zeta/2}
 &\le C H \widehat\beta t^3
      \sum_\lambda (1+\ell_\lambda)^C
      |w_\lambda| e^{\mu_1\ell_\lambda/2}\\
 &\le C H \widehat\beta^{-1/2}\varpi^3\le \frac1{4H}.
\end{align*}
Here the path sum uses Lemma~\ref{start:S7}, and both $H$ and $\varpi$
grow more slowly than any positive power of $\widehat\beta$.
This proves the absolute summability used in
Lemma~\ref{flags:S13} independently of the gas identity.

Connectedness implies $d_r(X_\alpha)\le
\sum_{D\in\mathcal D}|D|+\sum_{\zeta\in S}d_\zeta$ by joining the
covers. Every label contains at least one linked set. Hence
Lemma~\ref{flags:S12} leaves a factor $e^{-3\varpi^2/128}$ after
the weights in the table have been paid. The remaining site sum
is bounded by $\epsilon$ by Lemma~\ref{flags:S14}, even after
dropping the disjointness requirement on the $\widehat D$.
\end{proof}

\subsection{The initial density with the row arrays}

\begin{proposition}\label{flags:S16}
Take the arrays of Proposition~\ref{start:arrays}. At index
$j=J_N$ suppose
\[
 0<b_f<\min\{1/8,c_d/16\},\qquad
 0<c_d<(1+16\varsigma)^{-1},\qquad
 r_{\rm sel}\ge12/\mu_1 .
\]
For $\widehat\beta_N$ above a stage threshold, the Wilson weight
on $\Lambda_N(T)$ has the representation of (C1)--(C6) with
these arrays, $r_2=0$ and $v=0$. The lists, supports and tests
are fixed throughout the band and the coefficients are continuous
in the two norms of (C2). At a common $\beta$ the regular and
forced labels correspond under all box and time charts between
any two allowed time periods. No lower bound on the shortest period
in units of $r$ is needed.
\end{proposition}

\begin{proof}
Exponentiate \eqref{start:identity} and use \eqref{flags:gas}.
Writing $I_i$ for the individual classical and regular terms as in
\cite[(7.4)]{I}, we obtain
\[
 e^{-\beta A_W(U)}
 =\exp\left\{-\beta A_{{\rm base},t}(U)
             -\sum_i\1_{X_i}(U)I_i(U)\right\}
    \sum_{\mathfrak b\ {\rm admissible}}
       \prod_{\alpha\in\mathfrak b}K_\alpha(U).
\]
The kernel and path bounds follow from Lemma~\ref{start:S3} and
Proposition~\ref{start:arrays}. The loop norm is zero. The two
bounds in (C2) follow from Propositions~\ref{start:regular}
and~\ref{flags:S15}.
Every factor used for $K_\alpha$ is real and gauge invariant, and
the exact flag predicate is built into its definition.
The regular terms are real gauge-invariant polynomials, vanish at
the identity and have zero full Hessian there. This gives (C3)
and (C6), with the wrapping test on $X_i$ including its paths.

The regular coefficients are linear in $\beta$. For a fixed forced
label, all field functions multiplying $\beta$ inside exponentials
are bounded, and the predicates are independent of $\beta$.
Its dependence on $\beta$ is therefore continuous in supremum norm.
Proposition~\ref{flags:S15} supplies a summable bound independent
of $\beta$ at each site. There are finitely many sites, so
dominated convergence yields continuity in (C2).

Global translations and signed permutations preserving the period
lattice act on row labels, regular labels and attachments by
Lemma~\ref{start:S2}. They preserve the ball rule and carry
$\operatorname{Bad}(U)$ to the flags of the transformed field.
Applying the same transformation to $\mathcal D$ and $S$ thus
gives (C4), including the full signed group on the cube.

For a chart $\phi$, use the enlarged images $X^+$.
Lemma~\ref{start:S2} gives the regular correspondence, including
anchors and derivatives since polynomials agree in the transported
link variables. Suppose $X_\alpha^+$ is in the chart. Each
$B(x,R)$ for $x\in D$, $D\in\mathcal D$, is the projection of a
connected ball about a lift of $x$. Its lift stays in one copy of
the box, or one time slab with unrestricted spatial directions.
Indeed distinct copies in a restricted direction are separated
by a gap. The chart therefore takes this ball onto the entire
ball about $\phi x$ in the target. This also holds for the smaller
balls specifying the row lists. All their stencils are contained
in $\widehat D$, with the external flag reads in $\widehat D^+$.
The chart and its inverse hence transport precisely those rows,
the attachment labels, every tested plaquette, and the entire
intersection graph. In particular
\[
 X_{\phi\alpha}=\phi X_\alpha,\qquad
 D_{\phi\alpha}=\phi D_\alpha,\qquad
 K_{\phi\alpha}(\phi U)=K_\alpha(U).
\]
The inverse gives bijectivity. On one torus this proves (C5),
including changes of axes that do not act globally. All lower
bounds on $\widehat\beta$ used here depend only on the fixed
stage data.
\end{proof}

\subsection{What is needed of the prescribed arrays}

Write $r'_3,r'_4$ for the arrays to be used in the density and
$r_3,r_4$ for those of Proposition~\ref{start:arrays}. Here the
prime distinguishes two choices at the same scale. We use two
properties of the prescribed arrays.

\begin{description}
\item[(A1)] For $p=3,4$ the masked term has the free family form
\[
 (C_p r'_p)_{\rm masked}(U)
 =\frac1{|B_4|}\sum_{[g,\tau]}
    (\1_{X_\tau}M_\tau)(g^{-1}U).
\]
Here $M_\tau$ is a real invariant monomial of degree $p$ in lasso
curvatures. The connected $X_\tau$ contains the complete paths and
plaquettes, including orientation changes. With constants of the
stage and some $\sigma>0$,
\[
 d_r(X_\tau)\le C(1+\ell_\tau/r),\qquad
 \sum_\tau |w_\tau|e^{\sigma\ell_\tau}\le C.
\]
The unmasked types are fixed on the cover. The masks are fixed
there at the given thresholds and carried with the channels.
\item[(A2)] Along an unbounded sequence of cubic periods at the
given stage, the unmasked action
$A_{\rm base}+C_3r'_3+C_4r'_4$ agrees with $A_W$ through degree
four in the link logarithms at the identity. The base here uses
the same kernel, transported paths and channel average as in
Section~\ref{sec:start}.
\end{description}

For the initial arrays of \cite{I} these are precise uses of the
cube input. The relative placements of \cite[(9.1)--(9.3),
pp.~75--76]{I} are on the cover. A common translation is summed
once, with the lifted lengths retained even on coincident physical
arguments. Fixing the last plaquette at zero and summing its finitely
many orientations in (9.2) gives the sum in (A1). The first part of
\cite[Theorem~9.1, p.~76]{I} supplies this norm bound with the
initial widths, and the construction in \cite[pp.~89--90]{I}
uses real invariant tensors and averages whole transported terms.
Retain these channels even if some of their values coincide.

We use the indicator convention of \cite[(7.4), pp.~45--46]{I}.
The union of plaquette and path sites is connected by the common
base and has the stated cover bound by placing balls at intervals
of $r$ steps. For a short placement one can adjoin
the prescribed ball about its center, of radius a fixed multiple
of $r$, with bounded cover cost. We use the same choice as for
the step in Section~\ref{sec:local} on every period. Thus the
indicator part of (A1) is a choice permitted by the representation.
The first part of Theorem~9.1 gives (A2), with the initial
construction specified just after \cite[(9.25), p.~90]{I}.
In particular the quartic matching includes the quartic coefficient
of the cubic completion. The admitted cube periods can be taken
arbitrarily large at fixed step data \cite[\S7.2]{I}.
We use these initial norm and unmasked matching assertions of
Theorem~9.1 as premises. The estimate for the forced coefficients
on unequal periods will follow here without invoking the startup
conclusion of \cite[Lemma~16.1]{I}.

\subsection{Changing a mask and a path}

\begin{lemma}\label{flags:S17}
Let $f$ be a term of order at least three, let $X$ be connected
and contain $s(f)$, and take $t\le t_G$. On every field,
\begin{equation}\label{flags:process}
 \1_X f =
 \sum_M\1_{X(M^{\rm can})}M^{\rm can}
 +\sum_\kappa\1_{X_\kappa} f_\kappa
 +\sum_\zeta f_\zeta .
\end{equation}
The first sum uses canonical monomials of degrees three and four,
of degree at least the order of $f$. The $f_\kappa$ have order
at least five. Each $f_\zeta$ is an attachment, zero in the absence
of flags in $X_\zeta$, with $|f_\zeta|\le C|w_f|t^3$.
The two latter sums use connected supports containing $X$, with
cover number at most $d_r(X)+C_0(1+\ell_f/r)$. There are at most
$C(1+\ell_f)^4$ outputs, of weights bounded by $C|w_f|$ and
lengths bounded by $C(1+\ell_f)$.
\end{lemma}

\begin{proof}
Enlarge $X$ to $Y$ by adjoining the canonical sites of the cubic
and quartic Taylor monomials of $f$. Split off
$(\1_X-\1_Y)f$. When this is nonzero, $Y$ contains a flag while
all original lasso plaquettes have chord at most $t$. Analyticity
in their curvature coordinates gives the claimed bound.
For $\1_Y f$ subtract the two Taylor parts as polynomials on the
whole field space. Exchange each monomial for its canonical one
by Lemma~\ref{start:S8}. Changing the canonical monomial's mask from
$Y$ to its own sites leaves a difference bounded by $C|w_f|t^3$
because those sites contain its plaquettes. Each exchange error
first has the parent mask. Enlarge this mask by the error's paths
and the canonical sites of its Taylor terms. The mask difference
again has the asserted bound since the parent already contains
every leading plaquette of the exchange error.

A cubic exchange raises the order to at least four and a quartic
exchange to at least five, so at most two exchange steps are
needed on any branch. Each costs at most $C(1+\ell_f)^2$ choices
and increases length by at most a fixed factor up to an additive
constant. The added paths attach to the original sites or to the
parent paths. Covering them as above proves the support estimate.
All subtractions retain their original indicators and the links
needed to evaluate them.
\end{proof}

In particular if both $X_1,X_2$ contain the leading plaquettes
of a monomial or exchange error $f$ with at least three leading
lassos, take a connected $Y$ containing both sets and
all reads of $f$. Then
\begin{equation}\label{flags:move}
 (\1_{X_1}-\1_{X_2})f
 =(\1_{X_1}-\1_Y)f-(\1_{X_2}-\1_Y)f .
\end{equation}
Each summand is an attachment on $Y$ by the same leading
plaquette bound. This identity allows the two original masks to
be unrelated by inclusion.

\subsection{A relation among linearized curvatures}

We give the argument for the null relation used below. It is the
case of three and four arguments of the construction in
\cite[\S8.5.1, pp.~64--65]{I}. The proof here uses the Koszul
complex to handle the constraint on the last momentum.

\begin{lemma}\label{flags:S18}
Let $p\ge3$ and let $F$ be a real translation-invariant kernel
on $p$ positive plaquettes in $\Z^4$, with
\[
 \|F\|_\mu=
 \sum_{z_{q_p}=0}|F(q_1,\ldots,q_p)|
    \exp\left\{\mu\sum_{i<p}|z_{q_i}|_1\right\}<\infty
 \qquad(\mu>0).
\]
Suppose for every choice of finitely supported real one-forms
$A_1,\ldots,A_p$ that
\[
 \sum_{q_1,\ldots,q_p} F(q_1,\ldots,q_p)
                      \prod_{i=1}^p(d_1A_i)(q_i)=0 .
\]
Then for real translation-invariant kernels $C_\nu$ with a
three-cell in slot $\nu$,
\begin{equation}\label{flags:null}
 F(q_1,\ldots,q_p)=
 \sum_{\nu=1}^p\sum_c s(c,q_\nu)
 C_\nu(q_1,\ldots,q_{\nu-1},c,q_{\nu+1},\ldots,q_p).
\end{equation}
With the same convention of measuring distances from the last
argument, $\sum_\nu\|C_\nu\|_{\mu/4}\le C(p,\mu)\|F\|_\mu$.
\end{lemma}

\begin{proof}
Let $z^{(1)},\ldots,z^{(p-1)}$ be independent four-tuples of
nonzero complex variables. Set $z^{(p)}=(\prod_{i<p}z^{(i)})^{-1}$
componentwise. The Laurent series
\[
 \widehat F(z)=\sum_{z_{q_p}=0} F(q_1,\ldots,q_p)
                   \prod_{i<p}(z^{(i)})^{z_{q_i}}
\]
is taken separately in each tuple of orientations and valued in
$(\bigwedge^2\C^4)^{\otimes p}$. It is holomorphic and bounded
by $C(p)\|F\|_\mu$ on the product of annuli
\[
 \Omega=\{e^{-\mu}<|z^{(i)}_a|<e^\mu
                      \text{ for }i<p,\ 1\le a\le4\}.
\]
Write $\partial_i$ for contraction in slot $i$ by
$u_i=z^{(i)}-\bm{1}$. Testing on single edges in all slots gives
the vanishing of the coefficient kernel after applying $d_1^*$
in each slot. Under the displayed transform, the difference from
the two faces of a cell gives the multiplier $z^{(i)}_a-1$.
In the last slot a shift of the base shifts all relative
coordinates oppositely, giving exactly $z^{(p)}_a-1$. Thus
$\partial_1\cdots\partial_p\widehat F=0$. In the same convention
$d_2^*$ has symbol $\partial_i$ on three-forms. We need a
holomorphic lifting of $\widehat F$ to a sum of these images.

\paragraph{Local exactness.}
Fix a point of $\Omega$ with holomorphic local ring $\mathcal O$.
This is a regular local ring of dimension $4(p-1)$. Denote the
Koszul complex of $u_i$ by $K^{(i)}$, with
$K^{(i)}_h=\mathcal O\otimes\bigwedge^h\C^4$, and the ideal
generated by its four entries by $I_i$. If $u_i$ is nonzero at
the point the complex is split exact. Otherwise its entries form
part of a local coordinate system and the complex resolves
$\mathcal O/I_i$. In both cases
\[
 M_i=K^{(i)}_2/\partial_i K^{(i)}_3
    \simeq \partial_i K^{(i)}_2\subset K^{(i)}_1,
 \qquad K^{(i)}_1/M_i\simeq I_i.
\]
All tensor products of modules in this argument are over
$\mathcal O$. Quotienting $\bigotimes_i K^{(i)}_2$ by the sum
of the individual images gives $\bigotimes_i M_i$ by right
exactness. Hence it suffices to prove that
$\bigotimes_i M_i\to\bigotimes_i K^{(i)}_1$ is injective.

Replace $M_i$ by $K^{(i)}_1$ one at a time. If $X$ is the product
of the other factors, the kernel at a replacement is
\[
 \operatorname{Tor}_1^{\mathcal O}(I_i,X)
 \simeq \operatorname{Tor}_2^{\mathcal O}(\mathcal O/I_i,X)
 \simeq H_2(u_i;X).
\]
This follows from the two short exact sequences for $M_i$ and
$I_i$ and the Koszul resolution. It vanishes for a split inclusion.

We use the following elementary fact about independent coordinate
groups. The truncated free resolutions
$K_4^{(i)}\to K_3^{(i)}\to K_2^{(i)}\to M_i\to0$
for disjoint groups tensor to a resolution of their product.
A fresh coordinate group is a regular sequence on the product.
Indeed over the polynomial ring in these coordinates the
resolutions in separate variables tensor over $\C$, and unused
variables are free polynomial variables. Localization and flat
base change to the local analytic ring preserve exactness.
Equivalently one can verify exactness after faithfully flat
completion, where both local rings give the same power series
ring.

If some $u_{i_0}$ is nonzero at the point, use as independent
coordinates the groups with $i\ne i_0$. The omitted factor is
free with split inclusion. The preceding fact now gives zero
positive Koszul homology at every other replacement.

\paragraph{The common zero.}
When all $u_i$ vanish at the point, replace the last factor
first and put $X=\bigotimes_{i<p}M_i$. For any prime
$\mathfrak p\supset I_p$ let $s$ count the indices $i<p$ with
$I_i\subset\mathfrak p$. The relation $\prod_i z^{(i)}=\bm{1}$
forces the remaining group to be one modulo $\mathfrak p$ if all
the others are one. Thus either $s=p-1$ or $s\le p-3$.
The factors with $I_i\not\subset\mathfrak p$ are free after
localization. The separate resolutions just described give
projective dimension at most $2s$ for $X_{\mathfrak p}$.
By the Auslander--Buchsbaum formula,
\[
 \operatorname{depth}X_{\mathfrak p}
 \ge \dim\mathcal O_{\mathfrak p}-2s.
\]
If $s=p-1$, the prime is maximal and the right hand side is
$2(p-1)\ge4$. Otherwise the $s$ groups together with group $p$
are part of a coordinate system, so the prime has height at
least $4(s+1)$ and the right hand side is at least $4+2s$.
Consequently $I_p$ has grade at least four on $X$, by the
depth characterization of grade. Since it is generated by
the four entries of $u_p$, the Koszul criterion gives
$H_h(u_p;X)=0$ for $h>0$. After replacing this factor, all
remaining replacements involve independent groups. This proves
the required injectivity at every point.

\paragraph{The exponential estimate.}
The holomorphic maps from the direct sum of tensors with one
three-form slot to the two-form tensors, and from these to the
one-form tensors, are now exact in the middle on germs.
The kernel sheaf of the first map is coherent. Since $\Omega$
is Stein, Cartan's theorem B gives surjectivity on global
sections onto the kernel of the second map. This kernel is
closed for the topology of uniform convergence on compact sets.
The open mapping theorem for Fr\'echet spaces applied to
$(\widehat C_\nu)_\nu\mapsto\sum_\nu\partial_\nu\widehat C_\nu$
therefore gives a solution with
\[
 \max_\nu\sup_{\Omega'}|\widehat C_\nu|
    \le C(p,\mu)\|F\|_\mu,\qquad
 \Omega'=\{e^{-\mu/2}\le |z^{(i)}_a|\le e^{\mu/2}\}.
\]
Indeed the image of the unit ball for this compact seminorm
contains a neighbourhood specified by finitely many compact
seminorms of the right hand side, all bounded by its supremum
on $\Omega$. Cauchy's inequalities for Laurent coefficients
give decay $e^{-(\mu/2)\sum_{i<p}|y_i|_1}$ at relative positions
$y_i$. Summing at width $\mu/4$ and taking real parts of the
coefficients proves \eqref{flags:null} and the bound.
\end{proof}

\subsection{Returning to the initial arrays}

\begin{theorem}[Wilson start on unequal periods]\label{flags:startup}\label{flags:S19}
Under (A1) and (A2), Proposition~\ref{flags:S16} holds with the
prescribed arrays $r'_3,r'_4$ and their own masks. In particular
take the initial arrays of \cite[Theorem~9.1]{I} under
Hypothesis~\ref{hyp:input}. There is a threshold $B_{\rm st}(j)$
depending only on the stage data, including the constants in
(A1), such that whenever $J_N=j$ and
$\widehat\beta_N\ge B_{\rm st}(j)$, assertion (M3) holds for
all $n,T\in4\N$ with $T\ge n$ and every $\beta$ in the band.
\end{theorem}

\begin{proof}
With the two sets of indicators retained, write
\[
 \mathcal D_\Lambda(U)=\sum_{p=3,4}
   \bigl((C_p r_p)_{\rm masked}(U)
          -(C_p r'_p)_{\rm masked}(U)\bigr).
\]
We will prove the following identity before averaging its right
hand side over channels. For all periodic $U$,
\begin{equation}\label{flags:delta}
 \mathcal D_\Lambda(U)=
 \sum_{x\in\Lambda}\left[
     \sum_\kappa(\1_{X_\kappa}f_\kappa)(\tau_x^{-1}U)
     +\sum_\zeta f_\zeta(\tau_x^{-1}U)\right].
\end{equation}
Here the first terms have order at least five and the second are
attachments with $|f_\zeta|\le C|w_\zeta|t^3$. All functions are
real and gauge invariant, with complete records and reads as in
Lemma~\ref{flags:S17}. The supports on the cover are connected,
contain zero and satisfy $d_r(X)\le C(1+\ell_X/r)$, where $\ell_X$
is the length assigned to that occurrence. For some $\mu_2>0$
depending only on the stage we will have
\begin{equation}\label{flags:decay}
 \sum_\kappa |w_\kappa|e^{\mu_2\ell_\kappa}
 +\sum_\zeta |w_\zeta|e^{\mu_2\ell_\zeta}\le C .
\end{equation}
A type can be translated before summing $x$, so for every regular
term we place a site of its lassos at zero. This also controls
the distances of the links read by the polynomial from its anchor.

\paragraph{Reduction to canonical monomials.}
Separate each $g$ as $\tau_x h$, $h\in B_4$, retaining the channel
weights already present. A rotated oriented plaquette loop is
$\delta q^{\pm1}\delta^{-1}$ for a positive plaquette $q$ and a
path of at most three edges along it. The sign is absorbed in
the tensor and $\delta$ in the path. Apply Lemma~\ref{flags:S17}
to both families. Besides terms of the form on the right of
\eqref{flags:delta}, what remains in the translation sum is
\[
 \sum_{p=3,4}\ \sum_{z_{q_p}=0}
  \1_{X_q}\,N_p(q)\bigl(k(W_1),\ldots,k(W_p)\bigr).
\]
Here $W_i$ uses the canonical path from $z_{q_p}$ to $z_{q_i}$,
and $X_q$ contains the canonical paths and plaquette sites,
with the prescribed ball included for short placements.
The dependence on paths has been fixed before collecting the
invariant multilinear forms $N_p(q)$. The masks of the two
prescribed expressions have already been accounted for by
attachments.

At each application of Lemma~\ref{flags:S17} the multiplicity
and any additional path moments cost only a fixed polynomial in
the input length. Lengths of the new paths are at most a constant
times one plus that length. Thus a reduction by a fixed factor in
the exponential rate preserves summability. In particular the
kernels $N_p$ extended by translation have finite norm as in
Lemma~\ref{flags:S18}, since relative distances are bounded by
the total path length. These facts apply to the unmasked terms
independently of the thresholds.

\paragraph{The first unmatched degree.}
Start with $p=3$. Symmetrize the kernel in the pairs of plaquettes
and tensor slots. To do this, permute the pairs and rebase the
monomial at the new last plaquette. Exchange the paths by
Lemma~\ref{start:S8}, keeping the old mask first. Use
\eqref{flags:move} to take a common enlarged mask for the
exchange terms, then Lemma~\ref{flags:S17} on those terms. The
leading plaquettes are present in the old mask, so every mask
difference is covered by \eqref{flags:move}. The new canonical
monomial takes its own path mask by the same identity.
Averaging over permutations now makes $N_p$ symmetric and changes
only higher-order terms and attachments.

The unmasked difference vanishes through degree four on the cubes
of (A2), by Proposition~\ref{start:arrays}. In our identities
one may set every good-set indicator to one simultaneously.
Every attachment from changing masks then vanishes identically.
Equivalently, on a fixed finite torus all these masks are one in
a common neighbourhood of the identity. Since
\[
 k(W_i(e^A))=(d_1A)(q_i)+O(A^2),
\]
the homogeneous degree $p$ part of the difference is precisely the
translated kernel $N_p$ tested on $p$ copies of $d_1A$, once lower
degrees have been removed. The exponential bound justifies
termwise differentiation, as derivatives of a fixed order cost
only powers of path length.

Take a finitely supported $A$ on the cover and periodize it on
the sequence of cubes. The last curvature restricts the last
plaquette to a fixed finite set modulo periods. With a lift there,
all bounded relative placements eventually give their
infinite-lattice values. The tails tend uniformly to zero as
the length cutoff increases by exponential summability.
The resulting homogeneous form on the cover is therefore zero.
By polarization and symmetry,
\[
 \sum_q N_p(q)\bigl((d_1A_1)(q_1),\ldots,(d_1A_p)(q_p)\bigr)=0
\]
for arbitrary finitely supported Lie-algebra one-forms. Apply
Lemma~\ref{flags:S18} in each color component. Average its
solutions over simultaneous adjoint rotations to obtain real
invariant $C_\nu$ in \eqref{flags:null}. The averaging preserves
the equation since $N_p$ is invariant.

\paragraph{Raising the order.}
Fix $\nu$, a cube $c$, and all $q_i$ with $i\ne\nu$.
Equation~\eqref{flags:null} gives a signed sum of six monomials,
one for each face $q_\nu$ of $c$. The grouping is on the cover
modulo a common translation, even when $\nu=p$. In that case
translate each placement so that the cube is based at zero.
Take $Y$ to be the union of the six canonical supports, the
paths from $z_c$ to the remaining plaquettes, and the face paths
$\varepsilon_{cq_\nu}$ of Lemma~\ref{start:S5}. This set is
connected. Replace the six masks by $\1_Y$, retaining the
differences by \eqref{flags:move}. Exchange paths to the base
$z_c$, using these common paths and the indicated face paths.
The errors have order at least $p+1$. Enlarge their masks to
contain their own sites, recording the differences, and apply
Lemma~\ref{flags:S17}.

For the six principal terms the other slots are now identical.
Writing $K_i$ for their lasso curvatures at $z_c$, the sum is
\[
 \1_Y C_\nu(\ldots,c,\ldots)
   (K_1,\ldots,K_{\nu-1},B_c(U),K_{\nu+1},\ldots,K_p),
\]
where
\[
 B_c(U)=\sum_{q\subset\partial c}s(c,q)
                   \Ad(U(\varepsilon_{cq}))k_q .
\]
By Lemma~\ref{start:S5}, $B_c$ is a sum of terms quadratic or
cubic in the differences of face lassos from the identity.
Thus each resulting term has order at least $p+1$ and is
processed by Lemma~\ref{flags:S17}. This removes degree three,
leaving a possibly changed quartic kernel. Repeat the
symmetrization, polarization and cube argument for $p=4$ with
that kernel. The fourth-order coefficient is zero by the same
unmasked identity, since the cubic terms have already been
removed on every field. All surviving regular terms now have
order at least five.

For the estimates after \eqref{flags:null}, the length of every
canonical path system in a six-face group is bounded by a constant
times one plus the sum of the relative distances in the kernel
$C_\nu$. This includes the paths to the common base and is valid
whichever slot holds the cube. The norm in Lemma~\ref{flags:S18}
therefore restores an exponential bound in path length. The six
supports, including any prescribed balls, and the additional
paths have a connected cover of cost
$C(1+\ell_X/r)$, with $\ell_X$ taken to include the paths used
before a mask change. One may keep the parent's length as part
of a descendant's length bound. There are only two degrees and
a bounded number of successive exchanges on each branch. The
finite reductions of width described above prove
\eqref{flags:decay} with a positive rate, and justify every
regrouping in \eqref{flags:delta} absolutely.

\paragraph{Restoring channels and the forced family.}
Both terms defining $\mathcal D_\Lambda$ use full channel
averages. Hence for any $h\in B_4$,
\[
 \mathcal D_{h^{-1}\Lambda}(h^{-1}U)=\mathcal D_\Lambda(U).
\]
Average \eqref{flags:delta} using this identity and
Lemma~\ref{start:S2}. This gives free families with common factor
$1/|B_4|$, including on tori where $h$ exchanges unequal periods.
In \eqref{start:identity} replace the classical exponent by the
one with the prescribed arrays and add $-\beta\mathcal D_\Lambda$.
Thus the additional regular terms are $\theta f_\kappa$ in their
channels, and the additional attachments have factors
$e^{-\theta f_\zeta}-1$. The row list is unchanged.

For the new regular terms the derivative argument of
Proposition~\ref{start:regular} uses only the order, the complete
lasso sites and the exponential length bound \eqref{flags:decay}.
It gives an additional bound $C\beta t^5$. By
\eqref{flags:decay} the extra attachments contribute at most
$C(2r+1)^4\widehat\beta t^3$ to the attachment sum in the proof
of Proposition~\ref{flags:S15}. Increasing $B_{\rm st}(j)$
allows both contributions in the original caps. In these two
summations use the smaller of $\mu_1,\mu_2$ in the lower bounds
on $r$. The relaxed row test was used only for the original
attachments, so its choice is unchanged.

All extra terms use cover rules with exact anchors, paths and
tests. Thus the proof of Proposition~\ref{flags:S16} applies
unchanged to the enlarged lists, including the bijection of
forced labels, continuity and the full box symmetry. The result
holds already at $N=0$, and one may use $C_{\rm st}(j)=1$ for
the period condition of (M3).
\end{proof}

\section{One schedule for all cutoffs}\label{sec:schedule}

The stage of a step determines its constants, which can be arbitrarily
large as the stage increases. We can postpone a change of stage by
repeating the current block ratio. During this delay the reference
inverse coupling grows and the number of sites in a fixed physical
interval grows much faster than the cover radius. We use both effects
to make the schedule independent even of the value of \(b\).

Write \(J_m\) for the smoothing index at level \(m\), with
\(J_m-J_{m-1}\in\{0,1\}\). Thus \(L_m=L(J_m)\), and a blocking step
from \(m\) to \(m-1\) has transition
\(\tau_m=(J_m,J_{m-1})\). Recall that
\[
 s_m=\log D_m,\qquad
 \widehat\beta_m=b+b_0s_m,\qquad
 r_m=\left\lceil(\log\widehat\beta_m)^2\right\rceil .
\]
We use \(a_m=a_{\rm in}(J_m)\) for the support exponent. The lattice
spacing at this level is \(D_m^{-1}\).

\subsection{Choice of the stage data}

We use Hypothesis~\ref{hyp:input} in the order of
\cite[\S9.5.3, p.~90, and \S16.1, pp.~194--196]{I}. Fix \(j_0\ge4\).
At every \(j\ge j_0\) allow both transitions
\(\tau=(j,j')\) with \(j'\in\{j,j-1\}\) and \(j'\ge j_0\).
The input uses the data at \(j\), the output those at \(j'\).
Choose nondecreasing derivative and direction orders \(k(j),P(j)\)
and nondecreasing, sufficiently large \(a_{\rm in}(j)\). Fix the
intermediate support reserves before \(L\), including those needed
in Section~\ref{sec:step}. The lower output orders follow by
restriction and the support reserves by \cite[(12.1)]{I}.

At each index fix the kernel data, path conventions and widths.
For the top metric with parameter \(\varsigma\) in \cite[(16.1)]{I}
take \(0<c_d<(1+16\varsigma)^{-1}\) and a positive cut coefficient
\(b_f<\min(1/8,c_d/16)\). Take the selector length \(r_{\rm sel}\)
large enough for the kept rows, including
\(r_{\rm sel}\ge12/\mu_1\) for the exponential rate of the Wilson
row expansion in Section~\ref{sec:start}.

Use \(\xi(j)\) for the width of the array norm in \cite[(9.2)]{I}.
First choose the external widths for each transition from the
kernel data. Take \(\xi(j)>0\) below the output rates of both
transitions ending at \(j\), including the loop rates, and below
both the prescribed Wilson matching rate and that of
Proposition~\ref{start:arrays}. Choose a nondecreasing
\(C_{\rm rec}(j)\ge1\) dominating the two step constants in
\cite[(9.25)]{I} for output \(j\) and the initial cubic and quartic
norms of both constructions at this width. Set
\[
 R_{3,*}(j)=2C_{\rm rec}(j),\qquad
 R_{4,*}(j)=5C_{\rm rec}(j).
\]
All these choices precede the block ratios. In particular, taking
the maximum over the steps ending at \(j\) involves the data of
stage \(j+1\), without requiring its block ratio.

Now choose nondecreasing odd \(L(j)\ge3\). Include the geometric,
input path, energy and contraction bounds in \cite[\S16.1]{I} and
the lower bounds of Sections~\ref{sec:local} and~\ref{sec:step},
for both transitions out of \(j\). More explicitly, take \(C_J\)
large enough for both instances of \cite[(9.4)]{I} and
\(c_\beta(j)\) large enough that
\(\abs{\alpha+b_0\log L}\le c_\beta(j)\) in the array estimate of
\cite[Theorem~9.1]{I}. These constants are independent of \(L\).
Require \(C_J L(j)^{-2}\le1/4\) and
\begin{equation}\label{schedule:drift}
 \frac{c_\beta(j)+1}{\log L(j)}
 \le \min\{b_0/4,1/j^2\}.
\end{equation}
This is \cite[(16.6)]{I}. For \cite[(9.25)]{I} require each of
\(\mu^2 R_{3,*}(j),\mu^4 R_{3,*}(j)^2,\mu^4 R_{4,*}(j)\)
to be at most \(1/8\), with \(\mu=L(j)^{-1}\).
The resulting cubic and quartic bounds are at most
\((1+1/8)C_{\rm rec}(j')\) and \((1+3/8)C_{\rm rec}(j')\),
respectively. They fit the prescribed output caps even when the
index drops.

After the ratios are fixed choose the energy threshold, chart
and frozen-log constants, hard cut and predictor guards in the
order of \cite[p.~195]{I}. Include all finite powers in the
estimates for these data and their neighbors. Choose positive
nonincreasing \(c_{\rm loop}(j)\) with
\[
 c_{\rm loop}(j)\le
 \min\{1/j,1/(j^2 M_{\rm pow}(j))\},
\]
where \(M_{\rm pow}(j)\ge1\) bounds the required powers at this
stage and its neighbors. Taking successive minima achieves
monotonicity. Nothing so far uses \(b,N,n,T\) or the lengths of
the intervals of constant index.

\subsection{The thresholds for a single transition}

We consider the full Wilson history on the reference cube, including
its winding labels, and the Wilson histories with the same bare
coupling on the tori with \(T\ge n\). At cutoff \(N\) use the
prescribed Wilson arrays of \cite[Theorem~9.1]{I}, with the
indicator convention of Section~\ref{sec:local}. The matching
through degree four and the path bounds allow the start of
Section~\ref{sec:flags} with precisely these arrays. At each
subsequent step use the actual incoming arrays from the recursion
of \cite[Theorems~8.1 and~9.1]{I} on \(\Z^4\). The same arrays,
channel paths and indicator convention are used for every \(T\).
Paths, including orientation conversions, are chosen before projection.
For fixed \(N,b,n,T\) keep the label lists, selectors, thresholds
and domains fixed throughout the bare coupling trials, retaining
labels with zero coefficient. This is the setting of the continuity
assertions of (M1) and (M3) and \cite[Theorem~7.1, p.~47]{I}.
The reference scales stay fixed as the actual coupling varies.

For each \(\tau=(j,j')\) there are finite positive constants
\(B(\tau), C_s(\tau)\) such that the size conditions of (M1)
and (M2) for this transition hold when
\begin{equation}\label{schedule:step}
 \widehat\beta_{m-1}\ge B(\tau),\qquad
 nD_{m-1}\ge C_s(\tau)r_{m-1},\qquad T\ge n .
\end{equation}
Here and below we apply a step only while its input coupling
lies in its closed band. For a rectangular step we use the comparison
with the cube at the same coupling and with corresponding boxed
inputs, as in Theorem~\ref{step:theorem}. For (M2) the same size
conditions apply to each member of the comparison, with its required
input correspondences. We detail the uniformity in \eqref{schedule:step}.

For fixed \(L=L(j)\), the ratio
\(\widehat\beta_m/\widehat\beta_{m-1}
 =1+b_0\log L/\widehat\beta_{m-1}\)
tends to one. So do the adjacent ratios of \(r_m\),
\(\varpi_m=\exp((\log\log\widehat\beta_m)^2)\) and
\(t_m=\varpi_m/\sqrt{\widehat\beta_m}\). In particular the change
in \((\log\log x)^2\) over an interval of length \(b_0\log L\)
tends to zero. We can require \(b_0\log L\le\widehat\beta_{m-1}\)
and all the prescribed adjacent-ratio bounds by increasing
\(B(\tau)\).

Write \(u_m=\varpi_m^{c_{\rm loop}(J_m)}\), so the loop cap is
\(\Upsilon_m=2u_m\). Also require
\[
 u_{m-1}\ge C_J L^4,\qquad u_m\le 2u_{m-1}.
\]
The first follows eventually since \(c_{\rm loop}(j')>0\).
For the second use \(c_{\rm loop}(j)\le c_{\rm loop}(j')\)
and \(\varpi_m/\varpi_{m-1}\to1\). Starting with the zero loop
array, \cite[(9.4)]{I} now gives, in the output path norm,
\[
 \norm{r_2'}\le C_J L^4+C_J L^{-2}\Upsilon_m
 \le u_{m-1}+\tfrac12 u_m\le\Upsilon_{m-1}.
\]
The zero value and first derivatives at zero momentum propagate
by the same theorem. Together with the classical bounds above
this gives the array caps of (C1) down the history.

Every fixed power of \(\Upsilon_m\) is
\(\widehat\beta_m^{o(1)}\) at this transition. The small-coupling
conditions of Theorem~\ref{step:theorem}, including strict
propagation of the regular and forced caps and the reset bound
\(\abs{\varepsilon_{\rm kin}}\le1\) of \cite[(16.7)]{I}, therefore
give a further finite lower bound on \(\widehat\beta_{m-1}\),
uniform on the closed input band. The cover, hull and lifting
conditions of Theorem~\ref{local:theorem} and the period errors
in Theorem~9.1 and Lemma~14.1 of \cite{I} require only a
constant multiple of the output radius in output sites. Fixed
stencil sizes, the ratio \(L\) and the bound on \(r_m/r_{m-1}\)
are absorbed in \(C_s(\tau)\) as in \cite[p.~196]{I}. All periods have at least
\(nD_{m-1}\) sites. If a matching condition uses \(J_{m+1}\),
take the larger thresholds for \(j\) and \(j+1\).

Finally, by Theorem~\ref{flags:startup}, the size conditions
of (M3) are met at \(J_N=j\) whenever
\begin{equation}\label{schedule:start}
 \widehat\beta_N\ge B_{\rm st}(j),\qquad
 nD_N\ge C_{\rm st}(j)r_N,\qquad T\ge n ,
\end{equation}
with \(B_{\rm st}(j)\) finite. We may take \(C_{\rm st}(j)=1\)
since the start itself needs no period restriction.

\subsection{Delaying the changes of index}

Write \(\sigma(\tau)=1\) for the bound in (M1) and take
\(0<q(\tau)<1\) in its determinant estimate. For an output
at \(i=m-1\), the constants \(\sigma_i,\kappa_i\) of (M4)
are \(\bar\sigma(\tau_m),\bar\kappa(\tau_m)\), where for
\(\tau=(j,j')\) we set
\[
 \begin{aligned}
 \bar\sigma(\tau)&=\frac{(3L(j)^4+1)\dim G}{1-q(\tau)}
                       +2\sigma(\tau),\\
 \bar\kappa(\tau)&=\min\{\log(1/q(\tau)),a_{\rm in}(j')/20\}.
 \end{aligned}
\]

\begin{lemma}\label{schedule:radius}
There is \(b_1\ge e\) such that for every schedule, \(b\ge b_1\)
and \(m\ge0\),
\[
 r_m\le 2\ell^2D_m^{1/8},\qquad
 n\ge C\ell^2\ \Longrightarrow\
 nD_m\ge (C/2)D_m^{7/8}r_m .
\]
\end{lemma}
\begin{proof}
Take \(b_1\) so that \(2b_0/(b\ell)\le1/8\) for \(b\ge b_1\).
Since \(s_m\ge0\),
\[
 \log\widehat\beta_m
 =\ell+\log(1+b_0s_m/b)
 \le\ell\left(1+\frac{b_0s_m}{b\ell}\right)
 \le\ell D_m^{b_0/(b\ell)} .
\]
Square and add one for rounding. Since \(\ell\ge1\), this proves
the first bound. Multiplying through by \(D_m^{7/8}\) gives the
second.
\end{proof}

\begin{theorem}[Common schedule, (M4)]\label{schedule:theorem}
Under Hypothesis~\ref{hyp:input} there are positive constants
\(b_{**},C_*,\sigma_*,\kappa_*,a_*\) and one schedule satisfying
\eqref{schedule:drift}, with \(J_m\to\infty\), independent of
\(b,N,n,T\). For every \(b\ge b_{**}\), every \(N\ge0\) and
all \(n,T\in4\N\) with \(T\ge n\ge C_*\ell^2\), the Wilson start
is admitted at \(N\) and the thresholds for (M1) and (M2) hold
at every step of the above histories. For \(0\le i<N\),
\[
 \sigma_i\le\sigma_*D_i,\qquad
 \kappa_i\ge\kappa_*D_i^{-1/8},\qquad a_i\ge a_* .
\]
\end{theorem}

\begin{proof}
Put \(\tau_0=(j_0,j_0)\) and take
\[
 \begin{aligned}
 b_{**}&=\max\{b_1,B(\tau_0),B_{\rm st}(j_0)\},\\
 C_*&=2\max\{C_s(\tau_0),C_{\rm st}(j_0)\},\\
 \sigma_*&=\bar\sigma(\tau_0),\qquad
 \kappa_*=\bar\kappa(\tau_0),\qquad a_*=a_{\rm in}(j_0).
 \end{aligned}
\]
Set \(S(j_0)=0\). For \(j>j_0\) choose \(S(j)\ge0\) so that
for every \(x\ge S(j)\) and both \(\tau=(j,j-1),(j,j)\),
\begin{equation}\label{schedule:entrance}
 \begin{aligned}
 b_{**}+b_0x &\ge \max\{B(\tau),B_{\rm st}(j)\},\\
 (C_*/2)e^{7x/8} &\ge \max\{C_s(\tau),C_{\rm st}(j)\},\\
 \sigma_*e^x &\ge \bar\sigma(\tau),\\
 \kappa_*e^{-x/8} &\le \bar\kappa(\tau).
 \end{aligned}
\end{equation}
These are finitely many eventual inequalities since \(b_0>0\)
and \(\bar\kappa(\tau)>0\). For \(\tau_0\) they hold from zero.

Start with \(J_0=J_1=j_0\). For \(m\ge2\) set
\[
 J_m=
 \begin{cases}
 J_{m-1}+1,&s_{m-1}\ge S(J_{m-1}+1),\\
 J_{m-1},&\text{otherwise}.
 \end{cases}
\]
Only earlier choices enter \(s_{m-1}\). Each step adds at least
\(\log 3\) to \(s\), so every constant interval is finite.
Moreover \(s_{m-1}\ge S(J_m)\) for every \(m\ge1\). It holds
at \(m=1\) and at each increase by construction, and persists
when the index is unchanged because \(s\) increases.

Apply \eqref{schedule:entrance} at \(x=s_{m-1}\). Its first
two inequalities and Lemma~\ref{schedule:radius} give
\eqref{schedule:step}. Its last two give the claimed estimates
at \(i=m-1\), and \(a_i\ge a_*\) by monotonicity.
For \(N\ge1\), \(s_N\ge s_{N-1}\ge S(J_N)\), so the first
two inequalities also apply at \(x=s_N\) for \(\tau_N\) and
give \eqref{schedule:start}. At \(N=0\) use \(\tau_0\) and
\(x=0\). This proves the assertion simultaneously for all cutoffs.
\end{proof}

The second inequality in \eqref{schedule:entrance} uses the
factor \(D_m^{7/8}\) left after allowing for the growth of the
cover radius. This is why the common period can be specified
by \(n\ge C_*\ell^2\) while the delays themselves are independent
of \(b\). Increasing \(C_*\) preserves the schedule. The choice
of the bare coupling that keeps the trial inside its bands is
made separately in Section~\ref{sec:flow}.

\end{document}